\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\newcommand{\sourcepaper}[2]{\href{https://github.com/openai/math/tree/main/preprints/#1-December-25-2026}{#2}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Classical and quantum prediction, directed cuts and matroid ranks}}
\title[Classical and quantum prediction]{Classical and quantum prediction, directed cuts and matroid ranks}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For at most five readers, the prices that bound every classical prediction protocol are precisely those that bound successive quantum observations. They form the cone of directed cut prices and the closed cone of linear ranks. On four readers the optimal factor for a submodular price is the largest of one and its six Ingleton ratios. The maximum is $16/15$, also the sharp factor for the V\'amos rank on eight readers.

For every ternary matroid and every matroid on at most seven elements, the classical and quantum bounds of factor one are each equivalent to being a gammoid, or to excluding $M(K_4),P_7,P_7^*$ as minors. With real capacities the first cut ranks outside the gammoids occur on eight points. There are three up to isomorphism, all self-dual, with integral representations exactly at even scales. We give the excluded minors of order eight.

For any number of readers we reduce the classical-to-quantum implication to conditioning on one register and give equivalent tests by permutation spectra and positive matrices. We obtain sharp matrix entropy bounds for nested reports, including overlapping samples from Lorentzian occupations. For arbitrary channels we approximate the joint entropy region after convexification by operators on one symmetric power. A single gammoid with independently tightenable bases gives an exponential rank-query lower bound.
\end{abstract}
\maketitle
\noindent If $h$ is the price of a subset of readers, its charge on a vector of information gains $v$ is
\[
 \widehat h(v)=\int_0^\infty h(\{i:v_i>t\})\,dt .
\]
A prediction gives the same charge when every gain is either zero or the entropy of the message. The converse comparison requires inequalities for gains with many levels. Theorems~\ref{p2:condition} and~\ref{p1:extension} reduce it to a matrix inequality for a single alphabet. The sharp four-reader calculation is Theorem~\ref{p4:main}. The classifications are Theorems~\ref{p2:five}, \ref{p2:binary} and~\ref{p5:tern}.

The rank oracle obstruction in Part~VI uses a single gammoid with exponentially many bases that can be tightened independently. The finite constructions for five readers follow Part~VI.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:3]{Adaptive disclosures and matrix entropy} & \pageref{part:3}\\
II. & \hyperref[part:4]{Cut prices and the Ingleton factor} & \pageref{part:4}\\
III. & \hyperref[part:2]{One conditioning register and the five-reader theorem} & \pageref{part:2}\\
IV. & \hyperref[part:5]{Ternary matroids and integral capacities} & \pageref{part:5}\\
V. & \hyperref[part:1]{Output entropies and matrix tests} & \pageref{part:1}\\
VI. & \hyperref[part:unitVI]{Rank queries and independent tightenings of a gammoid} & \pageref{part:unitVI}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{Adaptive disclosures and matrix entropy}{3}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p3:proof:#1]{\ref*{p3:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p3:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\section{Weighted information in a sequence of observations}\label{p3:sec1}

A reader who knows a message can predict all of its bits. A reader with noisy side information can often predict the remaining bits after seeing a suitable prefix. This observation turns a test involving deterministic prediction into an inequality for mutual information. A second argument gives a sharp matrix entropy inequality for observations shared according to a network.

Use bits for entropy and relative entropy throughout this section. Let $h$ be a monotone nonnegative function of subsets of a finite set of readers $S$, with $h(\varnothing)=0$. Write
\[
 \widehat h(v)=\int_0^\infty h(\{i:v_i>z\})\dd z,\qquad v_i\ge0
\]
for the Lov\'asz extension. For monotone submodular $h$, this is the maximum of $b\cdot v$ over nonnegative $b$ with $\sum_{i\in A}b_i\le h(A)$ for all $A$. Indeed, sorting $v$ in decreasing order and assigning successive increments of $h$ attains the upper bound, by diminishing returns.

\paragraph{The starting test.}
Take independent finite inputs $X_j$, each known to the readers in $A_j$. A sequence of public messages $Y_t$ is a deterministic function of the inputs and recovers them jointly. Each reader in $B_t$ can compute $Y_t$ from its assigned inputs and $Y_{<t}$ on the support. We say here that $h$ passes the test if always
\begin{equation}\label{p3:hard}
 \sum_t h(B_t)H(Y_t\mid Y_{<t})\le\sum_j h(A_j)H(X_j).
\end{equation}
The test is the join form in \cite[\S\S51--52]{b3-i}. Monotonicity itself follows from the test by disclosing a single bit with fewer predictors. Disclosing the sum modulo two of two fair bits, followed by the first bit, gives submodularity. The predictor sets are respectively the intersection and the union of the initial sets.

\clearpage
\begin{table}[H]\centering\small
\pdfbookmark[1]{Table of results}{p3:front-results}
\caption{Table of results. Each entry in the last column leads to the argument.}
\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.155\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Proofs\\
\midrule
Deterministic predictions & Conditional information characterizes the price bound with private deliveries. & \pfat{protocol}\\
Directed cuts & A flow charges every quantum gain to the edges where information is lost. & \pfat{flow}, \pfat{quantum}\\
Nested observations & The largest one-input coefficient is sharp. Particle sampling gives a Lov\'asz extension. & \pfat{nested}, \pfat{particles}\\
Ordered channels & One family of scalar tests works simultaneously at every resolution. & \pfat{ordered}, \hyperref[p3:sec:comparison]{proof}\\
Common smoothing & Tilted moments give the determinant test for the noise used in the channel formula. & \pfat{noise}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=.76cm]
\foreach \k/\w/\letter in {3/2/A,2/4.5/B,1/7/C}{
\fill[navy!12] (0,\k-.28) rectangle (\w,\k+.28);
\fill[sea!80] (\w,\k-.28) rectangle (9,\k+.28);
\node[left,navy] at (-.1,\k) {Reader \letter};
\draw[navy,thick] (\w,\k-.3)--(\w,\k+.3);}
\draw[ax] (0,.35)--(9.7,.35);
\foreach \x/\l in {0/0,2/e_A,4.5/e_B,7/e_C,9/H(Y)}{\node[below] at (\x,.34) {$\l$};}
\node[navy] at (1,3.82) {$0$};\node[sea] at (3.25,3.82) {$h(A)$};
\node[sea] at (5.75,3.82) {$h(A,B)$};\node[sea] at (8,3.82) {$h(A,B,C)$};
\end{tikzpicture}
\caption{A public description of $Y$ at a fixed history. At rate $e_i=H(Y\mid V_i)$ reader $i$ can decode using its private record $V_i$. The green lengths are $I(Y;V_i)$. Integrating the prices above the bars gives the Lov\'asz extension of these mutual informations.}
\end{figure}

\subsection{Private records and noisy predictions}
A finite public history $T$ specifies the next step. At a private step append a variable $U$ to the records $V_i$ of all readers $i\in A$. At a public step announce $Y$ to everyone and append it to $T$. Records start empty. All variables can be arbitrarily dependent, generated using any finite joint source, with any finite number of steps. At each history evaluate the following vectors in the conditional law there:
\[
 c_i=\one_{\{i\in A\}}H(U\mid V_i),\qquad
 g_i=I(Y;V_i).
\]
A sum over steps below averages the corresponding quantities over the histories at which those steps are taken.

\begin{maintheorem}\label{p3:protocol}
The independent-input test \eqref{p3:hard} is equivalent to
\begin{equation}\label{p3:soft}
 \E\sum_{\rm public}\widehat h(g)\le \E\sum_{\rm private}\widehat h(c)
\end{equation}
for every such experiment. For a single private delivery with given records and monotone submodular $h$, $\widehat h(c)$ is the least asymptotic price per copy for a common encoder sending bits to subsets at prices $h$, with fixed schedules and vanishing decoding error on independent repetitions.
\end{maintheorem}

\begin{proof}\proofmark{protocol}
For the delivery claim use a nested random bin code, using the side information argument of Slepian and Wolf \cite{b3-sw}. At a node with $n$ independent copies, map each possible string independently to a uniform binary string. Given its record string, reader $i$ lists the message strings with conditional probability at least $2^{-n(e_i+\epsilon)}$, where $e_i$ denotes the relevant conditional entropy. The true string is on the list with probability tending to one by the law of large numbers. The list has size at most $2^{n(e_i+\epsilon)}$, so the first $\lceil n(e_i+2\epsilon)\rceil$ bits suffice with error tending to zero by the union bound. One code works for the finitely many readers, including an observer with no private record if desired.

Send each private bit to just the readers who need that prefix length. Their sets are nested. The price per copy tends to $\widehat h(c)$ as the block grows and the slack decreases. Conversely let $r_i$ be the rate received at reader $i$. By Fano's inequality $r_i\ge c_i-o(1)$. Subadditivity and monotonicity of $\widehat h$ show that the price of the transmissions is at least $\widehat h(r)$, proving the claim.

Now assume \eqref{p3:hard}. Run $n$ independent repetitions of the entire experiment. Use an input known to no reader to hold the complete random records, including all randomization. For each private code bit use an independent uniform input bit known to precisely its recipient set. Publicly announce the sum of that code bit and its independent mask modulo two, with empty predictor set. Each recipient obtains the corresponding bit. The masked strings are independent of all the original records, even jointly over steps. At a public node code its message string down to the length required by the observer with no record. Each reader is a predictor of every bit after its decoding prefix. In units of $n$ the suffix lengths converge to $g_i$; the sum of the bit prices converges after division by $n$ to $\widehat h(g)$.

More explicitly, sort the copies by their public histories at each stage and process each node in a fixed order. A node of probability $p>0$ has $np+o(n)$ visits with probability tending to one. Conditional on the indices reaching that node, their records there are independent copies of the conditional law. Take a fixed tolerance $\epsilon$ and allow $(p\pm\epsilon)n$ visits, rounding outwards. Pad the code slots using the upper count for all prefixes. The list argument still works for every count in this interval when $\epsilon<p/2$. All slots and predictor sets can therefore be fixed in advance. Nodes of probability zero are omitted. Closing the tolerances after taking $n$ large gives the claimed expected lengths.

Declare failure if a count is outside its range or any ideal, true-record decoding fails. Codes can be fixed so this event has probability $o(1)$. Announce its indicator first with no predictors. On failure output constants in all coded slots. On success the decoders work inductively, so the assigned predictions hold on every input. Finally announce the entire unassigned source and all mask bits with empty predictor sets to ensure recovery.

It remains to justify using bit counts as entropy. On success the public coded strings recover the entire public history of all copies. The masked strings jointly are independent of the source conditional on success. Hence the sum of the conditional entropies of the public code bits, conditioned on their past, is at least $nH(T_{\rm end})-o(n)$, by further conditioning on all transmitted masked strings. Indeed dropping the failure event costs at most one flag bit plus its probability times $O(n)$ bits. The number of public code slots is $nH(T_{\rm end})+O(\epsilon n)+O(1)$ by the chain rule. Each entropy deficit is nonnegative and is weighted by at most $h(S)$. Thus their total weighted effect vanishes per copy in the two limits. Applying \eqref{p3:hard} proves \eqref{p3:soft}.

Conversely deliver the independent inputs privately and then disclose the test messages. At every history the gain vector dominates $H(Y_t\mid T=\text{history})\one_{B_t}$. The private costs are $h(A_j)H(X_j)$, so \eqref{p3:soft} implies \eqref{p3:hard} by monotonicity.
\end{proof}

\paragraph{What the arithmetic theorem gives.}
In \cite[Theorem 51.2]{b3-i} the function $p(A)$ is an intersection length. Recovery and independence allow $h(A)=p(\varnothing)-p(A)$ in \eqref{p3:hard}, so \eqref{p3:soft} applies to that price without any restriction on the subsequent joint source. The tensor realization in \cite[Theorem 52.6]{b3-i} has additional exchangeability and independence hypotheses on projected systems. Its preserved data are the prescribed cuts and relations. The proof here needs only the single inequality \eqref{p3:hard}.

\subsection{Directed cuts and quantum registers}
Let a finite directed graph have nonnegative capacities $c_{uv}$, reader vertices $i\in S$ and sink $o\notin S$. Define $h(A)$ to be the minimum capacity of edges leaving a set containing $A$ and excluding $o$. Minimum cuts are monotone and submodular, by intersecting and uniting minimizing sets. Feasible vectors $b$ in the formula for $\widehat h$ are exactly the simultaneous injection rates at the readers that can flow to $o$. Add a supersource with arcs of capacities $b_i$ to the readers and apply the max-flow min-cut theorem.

Let $X=(X_1,\ldots,X_m)$ have any law on a finite product, and allow an arbitrary joint state of $X$ with quantum registers $Q_1,\ldots,Q_T,R$. The $X$ registers are classical. Reader $i$ sees $X_{S_i}$ where $S_i=\{j:i\in A_j\}$. Conditional mutual informations use von Neumann entropy, $I(U;V\mid W)=H(UW)+H(VW)-H(W)-H(UVW)$.

\begin{lemma}\label{p3:flow}
For each $j$ choose a minimizing cut $C_j$ for $A_j$, and put $D_v=\{j:v\in C_j\}$. With $Q=Q_1\cdots Q_T$,
\[
 \sum_t\widehat h\big((I(X_{S_i};Q_t\mid RQ_{<t}))_i\big)
 \le\sum_{uv} c_{uv}I(X_{D_u};Q\mid R X_{D_v})
 \le\sum_j h(A_j)H(X_j\mid R).
\]
\end{lemma}
\begin{proof}\proofmark{flow}
At each time route a maximizing vector $b$ and let $z_v=I(X_{D_v};Q_t\mid RQ_{<t})$. We have $z_o=0$ and $z_i$ dominates the reader's information by the chain rule and strong subadditivity \cite{b3-lr}. Pair flow conservation with $z$. On edge $uv$ the difference $z_u-z_v$ is at most $I(X_{D_u};Q_t\mid RQ_{<t}X_{D_v})$, by adjoining $X_{D_v}$ at the tail. This is nonnegative, so replace all flows by capacities before summing in time. The chain rule yields the first bound. The edge term is at most $\sum_{j\in D_u\setminus D_v}H(X_j\mid R)$ since conditional entropy of a classical register given quantum memory is nonnegative. Each $j$ is now charged on precisely its outgoing cut.
\end{proof}

\subsection{The sharp complete entropy coefficient}
Let $\mu=\bigotimes_j\mu_j$ be a product reference with full support, and $\nu$ any law of $X$. Given $X=x$ prepare a density matrix $\rho_x$ on $Q$. For a block $D$ put
\[
 {\mathcal E}(D)=D_{\rm KL}(\nu_D\Vert\mu_D)+I_\nu(X_D;Q).
\]
This is the trace entropy of $\E_\mu[F\mid X_D]$ where $F(x)=(\nu(x)/\mu(x))\rho_x$. Indeed, use $\log(a\rho)=(\log a)I+\log\rho$ on the support in $\E_\mu\Tr F\log F-\Tr(\E_\mu F)\log(\E_\mu F)$. Conversely any positive matrix function with $\E_\mu\Tr F=1$ has this form.

\begin{maintheorem}\label{p3:quantum}
For directed cut prices let $w_j=h(A_j)$ and order the inputs by decreasing $w_j$. Put $P_j=\{1,\ldots,j\}$ in this order, $P_0=\varnothing$. Then
\begin{align}
 &\widehat h\big((D_{\rm KL}(\nu_{S_i}\Vert\mu_{S_i}))_i\big)
 +\sum_t\widehat h\big((I_\nu(X_{S_i};Q_t\mid Q_{<t}))_i\big)\notag\\
 &\hspace{15mm}\le\sum_j w_j\big({\mathcal E}(P_j)-{\mathcal E}(P_{j-1})\big)
 \le\max_j w_j\,{\mathcal E}(P_m).\label{p3:sharp}
\end{align}
The first bound works in any order. Decreasing order minimizes its right side. For nonconstant input alphabets the last coefficient is optimal, already with a classical single input test. For classical outputs \eqref{p3:sharp} holds for every $h$ passing \eqref{p3:hard}.
\end{maintheorem}

\begin{proof}\proofmark{quantum}
First use the reference input law. Prepare a classical flag $Z$ with success probability $\lambda$ and conditional success law $\nu$, by taking success probability $\lambda\nu(x)/\mu(x)$ given $x$. On success emit the prescribed registers, on failure fixed states. Append copies of $X_1,\ldots,X_m$ to the output in the chosen order. Apply Lemma~\ref{p3:flow} with trivial $R$. For classical outputs use \eqref{p3:soft} with private independent inputs and Jensen's inequality for the convex function $\widehat h$ to obtain the same outer bound.

Each appended copy pays at least $w_j H_\mu(X_j\mid ZQX_{P_{j-1}})$ since readers in $A_j$ have that coordinate. The initial budget is $\sum_j w_j H_\mu(X_j)$. Subtract these payments. Input independence leaves on the right
\[
 \sum_j w_j\left[I_\mu(X_j;Z\mid X_{P_{j-1}})
       +\lambda I_\nu(X_j;Q\mid X_{P_{j-1}})\right].
\]
The gain of each quantum register before the appended copies is its desired gain times $\lambda$ since the flag is disclosed. For each block $D$,
\[
 I_\mu(X_D;Z)=\lambda D_{\rm KL}(\nu_D\Vert\mu_D)+O(\lambda^2)
\]
because the failure distribution differs from the positive reference by $O(\lambda)$. Divide by $\lambda$ and send it to zero. Taking differences of this expansion proves the first inequality. Entropy increments are nonnegative by the chain rule. Moreover
$ {\mathcal E}(D)=-H_\nu(X_D\mid Q)-\sum_{j\in D}\E_\nu\log\mu_j(X_j)$
is supermodular by strong subadditivity. Thus swapping an inverted adjacent pair to put the larger weight first cannot increase the sum. A perturbation depending on a single input maximizing $w_j$ realizes the last coefficient. In fact independent coordinates recorded in separate output registers with $\nu=\mu$ give equality in the first bound for every price simultaneously.
\end{proof}

\paragraph{Why the time index matters.}
Take two readers with independent fair bits and a single shared edge of capacity one. Reveal the bits in succession. The separate maxima sum to two, while any fixed feasible vector gives at most one. For any prescribed nonnegative arrays $b_{ti}$ feasible at each time, \eqref{p3:sharp} bounds their linear score, including when the factors of the output state do not commute with conditional states. The graph proof uses joint states and the chain rule, without measuring the registers.

\subsection{Readers with different resolutions}
Each independent reference input $X_j$ is read through a channel producing a list $Z_j=(Z_{j1},\ldots,Z_{jm_j})$. Under the tested law $\nu$ the inputs may be dependent. Given $X$, channels act independently on their own inputs and independently of $Q$. Reader $i$ sees $W_i$ consisting of a prefix of length $l_{ij}$ from each list. Degraded channels fit by coupling them in order from the most informative to the least and listing the reports in reverse order. Put
\[
 A_{ja}=\{i:l_{ij}\ge a\},\qquad w_{ja}=h(A_{ja}),\qquad
 d_{ja}=w_{ja}-w_{j,a+1},\quad w_{j,m_j+1}=0.
\]
Use $\mathcal E(U)$ for the divergence of the law of $U$ from its reference plus $I(U;Q)$. Define
\[
 \kappa_j=\sup\frac{\sum_{a=1}^{m_j}d_{ja}\,{\mathcal E}(Z_{j,\le a})}{{\mathcal E}(X_j)}
\]
over single-input laws and quantum registers, ignoring zero denominators and setting the empty supremum to zero. Thus $\kappa_j$ is the complete coefficient of a mixture of resolutions with the resolution disclosed, multiplied by its total weight.

\begin{maintheorem}\label{p3:nested}
The optimal constant multiplying $\mathcal E(X)$ for the left side of \eqref{p3:sharp} with $W_i$ in place of $X_{S_i}$ and the induced output references is $\max_j\kappa_j$. This holds for directed cut prices and all finite quantum registers. For classical registers the same assertion holds with the classical $\kappa_j$ for every price passing \eqref{p3:hard}.
\end{maintheorem}

\begin{proof}\proofmark{nested}
The proof of \eqref{p3:sharp} applies to the coordinates $Z_{ja}$ in any order respecting the prefixes. In the reference law their successive conditional entropies are $H(Z_{ja}\mid Z_{j,<a})$. We check why this smaller budget is valid. In the classical proof deliver the coordinates in prefix order. Every recipient knows the preceding prefix. In the quantum proof choose inclusion-minimal minimizing cuts for each $A_{ja}$. They are nested by cut submodularity. Thus $D_v$ contains prefixes. For each edge, expand $H(Z_{D_u}\mid Z_{D_v})$ by the chain rule in prefix order. Every coordinate charged there has all predecessors in the conditioning, giving the desired budget. In the flag argument subtract the appended payments from this budget. Relative entropy still expands by the chain rule using the conditional reference distribution at each coordinate. Work throughout on the reference support.

Process whole lists in order of $j$. Summing by parts within each list bounds the score by
\[
 \sum_{j,a}d_{ja}\big({\mathcal E}(Z_{<j},Z_{j,\le a})-{\mathcal E}(Z_{<j})\big).
\]
The increment equals the single-list entropy with register $(Q,Z_{<j})$ by reference independence. The definition of $\kappa_j$ bounds the sum over $a$ by
\[
 \kappa_j \big(D_{\rm KL}(\nu_j\Vert\mu_j)+I(X_j;QZ_{<j})\big)
 \le \kappa_j\big({\mathcal E}(X_{\le j})-{\mathcal E}(X_{<j})\big).
\]
Here $Z_{<j}$ is a processing of $X_{<j}$. Sum to get the upper bound. For a single active input, put all the quantum information in one register and keep every other input independent at its reference law. The divergence and mutual information vectors are ordered by the same prefix lengths by data processing. On this order cone $\widehat h$ is linear, so their score is precisely the numerator defining $\kappa_j$. This proves optimality.
\end{proof}

\begin{corollary}\label{p3:particles}
For independent reference occupations of respective sizes $r_j\ge1$ with homogeneous Lorentzian generating polynomials, let reader $i$ see the first $l_{ij}$ particles in a uniformly random ordering of each occupation. The sharp constant uniformly over these laws is
\[
                   \max_j\widehat h\big((l_{ij}/r_j)_{i\in S}\big).
\]
\end{corollary}
\begin{proof}\proofmark{particles}
We recall the one-input argument of \cite[Theorem~1.1]{b3-particlesref}. For a random ordering let $F_a$ be the conditional mean of the positive matrix density of the original occupation given the first $a$ labels. Set $H_a=\E\Tr F_a\log F_a-\Tr(\E F_a)\log(\E F_a)$. Conditional on a prefix of length $a-1$, the next two labels have a symmetric probability matrix $W$ with at most one positive eigenvalue. Its generating quadratic comes from partial derivatives for the prefix, followed by directional derivatives along the all-ones vector for the unused particles. These operations preserve Lorentzianity \cite{b3-bh}. Write $p=W\one$. The conditional matrix after the next two labels is symmetric in those labels by exchangeability. Denote it by $D_{uv}$, its one-label mean by $G_u$ and its full mean by $M$.

For positive definite matrices, Klein's inequality against $\exp(\log G_u+\log G_v-\log M)$ and Lieb's three-matrix inequality \cite{b3-lieb} give, with natural logarithms here,
\begin{align*}
 &\sum_{uv}W_{uv}\Tr D_{uv}(\log D_{uv}-\log G_u-\log G_v+\log M)\\
 &\quad\ge\Tr M-\sum_{uv}W_{uv}\Tr G_u\,{\rm D}\log_M[G_v]\ \ge\ 0 .
\end{align*}
Indeed $\Tr A\,{\rm D}\log_M[B]$ is a real inner product on Hermitian matrices, as is seen in an eigenbasis of $M$. Subtract $M$ from the $G_u$ in the quadratic form. The constant contributes $\Tr M$, cross terms vanish, and every scalar coordinate of the remainder is $p$-centred. The form $W$ is nonpositive on that hyperplane since $\one^\top W\one=1$ and there is only one positive direction. Add a small identity and pass to the limit for singular data. Averaging the left side gives $(H_{a+1}-2H_a+H_{a-1})\ln 2$ when $H$ is measured in bits. Thus $H_a\le (a/r)H_r$. Apply Theorem~\ref{p3:nested} and sum by parts. For equality take $r$ independent fair binary choices in disjoint pairs, with a register recording one choice. A prefix of size $a$ contains that pair with probability $a/r$, giving equality at all resolutions at once.
\end{proof}

\subsection{From tilted means to complete entropy contraction}
There is a useful case of Theorem~\ref{p3:nested} in which even the single-input optimization uses only scalar laws. At input $j$ let each ordered letter $x$ produce a real signal with transform $B_{jx}$. Assume the moment conditions of Theorem~\ref{p3:noise} and its strict determinant tests through order three in the given letter order. We may take a common strip for the finite list. For each $j$, add independent noise from its semigroup in that theorem. Write $K_{ja}$ for observation at time $t_{ja}$, with $t_{j1}\ge\cdots\ge t_{jm_j}$ all sufficiently large. The reports share a single signal and a single noise process per input. Different inputs use independent randomizations.

\begin{corollary}\label{p3:ordered}
For directed cut prices, all finite quantum registers, and readers taking prefixes of these lists, the sharp constant of Theorem~\ref{p3:nested} is
\[
 \max_j\ \sup_{\xi\ne\mu_j}
   \frac{\sum_a d_{ja}D_{\rm KL}(\xi K_{ja}\Vert\mu_j K_{ja})}
        {D_{\rm KL}(\xi\Vert\mu_j)} .
\]
The supremum uses ordinary probability vectors on one input alphabet. In particular every ordered binary experiment with strictly ordered tilted means throughout the interval acquires this property under the common noise of Theorem~\ref{p3:noise}.
\end{corollary}
\begin{proof}\proofmark{ordered}
For each prefix its last observation is sufficient, since the previous reports are obtained from it by independent increments. Theorem~\ref{p3:noise} makes the density kernel of each single report strictly totally positive through order three. Its channel on any ordered interval partition has nonnegative minors through order three, by integrating each column over its interval.

Section~\ref{p3:sec:comparison} proves a simultaneous scalar comparison for all these finite channels. We take interval bins of positive length, so their ordered minors through order three are strictly positive. In particular the complete coefficient for a nonnegative weighted sum equals the scalar coefficient for that same sum. Simultaneity is essential since the different times need not have the same extremizer. By homogeneity each nonzero scalar test can be normalized to a likelihood ratio. Its output test is the output likelihood ratio, giving precisely the displayed divergence quotient.

Bin every real observation in nested finite interval partitions generating the Borel sets. For each fixed input test the conditional matrix densities converge by martingale convergence, and trace entropies converge by continuity and boundedness, since the input is finite. Thus the single-report weighted comparison passes to real observations. Apply Theorem~\ref{p3:nested} to the binned lists. A binned prefix is a processing of the full prefix, so its single-input numerator is bounded by the one for the last unbinned observation at each resolution, by sufficiency. This gives the upper bound before passing to the limit. The same convergence argument applied to the readers and the fixed finite output registers gives the desired bound on the full experiment. For the reverse bound vary only the indicated input law and use a trivial quantum register. All the divergences are ordered by resolution, giving the displayed weighted sum exactly.
\end{proof}

\paragraph{Beyond directed cuts.}
The classical-to-quantum implication for general prices is reduced to a single register in Part~III. The nested code proof makes simultaneous classical predictions from side information. Its use of a shared public transcript alone gives no such operation on a quantum register.

\subsection{A single scalar comparison for several ordered channels}\label{p3:sec:comparison}
Taking a different scalar test at each time can change the optimal constant.

Let $K$ be a stochastic matrix with strictly positive entries and strictly positive ordered minors up to size three, whenever those sizes occur. For an input law $p$ with positive masses, write $H_p(F)=\E\Tr F\log F-\Tr(\E F)\log(\E F)$ and $R_K F=\E[F(X)\mid Y]$. Given a positive definite matrix function $F$, we construct scalar $f_z\ge0$ for $0<z<1$ such that
\[
 H_p(F)=\int_0^1 H_p(f_z)\dd z,\qquad
 H_{pK}(R_K F)\le\int_0^1 H_{pK}(R_K f_z)\dd z
\]
for every such $K$ at once. We use natural logarithms here. Constant channels are immediate.

Put $C_i=\sum_{h\le i}p_h F_h$, $C_0=0$ and $a_i=p_i/\sum_{h\le i}p_h$. The cost of merging the first $i-1$ masses with the next is
\[
 \int_{a_i}^1\Tr((1-u)C_i-C_{i-1})_+\frac{\dd u}{u(1-u)}
 +\int_0^{a_i}\Tr((1-u)C_i-C_{i-1})_-\frac{\dd u}{u(1-u)} .
\]
Here the negative part is positive. Indeed apply Frenkel's integral formula \cite[Theorem~6]{b3-frenkel} to the pairs $(C_i-C_{i-1},a_iC_i)$ and $(C_{i-1},(1-a_i)C_i)$. In its relative entropy form, after subtracting the trace difference, the integrands are $\Tr(A-vB)_+/v$ above one and $\Tr(A-vB)_-/v$ below one. Substitute $u=a_iv$ and $u=1-(1-a_i)v$, respectively. The two weights add to $1/(u(1-u))$. Summing these relative entropies over $i\ge2$ telescopes to $H_p(F)$.

To preserve all adjacent tests choose $c_1(z)=\Tr C_1$. Given $c_i$, the convex function $t\mapsto\Tr(C_{i+1}-tC_i)_+$ equals $\int(r-t)_+\dd\xi_i(r)$, since it vanishes for large $t$ and its distributional second derivative $\xi_i$ has mass $\Tr C_i$ and support in $[1,\infty)$. Make $c_{i+1}/c_i$ the increasing quantile of $\xi_i/\Tr C_i$ in the coordinate $\int_0^z c_i/\Tr C_i$. Then $\int c_i=\Tr C_i$ at each step, and $p_i f_z(i)=c_i(z)-c_{i-1}(z)$ with $c_0=0$ gives the input identity.

For $0\le E\le I$ let $\int_{t_i}^1 c_i=\Tr EC_i$. The increasing ratio gives
\[
 \int_{t_i}^1 c_{i+1}=\inf_{s\ge0}\{s\Tr EC_i+\Tr(C_{i+1}-sC_i)_+\}
 \ge\Tr EC_{i+1}.
\]
Thus $t_i\le t_{i+1}$. If all negative coefficients $v_i$ precede the positive ones, a cut between the corresponding thresholds decreases the masses subtracted and increases those added. Maximizing over $E$ yields
$\Tr(\sum v_i C_i)_+\le\int(\sum v_i c_i)_+$. Equal traces give the negative part too.

Put $K_{n+1,\le j}=0$ and $D_{ij}=K_{i,\le j}-K_{i+1,\le j}$. Summation by parts gives cumulative output masses $\sum_i D_{ij}C_i$. All entries before the last column are positive by the two-column test on a prefix and its complement. For $j<k$ before the last column let $B_1,B_2,B_3$ be the consecutive blocks cut at $j,k$. Write $K_{h,B}=\sum_{l\in B}K_{hl}$. For $i+2\le n$, row subtraction and the unit row sums give
\[
 \det\begin{pmatrix}D_{ij}&D_{ik}\\D_{i+1,j}&D_{i+1,k}\end{pmatrix}
       =\det\big[K_{h,B_l}\big]_{h=i,i+1,i+2\,;\ l=1,2,3}>0 .
\]
Indeed one may first replace the columns on the right by their cumulative sums. For the last pair of rows use $B_1,B_2$ alone. The last column of $D$ is supported at the last row. Thus the ratios $D_{i,j-1}/D_{ij}$ decrease down each interior column, and $(1-u)D_{ij}-D_{i,j-1}$ has its negative entries before its positive ones, with $D_{i0}=0$.

Apply the cut bound to both parts of each output merge. Nonnegative sums of output costs therefore have their scalar coefficient. For semidefinite data use $F+\delta I$ and continuity.

\section{Smoothing an ordered channel}\label{p3:sec2}
For a density $f$ let $F(s)=\int e^{-st} f(t)\dd t$. Fix a translation order $r\ge2$. We need one multiplier for all input letters and all sufficiently large observation times. The first step turns a vertical-line estimate into signs of minors.
\subsection{A uniform inversion argument}
Let $G_N$ be holomorphic on a vertical domain, real and positive on its real interval, with real logarithm $L$. Here $N$ is an integer that we can make large. Assume rapid decay on vertical lines locally uniformly in the real part. Put $D=L''(s)$, and suppose that for each real $s$ there is a scale $u>0$ and a number $V>0$ such that, with uniform positive constants,
\begin{align}
 V&\ge N/u^2,\quad cV\le D\le CV,\quad
 |L'''(s+iz)|\le CV/u\quad (|z|\le c u),\label{p3:der}\\
 \frac{|G_N(s+iy)|}{G_N(s)}
 &\le C(1+cVy^2/N)^{-cN}.\label{p3:four}
\end{align}
The logarithm in \eqref{p3:der} is continued locally. Suppose $-L'$ ranges over the desired support interior.

Let $f$ be the inverse Fourier transform on the imaginary axis. Shifting the contour gives
\[
 f(t)=\frac{e^{st}}{2\pi}\int_{\R} e^{iyt}G_N(s+iy)\dd y .
\]
It is smooth, with every derivative decaying at the rate given by any fixed interior contour in the appropriate direction. When $t=-L'(s)$, set $v=y\sqrt D$ and
\[
 W_s(v)=\exp(ivt/\sqrt D)\,G_N(s+iv/\sqrt D)/G_N(s).
\]
For bounded $v$, Taylor's formula gives $\log W_s(v)=-v^2/2+O(|v|^3/\sqrt N)$ uniformly in $s$. By \eqref{p3:four}, $|W_s(v)|\le C(1+c'v^2/N)^{-cN}$. Fixing a sufficiently large lower bound on $N$ gives an integrable majorant even after multiplication by $1+|v|^{2r}$. Thus its first $2r$ moments approach the Gaussian moments uniformly.

For $1\le k\le r$ take the determinant of the mixed derivatives $[(-1)^j f^{(i+j)}(t)]_{0\le i,j<k}$. The integral replaces derivatives by $s+iv/\sqrt D$ and its negative in the two indices. Triangular changes of polynomial bases leave
\[
 \left(\frac{e^{st}G_N(s)}{2\pi\sqrt D}\right)^k
 D^{-k(k-1)/2}
 \det\left[\int_{\R} v^{i+j}W_s(v)\dd v\right]_{i,j<k}.
\]
The phases cancel. The last determinant is real by conjugation and tends uniformly to a positive Gaussian Gram determinant. A single sufficiently large $N$ works at every interior point.

On an interval, positive initial Wronskians of $g_1,\ldots,g_k$ give a positive evaluation determinant at increasing points. Divide the rows by $g_1$, subtract successive rows from bottom to top and integrate the derivatives of $g_j/g_1$ over successive gaps. Their initial Wronskians of length $l$ are those of $g_1,\ldots,g_{l+1}$ divided by $g_1^{l+1}$, by the product rule. Induction proves the claim. The same induction works if $g_j$ vanishes up to its threshold $y_j$, the thresholds increase strictly and the Wronskians of length $l$ are positive above $y_l$. A minor is zero if some $x_i\le y_i$ by the zero rectangle. Otherwise the integration points in $(x_i,x_{i+1})$ can all be chosen above $y_{i+1}$ on a set of positive volume. The smaller determinants are nonnegative elsewhere by induction on the interval above $y_1$.

At fixed $x$, apply the interval argument in $y$ to $f^{(i)}(x-y)$ for $i=0,\ldots,k-1$, restricting to $y<x$ on the half-line. This gives positive initial Wronskians in $x$ of the columns $f(x-y_j)$ wherever all those columns are active. Apply the argument again in $x$, using thresholds on the half-line. This proves the asserted total positivity, including strict log-concavity from the second mixed determinant.

\subsection{A common noise for ordered experiments}
The general strip argument gives a criterion for imposing likelihood-ratio order on several laws by adding the same independent noise. The requirement on the tails of the noise is important. Write $S_b=\{s:|\Re s|<b\}$, allowing also $b=\infty$ from here on for the two-sided problem. Let $B_1,\ldots,B_m$ be holomorphic there, real on the real interval, bounded on each closed smaller strip. Fix an integer $h\ge1$. For $J=(j_1<\cdots<j_k)$ with $1\le k\le h$ put
\[
    d_J(s)=\det\big[(-1)^i B_{j_a}^{(i)}(s)/i!\big]_
                  {0\le i<k,\,1\le a\le k}.
\]
\begin{theorem}\label{p3:noise}
The following conditions are equivalent.
\begin{enumerate}
\item For every such $J$, $d_J(s)>0$ at every real $-b<s<b$.
\item There is a probability law with transform $G$ on $S_b$ such that $G B_j$ are transforms of smooth positive integrable functions $f_j$ and
\[
             \det[f_{j_a}(x_i)]_{1\le i,a\le k}>0
              \qquad(x_1<\cdots<x_k)
\]
for every such $J$.
\end{enumerate}
One can take a centred Gaussian plus independent symmetric compound Poisson noise, with $G$ zero-free. Its density and every $f_j$ can simultaneously be strictly totally positive as translation kernels up to any prescribed finite order $r$. One convolution semigroup works at every sufficiently large time. All transforms here are absolutely convergent throughout $S_b$.
\end{theorem}

For two probability laws write $M_j(u)=\E e^{uX_j}$. Condition 1 at order two is exactly
\[
   \frac{\E X_1e^{uX_1}}{M_1(u)}<
   \frac{\E X_2e^{uX_2}}{M_2(u)}\qquad (|u|<b).
\]
Thus comparing tilted means characterizes when $f_2/f_1$ can be made strictly increasing with the prescribed moments. This follows by taking $B_j(s)=M_j(-s)$, since multiplication of transforms adds independent noise. For example take $X_1$ uniform on $\{0,2\}$ and $X_2$ uniform on $\{1,3\}$. The tilted means always differ by one, while the original masses alternate. A continuous family of output values and several ordered input states are allowed in the determinant test.

\paragraph{Necessity.}\proofmark{noise}
Multiplying every column function by $G$ multiplies $d_J$ by $G(s)^k$ by the triangular product rule. For the transforms of the $f_j$, expand the determinant under the integrals and symmetrize. One obtains the integral over $x_1<\cdots<x_k$ of
\[
 e^{-s\sum x_i}\prod_{a<c}(x_c-x_a)\,
          \det[f_{j_a}(x_i)]\Big/\prod_{i=0}^{k-1}i! .
\]
It is positive. This proves necessity even for noise without a density.

\paragraph{A multiplier with adjustable decay.}
First take $b<\infty$, allowing the determinants to approach zero arbitrarily rapidly at the ends. For $0<t\le b$ choose a nonincreasing bound $M(t)\ge 2$ for the following quantities:
\begin{itemize}
\item the moduli of the $B_j$ and their derivatives through order $h+3$ on $|\Re s|\le b-t$, and $1/d_J(s)$ on the real interval there,
\item the inverse width of a zero-free neighbourhood of that real interval for all $B_j$ and the first three derivatives in modulus of their logarithms on this neighbourhood.
\end{itemize}
These bounds are finite by Cauchy's estimates, positivity and compactness. Choose a concave increasing $g(x)=\sqrt x+g_0(x)$ for $x\ge0$ with $g_0$ concave increasing, $g(0)=0$, $g(x)=o(x)$ and
\[
 U(t)=\int_1^\infty e^{g(x)-tx}\dd x\ge\exp(M(t)^2).
\]
Indeed for $t_j=2^{-j}b$ take $g_0(x)=\sum_{j\ge0}2t_j\min(x,R_j)$ with $R_j>2$ large enough that $t_j(R_j-1)\ge M(t_{j+1})^2$. Integrate on $[R_j-1,R_j]$ when $t_{j+1}\le t\le t_j$. Summability of the slopes gives sublinear growth.

Set
\[
 \Psi(s)=\int_1^\infty e^{g(x)-bx}(e^{sx}+e^{-sx})\dd x,\qquad
 G_N(s)=\exp\{N(s^2+\Psi(s)-\Psi(0))\}.
\]
The Gaussian variance is $2N$. The jumps have intensity $N e^{g(|x|)-b|x|}\dd x$ on $|x|\ge1$. The integral is holomorphic on $S_b$. Write $t=b-|s|$ for real $s$, $w(x)=e^{g(x)-tx}$, $U=U(t)$, $A=2+\Psi''(s)$. With $L=C_0(1+\log U)^2$ for a large fixed $C_0$,
\[
 U\le A\le CUL^2,\qquad \int_L^\infty x^j w(x)\dd x\le1/8
 \quad(0\le j\le 3).
\]
Indeed $\log w$ is uniformly Lipschitz on $[1,\infty)$, so $\sup w\le CU$. Concavity gives $g(x)\le2g(x/2)-(\sqrt2-1)\sqrt x$. Hence $w(x)\le C U^2 e^{-(\sqrt2-1)\sqrt x}$ for $x\ge2$, proving the tail bound. In particular $|\Psi'''(s+iy)|\le CLA$. Thus \eqref{p3:der} holds for $G_N$ and $G_NB_j$ with $V=NA$, $u=C_1/L$ for a sufficiently large constant $C_1$, since $L^2/U$ is bounded and $L/M(t)$ is bounded below. Take the segment constant in \eqref{p3:der} small enough. The first derivative of $\Psi$ tends to the appropriate signed infinity at the two ends, with magnitude at least $U-O(1)$ there.

For $|y|\le 1/L$ the drop $\Psi(s)-\Re\Psi(s+iy)$ is at least $cAy^2$, by integrating $1-\cos(xy)$ up to $L$. At every $y$ it is at least $cU\min(y^2,1)$. In fact the minimum integral of $1-\cos(xy)$ on a unit interval is $1-|\sin(y/2)/(y/2)|$, and $w$ varies by a bounded factor on each such interval.
On $|y|\ge1/L$ this and the Gaussian give a logarithmic drop at least $cN(U/L^2+y^2)$. This dominates $c'N\log(1+Ay^2)$ since $\log(1+A)=O(U/L^2)$. The possible logarithmic gain from $B_j$ is at most $2\log M(t)=O(U/L^2)$, absorbed for large $N$. On $|y|<1/L$ use Taylor's formula for $\Re\log B_j$, whose gain is at most $M(t)y^2/2$. This proves \eqref{p3:four}. Uniform inversion gives the asserted translation minors, smoothness and decay on both sides. The estimates hold for real $N$ sufficiently large.

\paragraph{Noise with all exponential moments.}
For $b=\infty$ omit the term $-bx$ in the definition of $\Psi$ and take the same bounds $M$ on strips of increasing width $p=|s|$, requiring also $M(p)\ge p+2$. Use jump density $N e^{g(|x|)}$ on $|x|\ge1$, where
\[
 g(x)=\sqrt x-\sum_{j\ge0}(x-R_j)_+,\qquad
 w(x)=e^{g(x)+px},\quad U=\int_1^\infty w(x)\dd x .
\]
Choose $R_j\ge 2^{j+2}$ strictly increasing with $\sqrt{R_j-1}\ge M(j+1)^2$, using nondecreasing $M$. Then $g(x)/x\to-\infty$, so the transforms are entire. For $j\le p\le j+1$ integrate up to $R_j$ over the final unit interval, where $g(x)+px\ge\sqrt x$. Thus $U\ge e^{M(p)^2}$.

For $x\ge2$, integrate backwards over length $1/(1+p)$, using $(\log w)'\le p+1$ almost everywhere, to get $w(x)\le C(1+p)U$. On $[1,2]$ this follows directly. The same concavity argument now bounds $w(x)$ for $x\ge2$ by $C(1+p)^2U^2e^{-(\sqrt2-1)\sqrt x}$. This gives the same tail bound for $L=C_0(1+\log U)^2$. On unit intervals up to $\lceil L\rceil$, the oscillation of $\log w$ is at most $p+2+\log_2(1+L)$ by the spacing of the $R_j$. Its exponential is at most $C\sqrt U$. Therefore the bound for the drop at arbitrary $y$ becomes $c\sqrt U\min(y^2,1)$ by summing just these intervals. This suffices since $\log(1+A)+\log M(p)=O(\sqrt U/L^2)$. The small-$y$ argument is unchanged, and the logarithmic derivative is unbounded in both directions. This proves the same inversion estimates on the plane.

\paragraph{The mixed minors.}
The remaining point is the sign of a determinant involving different laws. Use the saddle for $G_N$ alone at $x=-(\log G_N)'(s)$, with $D=NA$ and weight $W_s$ from the inversion argument. Put $a=k(k-1)/2$ and $\Delta(v)=\prod_{i<j}(v_j-v_i)$. Expand the Wronskian with rows of derivatives $0,\ldots,k-1$ of the selected $f_j$ under the integrals. After symmetrizing, its sign is the sign of
\[
 \int_{\R^k}\Delta(v)^2\,R_s(v)
               \prod_{\ell=1}^k W_s(v_\ell)\dd v,\qquad
 R_s(v)=
 \frac{\det[B_{j_c}(s+iv_\ell/\sqrt D)]_{\ell,c}}
 {(-i/\sqrt D)^a\,\Delta(v)\,d_J(s)} .
\]
Indeed the derivative determinant contributes $(i/\sqrt D)^a\Delta(v)$, so the phases cancel. The omitted real factors are positive. The quotient extends through coincidences and $R_s(0)=1$.

To bound the quotient, divide the numerator by the Vandermonde in its complex arguments using successive divided differences of rows. An order $i$ divided difference is the average of the $i$th derivative on convex combinations of its arguments, with uniform simplex weights, divided by $i!$. This follows by iterating the fundamental theorem of calculus. Its difference from the value at the repeated point $s$ is at most $M(t)\max|v_\ell|/\sqrt D$. Expanding by rows and using $1/d_J(s)\le M(t)$ gives
\[
 |R_s(v)-1|\le C_k M(t)^{k+1}\max|v_\ell|/\sqrt{NA}
       \le C'_k\max|v_\ell|/\sqrt N.
\]
The integral tends uniformly to the strictly positive Gaussian integral of $\Delta^2$ by \eqref{p3:four}. The initial Wronskians of every selected list are therefore positive. The interval argument proves the evaluation inequalities and finishes Theorem~\ref{p3:noise}.
\par\endgroup

\begingroup
\piece{II}{Cut prices and the Ingleton factor}{4}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p4:proof:#1]{\ref*{p4:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p4:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\hh}{\widehat h}
\newcommand{\EE}{{\mathcal E}}
\newcommand{\bits}{\{0,1\}}

\section{The two tests}\label{p4:sec1}
Let $S$ be a finite set of readers. A price $h:2^S\to[0,\infty)$ is monotone with $h(\varnothing)=0$. Its Lov\'asz extension on nonnegative vectors is
\[
      \hh(v)=\int_0^\infty h(\{i:v_i>z\})\,dz .
\]
Input $X_j$ is available to readers in $A_j\subseteq S$. Thus reader $i$ knows the coordinates in $S_i=\{j:i\in A_j\}$. We use finite alphabets, finite-dimensional registers and logarithms to base two.

\paragraph{Prediction.}
Let $X_j$ be independent. A public sequence $Y_t$ is a deterministic encoding of all inputs from which they can be recovered. Every reader in $B_t$ can predict $Y_t$ from its coordinates and the past messages, on the support. The test at factor $K\ge1$ asks for
\begin{equation}\label{p4:test}
   \sum_t h(B_t)H(Y_t\mid Y_{<t})\le K\sum_j h(A_j)H(X_j).
\end{equation}
This is the join formulation of the disclosure problem in \cite[\S\S51--52]{b3-i}. Theorem~\ref{p3:protocol} relates the unit test to adaptive classical protocols with imperfect prediction.

\paragraph{Quantum information.}
Fix a full-support product law $\mu$ on the inputs. Under any law $\nu$, prepare an arbitrary joint state of the classical inputs and registers $Q_1,\ldots,Q_T$. Put $Q=Q_1\cdots Q_T$. For $D\subseteq[m]=\{1,\ldots,m\}$ set
\[
 f_0(D)=\KL(\nu_D\Vert\mu_D),\quad
 f_t(D)=I_\nu(X_D;Q_t\mid Q_{<t}),\quad
 \EE(D)=\sum_{t=0}^T f_t(D).
\]
Here $I(U;V\mid R)=H(UR)+H(VR)-H(R)-H(UVR)$ with von Neumann entropy. For an ordering of the inputs let $P_j$ contain the first $j$ coordinates, relabelling so $P_j=[j]$. The second test asks for
\begin{equation}\label{p4:quantum}
   \sum_{t=0}^T\hh((f_t(S_i))_{i\in S})\le
       K\sum_{j=1}^m h(A_j)\big(\EE(P_j)-\EE(P_{j-1})\big).
\end{equation}
It must hold in every order. The strongest order puts larger prices first, by supermodularity of $\EE$ and an adjacent exchange. The weighted right side matters even when a bound using the largest price alone is sufficient for an application.

\paragraph{Ingleton's inequality.}
Use juxtaposition for union. For subsets $A,B,C,D$ put
\begin{align*}
 L&=h(AB)+h(AC)+h(AD)+h(BC)+h(BD),\\
 R&=h(A)+h(B)+h(CD)+h(ABC)+h(ABD).
\end{align*}
The rank inequality of Ingleton \cite{b4-ingleton} is $L\ge R$. On four individual readers the choice of the first unordered pair gives six tests. A directed cut price is the minimum outgoing capacity of a vertex set containing the requested terminals and omitting a fixed sink in a finite directed graph with nonnegative edge capacities. Other terminals are free to lie on either side.

\begin{maintheorem}\label{p4:main}
For at most four readers the following are equivalent.
\begin{enumerate}
\item Prediction holds at factor one.
\item The price is submodular and satisfies the six Ingleton inequalities on four readers, when present.
\item The price is a directed cut price.
\item The quantum test holds at factor one.
\end{enumerate}
For every monotone submodular price the smallest factors $K\ge1$ for \eqref{p4:test} and \eqref{p4:quantum} coincide and equal
\[
       \boxed{\quad\max\{1,\ \max R/L\}\ \le\ 16/15 .\quad}
\]
The inner maximum ranges over the six tests and omits zero denominators. The bound is attained.
\end{maintheorem}

\begin{table}[H]
\pdfbookmark[1]{Table of results}{p4:front-results}
\centering\small
\caption{Table of results. The numbers in the last column link to the proofs.}\label{p4:tab:results}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.228\linewidth} >{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.105\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Proofs\\
\midrule
Four readers & The same sharp factor for both tests, given by six Ingleton ratios and bounded by $16/15$. & \pfat{main}\\
Arbitrary readers & A five-bit test for every four subsets. & \pfat{five}\\
Monotone scores & Sharp factor by directed cuts, with a converse. & \pfat{cuts}\\
Two chains of recipient sets & Every submodular price gives factor one, regardless of the number of readers. & \pfat{chains}\\
Three input types & The unit bound holds without any nesting. & \pfat{three}\\
Lists of reports & Sharp contraction for two sources with arbitrarily many resolutions. & \pfat{menus}\\
Particle samples & Lorentzian occupations and sharp uniform loss on four readers. & \pfat{particles}\\
Matroid ranks & Natural matroids, the V\'amos example and reduction to arbitrarily high connectivity. & \pfat{lift}, \pfat{vamos}, \pfat{girth}\\
\bottomrule
\end{tabularx}
\end{table}

\section{Five independent bits}\label{p4:sec2}
\begin{proposition}\label{p4:five}
For any number of readers, \eqref{p4:quantum} implies \eqref{p4:test} with the same factor, and \eqref{p4:test} implies $R\le KL$ for every four subsets, including overlapping ones. At factor one prediction forces submodularity.
\end{proposition}
\begin{proof}\proofmark{five}
Use $\nu=\mu$ equal to the independent input law on its support and the classical outputs $Q_t=Y_t$. Recovery gives $\EE(D)=H(X_D)$ and each gain on a predicting reader is the whole conditional message entropy. For submodularity disclose the parity of two independent fair bits and then the first bit. The respective predicting sets include the intersection and the union of the input sets.

For the five-bit inequality, assign independent fair bits $u,v,w,x,y$ to $AB,AC,AD,BC,BD$ respectively. In order disclose
\[
   s=u+v+w,\quad t=u+x+y,\quad z=v+x,\quad v,\quad w
\]
over $\mathbb F_2$. Readers in $A$ and $B$ predict the first two respectively. The third is known on $C$ and equals $s+t+w+y$ on $D$. Readers in $B$ recover $v$ from $x,z$ and $w$ from $u,s,v$. Thus the last two sets include $ABC$ and $ABD$. The five outputs recover the inputs and hence are independent fair bits. Their total price is at least $R$.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\coordinate (a) at (0,1.85);\coordinate (b) at (3.2,1.85);
\coordinate (c) at (1.6,3.25);\coordinate (d) at (1.6,.45);
\draw[very thick,navy] (a)--node[above,navy] {$u$}(b);
\draw[sig] (a)--node[above left] {$v$}(c)--node[above right] {$x$}(b);
\draw[rust,very thick] (a)--node[below left] {$w$}(d)--node[below right] {$y$}(b);
\foreach \i/\j in {a/A,b/B,c/C,d/D}
 \node[draw=navy,circle,fill=ice,inner sep=2.3pt] at (\i) {$\j$};
\draw[ax] (4,1.85)--node[above] {$s,t$}(5.1,1.85);
\draw[sea,thick,rounded corners] (5.5,2.08)rectangle(9.48,3.04);
\draw[rust,thick,rounded corners] (5.5,.66)rectangle(9.48,1.62);
\node[sea] at(7.49,2.56){$C:\ z=v+x$};
\node[rust] at(7.49,1.14){$D:\ z=s+t+w+y$};
\draw[ax] (9.85,1.85)--node[above] {$z$}(10.99,1.85);
\node[navy] at(12.38,2.56){$v$ on $ABC$};
\node[navy] at(12.38,1.14){$w$ on $ABD$};
\end{tikzpicture}
\caption{The two vertex parities let $C$ and $D$ compute the same third bit. This common prediction contributes the term $h(CD)$, although there is no input on $CD$.}
\end{figure}

\section{A test with arbitrary monotone scores}\label{p4:sec3}
The following argument isolates the part of the information bound that uses only monotonicity. Consider any nonnegative increasing functions $f_t$ on $2^{[m]}$ vanishing at the empty set. Write $F=\sum_t f_t$. Begin with modular totals $F(D)=\sum_{j\in D}a_j$, $a_j\ge0$. We ask for
\begin{equation}\label{p4:abstract}
 \sum_t\hh((f_t(S_i))_i)\le K\sum_j h(A_j)a_j.
\end{equation}
This test allows all choices of recipient sets and all such scores.

\begin{maintheorem}\label{p4:cuts}
The least factor $K\ge1$ in \eqref{p4:abstract} is the least $K$ for which there is a directed cut price $g$ satisfying $h\le g\le Kh$ pointwise. Either side can be infinite. A finite linear program suffices. For this same factor, \eqref{p4:quantum} holds, more generally with arbitrary increasing scores having supermodular total $F$ in place of $\EE$.
\end{maintheorem}
\begin{proof}\proofmark{cuts}
First use $g$ throughout with unit factor. Choose a minimizing cut $C_j$ for each $A_j$. At a vertex $v$ let $D_v=\{j:v\in C_j\}$. At each threshold of $f_t$, taking the vertices above that threshold gives a feasible cut for the corresponding readers since $S_i\subseteq D_i$. An edge $uv$ of unit capacity contributes at most
\[
  \sum_t(f_t(D_u)-f_t(D_v))_+
    \le F(D_u\cup D_v)-F(D_v)=\sum_{j\in D_u\setminus D_v}a_j .
\]
Sum with capacities. The resulting right side is exactly $\sum_j g(A_j)a_j$. Comparison with $h$ proves sufficiency.

For necessity take one coordinate for every nonempty $A\subseteq S$, writing $J$ for this index set. Use every subset $D\subseteq J$ as a vertex, with sink $\varnothing$ and terminals $S_i=\{A:i\in A\}$. Put nonnegative variables on all directed edges. For each cut $C$ omitting the sink require capacity at least $h(B_C)$, with $B_C=\{i:S_i\in C\}$. For each $A$ require capacity at most $Kh(A)$ on the cut $\{D:A\in D\}$. A feasible solution gives the desired $g$.

If the system is infeasible, Farkas' lemma gives nonnegative $b_C,a_A$ with
\[
  \sum_C b_C h(B_C)>K\sum_A a_A h(A),\qquad
  \sum_{C:U\in C,V\notin C}b_C\le\sum_{A\in U\setminus V}a_A
\]
for every ordered pair $U,V\subseteq J$. Taking $U\subseteq V$ shows that each positive-weight cut is an upset, that is, closed under taking supersets. Thus $f_C(D)=b_C\one_{\{D\in C\}}$ is increasing. For $V\subseteq U$ the edge inequality makes the residual $\sum_{A\in D}a_A-\sum_C f_C(D)$ increasing as well. Appending this residual contradicts \eqref{p4:abstract}. This proves the converse. Finite optima of the linear program are attained.

For supermodular $F$ take $M$ greater than every marginal of $F$ and put $G(D)=M|D|-F(D)$. This is monotone submodular. Write $c_j=G(P_j)-G(P_{j-1})$ and append
\[
              r_j(D)=c_j+G(D\cup P_{j-1})-G(D\cup P_j).
\]
Diminishing returns makes these increasing, zero at the empty set and equal to $c_j$ on sets containing $j$. They sum to $G(D)$ by telescoping. The modular result at unit factor for $g$ gives, after subtracting at least $\sum_j g(A_j)c_j$,
\[
      \sum_t\widehat g((f_t(S_i))_i)
          \le\sum_j g(A_j)(F(P_j)-F(P_{j-1})).
\]
Now compare to $h$ on both sides. This argument also works whenever the unit modular bound is known just for the given input sets and price.

In \eqref{p4:quantum} the scores are increasing by data processing and strong subadditivity \cite{b3-lr}. Their sum is
\[
     \EE(D)=\sum_{j\in D}\mathbb E_\nu[-\log\mu_j(X_j)]-H_\nu(X_D\mid Q),
\]
supermodular by the same entropy inequality. This proves the assertion.
\end{proof}

An initial register $R$ can be included by starting with the score $\KL(\nu_D\Vert\mu_D)+I(X_D;R)$ and conditioning subsequent gains on $R$ as well as the past. For subsequent gains alone, $F(D)=I(X_D;Q\mid R)$ is supermodular if the inputs are independent given classical $R$.

\paragraph{Relation with graph representations.}
The unit modular test on integer data, expanded into unit layers, acts on Boolean input patterns by an order-preserving map conserving Hamming weight. Such maps contract Hamming distance, and conversely conservation and contraction imply order preservation. This is the multimorphism condition of \cite[\S3]{b4-zivny}. The linear program above treats the multiplicative factor and the terminal convention in which only inclusion of the requested readers is imposed.

\section{The optimal factor on four readers}\label{p4:sec4}
\begin{proof}[Proof of Theorem~\ref{p4:main}]\proofmark{main}
We use the four-variable cone description in \cite[pp.~455--459]{b4-hammer}. The normalized monotone submodular cone satisfying all six Ingleton inequalities has 35 generating rays. A cap of height $k$ means replacing a function $f$ by $\min(k,f)$.
\begin{center}\small
\begin{tabularx}{.99\linewidth}{@{}Xr@{}}
\toprule Function on the requested set $U$ & Count\\\midrule
A singleton indicator $\one_{\{i\in U\}}$ & 4\\
$\min(k,|U\cap T|)$ for $2\le |T|\le4$, $1\le k<|T|$ & 17\\
Count two specified readers jointly as one, the other two singly, then cap at two & 6\\
Give one reader weight two, the others weight one, then cap at two & 4\\
Cap the count of three readers at two, add twice the fourth indicator and cap at three & 4\\
\bottomrule
\end{tabularx}
\end{center}
Each indicator is a terminal edge to the sink. For sums use independent copies of the component graphs, giving each original terminal a sufficiently expensive edge to each copy of itself. Thus the components can choose additional terminals independently. To cap, make the former sink an intermediate vertex and connect it to a new sink by an edge of the cap height. The minimum either keeps the old cut or takes every vertex except the new sink. This realizes every ray and every nonnegative combination. Fewer than four readers can be padded by dummy readers. Proposition~\ref{p4:five} and Theorem~\ref{p4:cuts} now give the unit equivalence.

The full monotone submodular cone has six further rays. One such $v$ gives value two on singletons, three on pairs except $CD$, four on $CD$ and four on all larger sets. Relabel for the others. This ray has $L=15$, $R=16$ for its marked inequality, and $L-R=1$ in each other orientation. The 35 earlier rays have nonnegative slack throughout. Consequently $R/L\le16/15$ and at most one inequality can fail.

Suppose one fails with deficit $d=R-L>0$. In any conic expansion of $h$ the coefficient of the corresponding $v$ is at least $d$. Increase just the five pair entries of $L$ by amounts
\[
                         e_U=d\,h(U)/L.
\]
The increments are nonnegative and sum to $d$. Call the result $g$. To verify submodularity it suffices to see that $dv$ remains monotone submodular after these additions. A modified pair originally had slack $d$ to each containing triple. In an elementary inequality
\[
  h(Ti)+h(Tj)\ge h(T)+h(Tij),\qquad i,j\notin T,\quad i\ne j ,
\]
a changed entry on the right can only be the upper pair for $T=\varnothing$ or the lower pair for $|T|=2$. Both have slack $d$ on $dv$. Each other Ingleton inequality has slack at least $d$ on $h$ since the sum of its slack and the marked slack is nonnegative on every ray. Its slack drops by at most $d$. The failed inequality becomes equality. Therefore $g$ is a directed cut with
\[
                     h\le g\le(R/L)h.
\]
Theorem~\ref{p4:cuts} proves the upper bound and the five-bit protocol attains it. Taking $h=v$ proves sharpness of the uniform constant. A zero $L$ forces $R=0$ by subadditivity.
\end{proof}

The accompanying integer computation independently enumerates the two cones after subtracting the modular part. It uses the four nonnegative marginals $h(S)-h(S\setminus\{i\})$. Removing these leaves a monotone submodular function constant on all triples and the full set, since these are the smallest marginals. Thus the remaining cone has eleven coordinates.

\section{Many readers with restricted recipient sets}\label{p4:sec5}
In this section the price is any monotone submodular function. We prove the unit modular bound only on the given list of recipient sets. This suffices for \eqref{p4:quantum} by the last part of Theorem~\ref{p4:cuts}. Repeated sets may be merged in the modular test by evaluating each score on unions of whole groups, with group weights added.

\begin{theorem}\label{p4:chains}
If the recipient sets can be covered by two inclusion chains, \eqref{p4:quantum} holds with $K=1$, with no bound on either chain length or the number of readers.
\end{theorem}
\begin{proof}\proofmark{chains}
Each reader belongs to a prefix of each chain listed in decreasing order. Its pattern is a grid point $(s,t)$ in $\{0,\ldots,m_1\}\times\{0,\ldots,m_2\}$. A level set of an increasing score is an upset $U$ on this grid. Put $H(U)=h(\{i:(s_i,t_i)\in U\})$. Define a linear functional $W$ on grid functions by
\[
       W(\one_{\uparrow x})=H(\uparrow x)
\]
for principal upsets $\uparrow x=\{y:y\ge x\}$, which form a triangular basis through their indicators.

List the minimal points $x_1,\ldots,x_l$ of $U$ in order of increasing first coordinate. Their second coordinates strictly decrease. Intersecting each new rectangle with all previous ones taken together gives exactly the overlap with its predecessor. Hence
\[
 H(U)\le\sum_{j=1}^l H(\uparrow x_j)
       -\sum_{j=2}^l H(\uparrow(x_{j-1}\vee x_j))=W(\one_U).
\]
The inequality uses submodularity at every union. The equality is the same computation for indicators. Integrating over levels and summing over scores gives the functional applied to their total. For a modular total each summand is a multiple of a principal indicator, so its value is exactly the input price.
\end{proof}

The same proof works on a finite join semilattice of patterns when each input is a principal upset and each level set admits an ordering of its minimal points in which the overlap of the next principal upset with the previous union is always its overlap with a single earlier one. The ordering need only exist for levels that occur in the modular test.

\begin{theorem}\label{p4:three}
If there are at most three distinct recipient sets, the unit conclusion holds for every number of readers.
\end{theorem}
\begin{proof}\proofmark{three}
Pad the merged input list with zero-weight coordinates to length three. A nonzero layer is the indicator of one of the 18 nonempty upsets on the nonempty subsets of $[3]$. Let $y_U$ be the total weight of layer $U$. The sum is modular precisely when four M\"obius coefficients vanish. In the matrix $M$ of these constraints,
\[
   M_{D,U}=\sum_{T\subseteq D}(-1)^{|D|-|T|}\one_U(T),
       \qquad |D|\ge2.
\]
The empty pattern belongs to no layer. The rays of $My=0,\ y\ge0$ have support at most five, since on a support of size $s$ the columns must have rank $s-1$. Conversely a positive one-dimensional kernel gives a ray. Up to permuting coordinates the following table lists them. Encode a subset by its binary mask with bits $1,2,4$. A string denotes the minimal masks of an upset, so $12$ means first or second and $3$ means first and second. The right column gives replacements of the two indicated upsets by their intersection and union, starting from the indicated copies of $1,2,4$.
\begin{center}\small
\begin{tabular}{@{}clll@{}}
\toprule Copies & Layers & Orbit & Replacements\\\midrule
$100$& $1$ &3& none\\
$110$& $3,12$ &3& $1+2$\\
$111$& $7,356,124$ &1& $1+2,\ 3+4,\ 12+34$\\
$111$& $7,12,34$ &3& $1+2,\ 3+4$\\
$111$& $3,56,124$ &3& $1+2,\ 12+4$\\
$112$& $7,56,34,124$ &3& $1+2,\ 3+4,\ 12+4$\\
$112$& $7,56,14,24$ &3& $1+4,\ 5+2,\ 25+4$\\
$112$& $5,6,34,124$ &3& $1+4,\ 2+4,\ 14+24$\\
$122$& $7,6,25,34,124$ &3& $1+2,\ 3+4,\ 2+4,\ 12+24$\\
$122$& $7,36,56,24,124$ &3& $1+2,\ 3+4,\ 2+34,\ 12+4$\\
$222$& $7,35,36,56,124,124$ &1& $1+2,\ 3+4,\ 1+34,\ 2+14,\ 12+4$\\
$222$& $7,7,356,12,14,24$ &1& $1+2,\ 3+4,\ 1+4,\ 5+2,\ 25+34$\\
$222$& $7,7,16,25,34,124$ &1& $1+2,\ 3+4,\ 1+4,\ 5+2,\ 12+14$\\
$222$& $3,5,6,356,124,124$ &1& $1+2,\ 1+4,\ 2+4,\ 12+14,\ 16+24$\\
\bottomrule
\end{tabular}
\end{center}

For reproducibility, the enumeration in \texttt{price\_cones.py} runs the following integer procedure. For each support of size $s=1,\ldots,5$, take each choice of $s-1$ rows, compute the vector of alternating maximal minors and change its sign if necessary. Retain a strictly positive vector only if all four rows annihilate it, then divide by the common divisor. This finds every ray by the rank condition, including the singleton supports by the empty determinant convention. It gives 32 distinct rays. Each replacement in the table decreases or preserves the total price by submodularity. The reader sets associated to intersection and union are precisely the corresponding intersection and union of reader sets. Taking nonnegative combinations proves the theorem.
\end{proof}

\section{Quantum contraction for lists of reports}\label{p4:sec6}
The distinction between an input and a report matters if readers can request different resolutions. Let each input $X_j$ pass through a channel producing a finite list $Z_j$. Given $X$, the channels act independently on their respective inputs, independently of $Q$. Reader $i$ sees the first $l_{ij}$ entries of every list. Call its whole observation $W_i$. For an observation $U$ let
\[
     \EE(U)=\KL(\nu_U\Vert\mu_U)+I_\nu(U;Q)
\]
with the induced reference law. Use $\EE_R$ when the register is $R$. Write $A_{ja}=\{i:l_{ij}\ge a\}$, $w_{ja}=h(A_{ja})$, and $d_{ja}=w_{ja}-w_{j,a+1}$, taking weight zero beyond the list. Set
\[
 \kappa_j=\sup \frac{\sum_a d_{ja}\EE_R(Z_{j,\le a})}{\EE_R(X_j)}.
\]
The supremum uses one input law with one finite quantum register $R$ throughout the menu, with positive denominator. An empty supremum is zero. Let $V$ denote the left side of \eqref{p4:quantum} evaluated on the observations $W_i$ with their induced references.

\begin{theorem}\label{p4:menus}
For any ordering of the inputs,
\[
 V\le K\sum_j\kappa_j\big(\EE(X_{\le j})-\EE(X_{<j})\big)
   \le K(\max_j\kappa_j)\EE(X).
\]
For every monotone submodular price one may take $K=1$ when the sets $A_{ja}$ form two chains or take at most three distinct values. In particular this covers two sources and arbitrarily many resolutions and readers. For four readers take the factor of Theorem~\ref{p4:main}. That factor is sharp for the first inequality uniformly over lists for each price. For the last inequality the best universal factor over all monotone submodular prices on four readers is $16/15$. In each unit case $\max_j\kappa_j$ is the optimal coefficient of $\EE(X)$ for the given channels.
\end{theorem}
\begin{proof}\proofmark{menus}
Consider the lattice of all choices of one prefix per list. The scores are increasing on it and their total is supermodular. Indeed the reference cross-entropy is a sum over included entries of expected negative log conditional reference probabilities given earlier entries of that list. This is modular on prefixes. Conditional entropy given $Q$ is submodular by strong subadditivity. Work on the reference support.

For two chains or three types the modular tests above apply on this lattice. Within a chain of equal recipient sets keep list order. In the two-chain case assign each distinct set to one chain, putting equal sets together. If one list spans both chains, the unrestricted rectangular grid may include invalid prefixes. To avoid this, use the sublattice generated by the true reader patterns, with bottom and top adjoined. It lies in the grid, is closed under coordinatewise intersection and union and consists entirely of valid prefixes. Every nonempty input upset on this sublattice is principal, since it is closed under intersection. The rectangle proof uses only joins and the order of the minimal points, so it applies unchanged.

For three types the valid reader patterns may form a proper sublattice of the Boolean cube. We can avoid an extension problem as follows. If any two distinct types are comparable, the two-chain case applies. Otherwise within each list all nonempty entries have the same recipient type, so a union of any whole types is a valid prefix after dropping unread suffixes. The three-type proof applies directly.

For a directed cut use the inclusion-minimal optimal cuts for all the sets $A_{ja}$. They are nested within a list, by applying cut submodularity to the union and intersection for nested requests. The vertex patterns are therefore valid prefixes, and the edge proof of Theorem~\ref{p4:cuts} works on this lattice. In every case use the residual functions of that theorem on the full prefix lattice along the path processing one list at a time. They require only unions with path prefixes and diminishing returns. For the two-chain case restrict the resulting modular total and scores to the smaller lattice \emph{after} appending the residuals. For four readers use the majorant $g$ of Theorem~\ref{p4:main} before comparing the nonnegative chain increments to those weighted by $Kh$.

Summing by parts inside each list now bounds $V$ by
\[
      K\sum_{j,a} d_{ja}\big(\EE(Z_{<j},Z_{j,\le a})-\EE(Z_{<j})\big).
\]
Each difference is $\EE_{QZ_{<j}}(Z_{j,\le a})$ by independence of the reference lists. The single-input definition followed by data processing on $X_{<j}$ proves the bound. A single active input with one register approaches $\kappa_j$ since divergence and information are ordered in the same way by prefix length, and $\hh$ is linear on this order cone. This gives optimality in the unit cases.

For sharpness of the weighted inequality use five one-entry identity channels with the input sets and outputs of Proposition~\ref{p4:five}. Then $\kappa_j=h(A_j)$, each entropy increment is one, and the score is at least $R$. For the exceptional price $v$ all five coefficients are three, so the maximum bound also attains $16/15$.
\end{proof}

\begin{corollary}\label{p4:particles}
Suppose each input is an occupation of size $r_j$ with homogeneous Lorentzian reference generating polynomial, and reports are particles drawn in uniformly random order without replacement. In the unit cases of Theorem~\ref{p4:menus} the sharp coefficient of $\EE(X)$ uniformly over these references is
\[
                \max_j\hh((l_{ij}/r_j)_{i\in S}).
\]
For four readers the factor from Theorem~\ref{p4:main} suffices in front of this expression. The universal multiplier $16/15$ is sharp already for one-particle binary occupations.
\end{corollary}
\begin{proof}\proofmark{particles}
The complete particle-deletion inequality proved in Corollary~\ref{p3:particles} gives $\EE_R(Z_{j,\le a})\le(a/r_j)\EE_R(X_j)$ for every register. Sum by parts. For equality take $r_j$ independent choices from disjoint pairs and record one choice in $R$. The prefix contains that pair with probability $a/r_j$. The final statement follows from the five-bit example.
\end{proof}

\section{Matroid ranks and the general separation question}\label{p4:sec7}
Let $h$ be an integer polymatroid on $S$, that is, a normalized monotone submodular function with integer values. Replace each reader $i$ by a disjoint block $B_i$ of at least $h(\{i\})$ elements. Write $B(T)=\bigcup_{i\in T} B_i$. The formula
\begin{equation}\label{p4:natural}
       r(U)=\min_{T\subseteq S}\{h(T)+|U\setminus B(T)|\}
\end{equation}
gives a matroid rank on the new readers. With minimal block sizes this is the natural matroid \cite{b4-naturalref}. Indeed it is normalized, monotone, integral and bounded by cardinality. Submodularity follows by testing union and intersection of minimizing sets, since each penalty is a directed cut indicator on the joint variables $(U,T)$. Also $r(B(T))=h(T)$ by subadditivity on the missing blocks and monotonicity. We allow empty blocks only at loops.

\begin{theorem}\label{p4:lift}
For arbitrary finite $S$, $r$ passes the unit prediction test if and only if $h$ does. The same equivalence holds for the unit quantum test. The optimal factor for the abstract monotone test is unchanged. In particular for an integer polymatroid on at most four elements the optimal prediction and quantum factors of the entire expanded matroid are the ratio in Theorem~\ref{p4:main}, with no bound on block sizes.
\end{theorem}
\begin{proof}\proofmark{lift}
Using only unions of whole blocks transfers lower bounds from $h$ to $r$ in all tests. For the abstract upper bound let $h\le g\le Kh$ with $g$ a directed cut. Attach each new reader by a unit edge to its original terminal, now an internal vertex. The new price is \eqref{p4:natural} with $g$ in place of $h$. Indeed for fixed old requested vertices one pays the edges for missing blocks, and any extra old vertices in the minimizing cut can only reduce this payment. Conversely take all old terminals present in any feasible new cut. The price is between $r$ and $Kr$. Theorem~\ref{p4:cuts} proves the assertion about monotone scores. For four original readers Theorem~\ref{p4:main} and the five-bit lower bound give the full factor claim.

To transfer unit tests without a cut hypothesis, let input $j$ be available to a subset $U_j$ of the expanded readers and choose $T_j$ minimizing \eqref{p4:natural} there. Put $D_i=\{j:i\in T_j\}$ and $S_u=\{j:u\in U_j\}$. For every nonnegative vector $v$ on the new readers and every such vector $y$ on the old readers, levelwise substitution in \eqref{p4:natural} gives
\[
    \widehat r(v)\le\hh(y)+\sum_i\sum_{u\in B_i}(v_u-y_i)_+ .
\]
Start with independent classical inputs and successive registers $Q_t$. Put $f_t(D)=I(X_D;Q_t\mid Q_{<t})$. Use $v_u=f_t(S_u)$ and $y_i=f_t(D_i)$. By the chain rule,
\[
 \sum_t(f_t(S_u)-f_t(D_i))_+
 \le I(X_{S_u\setminus D_i};Q\mid X_{D_i})
 \le\sum_{j\in S_u\setminus D_i}H(X_j).
\]
The last inequality uses nonnegative conditional entropy for a classical input given quantum information. Thus whenever the old gain bound with right side $\sum_j h(T_j)H(X_j)$ holds, the expanded bound follows with $\sum_j r(U_j)H(X_j)$.

For the classical test apply Theorem~\ref{p3:protocol} to adaptive disclosures. Deliver inputs to the sets $T_j$ then disclose the given messages. The history-averaged gain prices dominate the prices of the averaged vectors by convexity of $\hh$ for submodular $h$. This gives the required old gain bound. The expanded gain bound in turn dominates the prediction price.

For the quantum assertion \eqref{p4:quantum} gives the old gain bound by taking the product reference itself. When the registers also recover all inputs, the chain increments are exactly $H(X_j)$. We recall why the resulting independent-input bound suffices for all tilted laws. Under $\mu$ emit a flag $Z$ with success probability $\lambda\nu(x)/\mu(x)$ given $x$, for $\lambda$ small. On success emit the prescribed registers, on failure constants, and finally emit copies of $X_j$ in the desired order. Each copy contributes at least $r(U_j)H_\mu(X_j\mid ZQX_{<j})$. Subtract these contributions. The remaining budget is the sum weighted by $r(U_j)$ of increments of $I_\mu(X_D;ZQ)$ along the order, by independence. Now
\[
 I_\mu(X_D;Z)=\lambda\KL(\nu_D\Vert\mu_D)+O(\lambda^2),\qquad
 I_\mu(X_D;ZQ)=I_\mu(X_D;Z)+\lambda I_\nu(X_D;Q).
\]
The first expansion follows from the failure law $(\mu_D-\lambda\nu_D)/(1-\lambda)$ and full support. Each post-flag gain is multiplied by $\lambda$. Divide by $\lambda$ and pass to the limit using continuity of the finite Lov\'asz extension. This proves \eqref{p4:quantum} for $r$.
\end{proof}

\begin{corollary}\label{p4:vamos}
For the rank of the V\'amos matroid on all eight readers, the sharp factors in prediction, quantum information and the abstract monotone test equal $16/15$.
\end{corollary}
\begin{proof}\proofmark{vamos}
Take the exceptional ray $v$ in the proof of Theorem~\ref{p4:main}, with four blocks of size two. Formula \eqref{p4:natural} gives the uniform rank-four function except on the five four-element sets $AB,AC,AD,BC,BD$ consisting of two whole blocks, where it gives three. This is the V\'amos matroid \cite{b4-oxley}. Apply Theorem~\ref{p4:lift}. The same example gives the sharp factor for the maximum single-input bound with identity channels, by taking these five sets as the recipients.
\end{proof}

\begin{theorem}\label{p4:girth}
Fix any positive integer $g$. The implication from unit prediction to the unit quantum inequality for all prices is equivalent to that implication for matroid ranks with girth and cogirth both greater than $g$ and connectivity function satisfying
\[
          r(U)+r(V)-r(U\cup V)\ge\min(g,|U|,|V|)
\]
on every partition into $U,V$.
\end{theorem}
\begin{proof}\proofmark{girth}
Suppose a price passes prediction and fails the quantum inequality on a finite instance. It is submodular. The cone of prices passing prediction contains every coverage function
\[
                    h_C(A)=\one_{\{C\cap A\ne\varnothing\}},\qquad
                    \varnothing\ne C\subseteq S,
\]
since these are cut prices. They form a basis of the space of normalized set functions. Indeed evaluating a linear combination at $S$ and subtracting its evaluation at $S\setminus A$ recovers the subset sums of the coefficients on $C\subseteq A$, which determine them by inversion. Add a small positive multiple of their sum to the proposed counterexample. This gives an interior point of the prediction cone. The strict violation persists by continuity on the fixed instance. Approximate by a rational interior point preserving it and scale to an integer polymatroid with every singleton greater than $g$. We may also ensure
$h(T)+h(S\setminus T)-h(S)\ge g$ for every nontrivial partition. The added coverage function for $C=S$ makes all these finitely many slacks strictly positive before scaling.

Take $|B_i|=h(\{i\})+g$ in \eqref{p4:natural}. Every set of size at most $g$ is independent since a nonempty $T$ already costs more than $g$. Deleting any $g$ elements leaves at least $h(\{i\})$ elements in every block, hence preserves full rank. This proves the girth and cogirth bounds.

Choose minimizers $T,T'$ in \eqref{p4:natural} for $U,V$. If the two sets miss a block together, every element of each missed block is charged once. By subadditivity the missed blocks pay at least $h(S)-h(T)-h(T')+g$ in total. If $T,T'$ cover $S$ with overlap, submodularity gives a surplus of at least $h(T\cap T')>g$. When they partition $S$ into nonempty sets use the scaled slack. If one is empty and the other is $S$, the corresponding entire side $U$ or $V$ is charged. This proves the connectivity bound. Theorem~\ref{p4:lift} carries the counterexample to this rank function.
\end{proof}

\paragraph{Separating prices.}
The five-reader case follows from the linear rank cone on five subspaces (Theorem~\ref{p2:five}). The linear program gives a sufficient certificate. A separating price must pass every deterministic test. Fanizza's conditioned violations of classical entropy inequalities \cite{b4-fanizza} concern a different class of inequalities.
\par\endgroup

\begingroup
\piece{III}{One conditioning register and the five-reader theorem}{2}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p2:proof:#1]{\ref*{p2:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p2:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\hh}{\widehat h}
\newcommand{\EE}{\mathcal E}
\newcommand{\cl}{\mathsf P}
\newcommand{\qu}{\mathsf Q}
\newcommand{\mc}{\mathsf C}
\newcommand{\dual}{h^\perp}

\section{Prediction and observation}\label{p2:sec1}
Suppose two readers know one independent fair bit each. Neither can predict their parity. Once the parity is announced, either reader can predict the first bit. Even in this example, the price of an announcement depends on which readers can predict it together. What happens to a bound on the price of the transcript when observations reveal only partial information?

A finite set $S$ of readers has a monotone price $h:2^S\to[0,\infty)$ with $h(\varnothing)=0$. Reader $i$ knows the coordinates of $X=(X_1,\ldots,X_m)$ in $D_i=\{j:i\in A_j\}$, where $A_j\subseteq S$. We use finite alphabets and registers, and logarithms to base two. Put
\[
 \hh(v)=\int_0^\infty h(\{i:v_i>u\})\,du,\qquad v_i\ge0.
\]
For submodular $h$ this is convex and subadditive. It is the maximum of $b\cdot v$ over $b\ge0$ with $\sum_{i\in U}b_i\le h(U)$ for all $U$. Successive increments of $h$ in decreasing order of $v_i$ give a maximizer.

\paragraph{Classical prediction $\cl$.}
For independent inputs, let the transcript $Y_1,\ldots,Y_l$ be a deterministic encoding that recovers all inputs. Every reader in $B_t$ predicts $Y_t$ from the past and its coordinates on the support. Require
\begin{equation}\label{p2:cp}
   \sum_t h(B_t)H(Y_t\mid Y_{<t})\le \sum_j h(A_j)H(X_j).
\end{equation}
This is the join form of the prediction inequality in \cite[\S\S51--52]{b3-i}. For prices arising from the intersection lengths there, subtracting the intersection price from its empty-set value reverses the inequality because the transcript recovers the independent inputs.

\paragraph{Quantum observations $\qu$.}
For a joint classical-quantum state with independent classical inputs $X_j$ and arbitrary registers $Q_1,\ldots,Q_l$, require
\begin{equation}\label{p2:qi}
 \sum_t \hh\big((I(X_{D_i};Q_t\mid Q_{<t}))_i\big)
       \le \sum_j h(A_j)H(X_j).
\end{equation}
Here conditional mutual information uses von Neumann entropies. The registers can be entangled. Each term in the vector is nonnegative by strong subadditivity. The classical transcript shows $\qu\Rightarrow\cl$, and $\cl$ forces submodularity by disclosing the parity of two independent bits followed by one of them. Their predictors include the intersection and the union of the input sets respectively.

A \emph{directed cut price} is the least outgoing capacity of a vertex set that contains the requested terminals and excludes a fixed sink. A polymatroid is a normalized monotone submodular function. The linear rank of $U$ for a family of subspaces $V_i$ is $\dim\sum_{i\in U} V_i$.

\begin{maintheorem}[Five readers]\label{p2:five}
On at most five readers the following classes coincide.
\begin{enumerate}
\item Prices passing $\cl$.
\item Prices passing $\qu$.
\item Directed cut prices.
\item The closed cone of subspace rank vectors.
\item Polymatroids satisfying Ingleton's inequalities and the 24 inequalities of Dougherty, Freiling and Zeger, in all permutations.
\end{enumerate}
It suffices in $\cl$ to test linear messages on at most thirteen independent fair bits.
\end{maintheorem}
The equivalence of the last two classes is due to Dougherty, Freiling and Zeger \cite[\S4]{b2-dfz}. We use their extreme-ray count. The new steps are the tests by disclosure and a directed cut construction for every ray.

\paragraph{Why one quantum register suffices.}
Take three registers $Q_1,Q_2,Q_3$. Conjugate the last two by independent uniform Weyl operators with classical keys $K_2,K_3$. Write $\widetilde Q_j$ for the conjugated register and deliver $R=Q_1\widetilde Q_2\widetilde Q_3$ first. The second observation reveals $K_2$. Its effect on the two hidden systems is shown below.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\normalsize}]
\node[navy] at (0,1.32) {$Q_1$};
\node[navy] at (4.1,1.32) {$\widetilde Q_2$};
\node[navy] at (9,1.32) {$\widetilde Q_3$};
\draw[navy,thin] (-.58,1.85) -- (-.58,2) -- (9.65,2) -- (9.65,1.85);
\node[above,navy] at(4.5,2){$R$};
\draw[navy,thick,->](0,1)--node[right]{\small retain}(0,-.38);
\draw[sea,thick,->](4.1,1)--node[right]{\small undo with $K_2$}(4.1,-.38);
\draw[rust,thick,densely dashed,->](9,1)--node[right]{\small average over $K_3$}(9,-.38);
\node at(0,-.76){$Q_1$};
\node[sea] at(4.1,-.76){$Q_2$};
\node[rust] at(9,-.76){$I_{d_3}/d_3$};
\node at(6.6,-.76){$\otimes$};
\draw[sea,thin](-.58,-1.13)--(-.58,-1.29)--(4.75,-1.29)--(4.75,-1.13);
\node[below,sea] at (2.09,-1.31) {\small original joint marginal with $X_D$};
\node[below,rust] at (9,-1.31) {\small independent of $X_D Q_1 Q_2$};
\node at(4.65,-2.5){$H(X_D\mid R K_2)= H(X_D\mid Q_1 Q_2)$};
\end{tikzpicture}
\caption{The second observation. The unknown key erases correlations with the third register, even when the original registers were entangled. Revealing that key at the next step restores the third register. The same encoding works at every step and for every subset $D$ of the inputs.}\label{p2:fig:key}
\end{figure}

Theorem~\ref{p2:condition} combines this identity with compression. It places the classical and quantum questions on the same family of joint laws. What changes is the conditioning in a single entropy inequality.

\begin{table}[H]
\pdfbookmark[1]{Table of results}{p2:front-results}
\centering\small
\caption{Table of results. The numbers in the last column link to the proofs.}\label{p2:tab:results}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.228\linewidth} >{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.105\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Proofs\\
\midrule
At most five readers & Classical and quantum bounds, directed cuts and linear ranks coincide. Thirteen independent fair bits suffice for the classical test. & \pfat{five}, \pfat{flags}\\
Arbitrary joint laws & One quantum register suffices to preserve every prefix. Compression gives an equivalent family of entropy inequalities. & \pfat{basic}, \pfat{condition}\\
Binary matroids & Both tests hold precisely when $M(K_4)$ is excluded as a minor. Four bits detect the obstruction. & \pfat{binary}\\
Correlated private records & At fixed length, interleaving private deliveries costs the same optimal factor. For unrestricted length this extends to finite classical trees. & \pfat{delivery}\\
Any polymatroid & Reversing the observations preserves the excess for the dual price. & \pfat{reverse}\\
Up to seven elements & The two further obstructions $P_7$ and its dual obey the quantum bound through three registers. & \pfat{smallmat}, \pfat{seven}\\
Four registers & One order survives on $P_7$. A conditional copy proves the classical bound. Its error bounds the quantum excess. & \pfat{four}, \pfat{middle}, \pfat{pseven}\\
Ternary matroids & Reduction to two experiments, resolved by Theorem~\ref{p5:tern}. & \pfat{tern}\\
Selected times & Simultaneous linear realizations at any fixed number of times leave the directed cut bound sharp. & \pfat{local}\\
Matroid ranks & Testing cyclic flats suffices. Principal extensions preserve the bounds. & \pfat{flat}, \pfat{principal}\\
All lengths & The quantum criterion is equivalent to positivity on permutation representations. Matchings on subsets give a linear model. & \pfat{orbit}, \pfat{split}\\
Any separation & There is a nonbinary example of the same length with cyclic flats all unions of blocks and arbitrarily large girth and cogirth. & \pfat{univ}\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{The stronger test $\mc$.}
For the directed cut characterization we also use increasing scores $f_t$ on subsets of $[m]$, vanishing at the empty set, with modular sum $\sum_t f_t(D)=\sum_{j\in D}a_j$. Require
\[
         \sum_t\hh((f_t(D_i))_i)\le\sum_j h(A_j)a_j.
\]
By Theorem~\ref{p4:cuts}, a price passes $\mc$ exactly when it is a directed cut price. To see sufficiency take minimizing cuts for the $A_j$ and let $D_v$ list the cuts containing vertex $v$. Threshold each score on the $D_v$. An edge $uv$ pays at most $\sum_t(f_t(D_u)-f_t(D_v))_+\le\sum_{j\in D_u\setminus D_v}a_j$. 

For necessity take one coordinate for every nonempty $A\subseteq S$, writing $J$ for this index set. Use every subset $D\subseteq J$ as a vertex, with sink $\varnothing$ and terminals $S_i=\{A:i\in A\}$. Put nonnegative variables on all directed edges. For each cut $C$ omitting the sink require capacity at least $h(B_C)$, with $B_C=\{i:S_i\in C\}$. For each $A$ require capacity at most $h(A)$ on the cut $\{D:A\in D\}$. The first constraints bound the resulting price below by $h$. The cuts indexed by $A$ give the reverse inequalities.

If the system is infeasible, Farkas' lemma gives nonnegative $b_C,a_A$ with
\[
  \sum_C b_C h(B_C)>\sum_A a_A h(A),\qquad
  \sum_{C:U\in C,V\notin C}b_C\le\sum_{A\in U\setminus V}a_A
\]
for every ordered pair $U,V\subseteq J$. Taking $U\subseteq V$ shows that each positive-weight cut is an upset, that is, closed under taking supersets. Thus $f_C(D)=b_C\one_{\{D\in C\}}$ is increasing. For $V\subseteq U$ the edge inequality makes the residual $\sum_{A\in D}a_A-\sum_C f_C(D)$ increasing as well. Appending this residual contradicts the defining bound of $\mc$. This proves the converse.

Appending copies of all inputs at the end of a quantum history makes its sum modular, so $\mc\Rightarrow\qu$.

\section{Two reductions for independent inputs}\label{p2:sec2}
\begin{lemma}\label{p2:basic}
In $\qu$ one may require independent uniform inputs and final recovery. Equivalently, for any product reference $\mu$ of full support, any input law $\nu$ with registers $Q=Q_1\cdots Q_l$, and any ordering with prefixes $P_j=[j]$, one has
\begin{align}
 &\hh((\KL(\nu_{D_i}\Vert\mu_{D_i}))_i)
  +\sum_t\hh((I_\nu(X_{D_i};Q_t\mid Q_{<t}))_i)\notag\\
 &\hspace{12mm}\le \sum_j h(A_j)(\EE(P_j)-\EE(P_{j-1})),\qquad
 \EE(D)=\KL(\nu_D\Vert\mu_D)+I_\nu(X_D;Q).\label{p2:strong}
\end{align}
The classical analogue of \eqref{p2:qi} with arbitrary stochastic public messages is equivalent to $\cl$. One may even evaluate the gain prices conditionally at each classical history and then average.
\end{lemma}
\begin{proof}\proofmark{basic}
For rational product inputs generate each from a separate uniform index $U_j$. Emit the prescribed registers and copies of the inputs, then reveal the indices. Before this last step the information in a subtuple of indices is exactly that in the corresponding inputs. Each index now contributes at least $h(A_j)H(U_j\mid X_j)$, which cancels its excess cost. Approximation gives all product laws.

For \eqref{p2:strong} start at $\mu$ and emit a binary flag with success probability $\lambda\nu(x)/\mu(x)$ at $x$. On success emit the given registers and on failure constants. Append the inputs in order. Subtract their gains, at least $h(A_j)H_\mu(X_j\mid\text{flag},Q,X_{<j})$ each. For every $D$ the flag gives $\lambda\KL(\nu_D\Vert\mu_D)+O(\lambda^2)$ bits, since the failure law differs from $\mu$ by $O(\lambda)$ on the finite support. Later gains before recovery are multiplied by $\lambda$. Divide by $\lambda$ and take the limit, using independence at $\mu$. Conversely \eqref{p2:strong} implies \eqref{p2:qi} at $\nu=\mu$ by nonnegative conditional entropy of a classical register.

For the classical assertion realize the stochastic channel by adding one independent unassigned seed, for instance a finite table of random choices for every input. Take $N$ independent copies. At a node of public history with probability $p>0$, group the copies reaching it. Given the indices reaching it, their records are independent copies of the conditional law. Let $Y$ denote its next message. Hash each possible message string independently to a uniform binary string. For $n$ visits a reader with record $R$ lists strings of conditional probability at least $2^{-n(H(Y\mid R)+\epsilon)}$. The true string lies in the list with probability tending to one. At prefix length $\lceil n(H(Y\mid R)+2\epsilon)\rceil$ the chance of a spurious collision is at most $2^{-n\epsilon}$. Include an observer with empty record. Thus each reader predicts every code bit after its prefix, up to the observer's length.

Process the finitely many nodes in fixed order. Use lengths based on $\lceil N(p+\epsilon)\rceil$ so the slots and predictor sets are deterministic. Declare failure for a visit count outside $N(p\pm\epsilon)$ or any decoding error, choosing $\epsilon$ below half the smallest positive $p$. The union bound and averaging fix codes with failure probability $o(1)$. Send a failure bit first with no predictors and use constants in coded slots on failure. On success all specified predictions hold on the support since the observer decodes every previous node. Reveal all inputs and seeds at the end without predictors.

The code slots number $NH(Y_1,\ldots,Y_l)+O(\epsilon N)+O(1)$ by the chain rule. Their joint entropy given the flag is at least $NH(Y_1,\ldots,Y_l)-o(N)$, since the flag costs at most one bit and the failed strings cost $O(N)$ bits each. The sum of the deficits from one bit per slot, weighted by prices, is therefore at most $h(S)(O(\epsilon N)+o(N))$. Dividing \eqref{p2:cp} by $N$ and letting $\epsilon$ decrease gives the expected suffix price at the nodes, namely $\hh$ of the conditional gains followed by averaging. Jensen gives the version pricing average gains. Deterministic transcripts give the converse.
\end{proof}

\section{Arbitrary laws with a common conditioning register}\label{p2:sec3}
Assume $h$ is a polymatroid. Write $a(D)=\sum_{i\in D}a_i$. A recovering history of length $k$ has residual tables
\[
       H_0(D)=a(D),\qquad H_j(D)=H(X_D\mid Q_1\cdots Q_j)
                    \quad (1\le j\le k),\qquad H_k=0,
\]
with $a_i=H(X_i)$ for independent inputs. Its gains are successive drops of these tables. The next result allows an arbitrary correlated law between the two endpoints.

\begin{maintheorem}[Common conditioning]\label{p2:condition}
Fix the assignments and $k\ge2$. Choose any $k$ vectors $b_j$ from the base polytope of $h$, that is, the nonnegative vectors bounded on each set by its price and with total $h(S)$. Write $b_j(A)=\sum_{i\in A}b_{ji}$. The unit quantum bound on $k$ registers is equivalent to the following family of inequalities over those choices.
\begin{equation}\label{p2:law}
  \sum_{j=1}^{k-1}\sum_{i\in S}(b_{j+1,i}-b_{ji})H_j(D_i)
  \le\sum_{l=1}^m (h(A_l)-b_1(A_l)) H_1(\{l\}).
\end{equation}
Here $X$ has an \emph{arbitrary joint law} and $Q_1,\ldots,Q_{k-1}$ are arbitrary finite registers. For the classical mutual information bound the same statement holds with $Q_1$ constant and all remaining registers classical. In the quantum criterion only $Q_1$ need be quantum. In fact every quantum history, even before compression, admits a fully separable realization with the same inputs and the same information at every prefix, using classical registers after the first. The test uses prices of the average gains at each time. In either case independent uniform inputs suffice in the original bound without increasing the number of registers.
\end{maintheorem}

\begin{proof}\proofmark{condition}
Include recovery in the last register, which can only increase its gains. Fix the $b_j$ and sum the successive drops by parts. The desired bound becomes \eqref{p2:law} with $a_l$ in place of $H_1(\{l\})$. This is implied by \eqref{p2:law} since $h(A_l)-b_1(A_l)\ge0$. For classical registers the first message can be fixed and the resulting inequalities averaged. Maximizing over the $b_j$ gives the original bound by the greedy formula.

For necessity we approximate \emph{all} the tables in \eqref{p2:law} at once, including the singletons on the right. Take $N$ copies. For each coordinate separately choose a deterministic compression $C_l$ of $X_l^N$ into a cyclic alphabet of log size $NH_1(\{l\})+o(N)$ decodable with vanishing error using $Q_1^N$. This is the direct part of the classical compression theorem with quantum side information of Devetak and Winter \cite[Theorem 1]{b2-dw}. In the classical version with constant $Q_1$ ordinary source coding suffices. By data processing and Fano's inequality,
\[
        0\le H(X_l^N\mid C_l Q_1^N)=o(N).
\]
There is no need to perform different decodings on the same system. Strong subadditivity on the original state gives, for every $D$ and $1\le j<k$,
\[
 0\le NH_j(D)-H(C_D\mid Q_{\le j}^N)
    = H(X_D^N\mid C_D Q_{\le j}^N)
    \le \sum_{l\in D}H(X_l^N\mid C_l Q_1^N)=o(N).
\]
Add independent uniform shifts $K_l$ in the cyclic alphabets and use $U_l=C_l+K_l$ as the new inputs. They are independent uniform variables. Put \emph{all} shifts and $Q_1^N$ in the first register, then use the other copied registers and finally reveal $U$. This joint state defines a channel from $U$ by conditioning. For $j\ge1$ the remaining entropy of $U_D$ is precisely the displayed entropy of $C_D$. At time zero the singleton entropies are the log alphabet sizes. Apply the assumed bound to these inputs and divide by $N$. This proves \eqref{p2:law}.

\paragraph{Releasing the keys.} We apply the calculation in Figure~\ref{p2:fig:key} to the whole history.
For each later $Q_j$ of dimension $d_j$ draw an independent uniform pair $K_j=(a,b)$ modulo $d_j$. Conjugate that register by the Weyl unitary
\[
              |u\rangle\longmapsto e^{2\pi ibu/d_j}|u+a\bmod d_j\rangle .
\]
This is the randomization used in private quantum channels \cite{b2-weyl}. Include all conjugated registers together with $Q_1$ in one register $R$. The subsequent public registers are just $K_2,K_3,\ldots$ in order. For each $s\ge1$,
\[
          H(X_D\mid R K_2\cdots K_s)=H(X_D\mid Q_1\cdots Q_s).
\]
Undo the conjugations with public keys. For each still hidden key use the identity
\[
 \frac1{d^2}\sum_{a,b=0}^{d-1}(W_{ab}\otimes I)\rho(W_{ab}^*\otimes I)
   =\frac{I_d}{d}\otimes\operatorname{Tr}_1\rho .
\]
Averaging $b$ kills off-diagonal blocks and averaging $a$ equalizes the diagonal blocks. Thus the undisclosed systems factor out, even with all inputs and earlier registers as side information. The known keys are independent of the decoded marginal. This proves the prefix identity, including recovery. Only $R$ is quantum, so the resulting state is separable across the delivered registers and classical inputs.

For classical histories the same construction uses ordinary random shifts and a classical $R$. In \eqref{p2:law} use it only through $k-1$. Thus with $Y_2,\ldots,Y_{k-1}$ classical, the two tests differ only in whether the entropy inequality with $Q_1$ constant is required to survive common quantum conditioning. The keys can be taken independent and uniform, independent of $X$ before conditioning on $R$. Even the $X_i$ may be taken independent uniform in the conditioned test, by the preceding compression argument applied first. In the unconditioned classical inequality the variables must be allowed an arbitrary joint law.
\end{proof}

In particular the quantum reversal below works even at fixed length. The compression argument also identifies the closure of the residual tables, allowing an overall scale. One can raise any initial singleton above $H_1(\{l\})$ by independent bits disclosed at the first step. These are the only additional initial weights possible by data processing.

\section{Reversing the registers}\label{p2:sec4}
Let $m_i\ge h(\{i\})$ and set
\[
           \dual(A)=h(S\setminus A)-h(S)+\sum_{i\in A}m_i.
\]
This is the usual polymatroid dual with upper bounds $m_i$. For a matroid take all $m_i=1$. Applying the operation twice with the same bounds returns $h$.

\begin{theorem}\label{p2:reverse}
For every polymatroid, $\qu(h)$ is equivalent to $\qu(\dual)$. Given independent uniform inputs and a recovering quantum history, there is a recovering history with complementary input assignments for which the excess of the left side of \eqref{p2:qi} over the right, using $\dual$, is identical. The same invariance holds for $\mc$. Both equivalences preserve the number of registers.
\end{theorem}
\begin{proof}\proofmark{reverse}
Write $J=[m]$ and $D^c=J\setminus D$. At stage $t$ let $f_t(D)=I(X_D;Q_t\mid Q_{<t})$, $b_t=f_t(J)$. We will realize, in reverse order, the scores
\begin{equation}\label{p2:complement}
         f'_t(D)=b_t-f_t(D^c).
\end{equation}
They are increasing and have sum $H(X_D)$. For $0\le v_i\le b$, integration of complementary level sets gives
\[
 \widehat{\dual}(b\one-v)
      =\hh(v)-b h(S)+\sum_i m_i(b-v_i).
\]
In the new assignment reader $i$ sees $D_i^c$. The extra terms on summing this display cancel the change from $h(A_j)$ to $\dual(S\setminus A_j)$ in the budget. This also proves the assertion for $\mc$ since \eqref{p2:complement} is already admissible there.

For the realization, purify the conditional state at $x$ to $|\phi_x\rangle$ on $QW$. Make each uniform input alphabet a cyclic group, write $G$ for their product, and let $u$ be uniform on the product of the character groups. Conditional on $u$ prepare
\[
       |\psi_u\rangle=|G|^{-1/2}\sum_x u(x)|x\rangle_Z|\phi_x\rangle_{QW}.
\]
First emit $ZW$ and then $Q_l,Q_{l-1},\ldots,Q_1$. When $R=Q_{\le t}$ remains hidden let $L$ be everything emitted so far. Averaging all phases dephases $Z$, so
\[
             H(L)=H(X_J,R).
\]
Indeed the block at $x$ has the entropy of $R$ in $|\phi_x\rangle$. With $u_D$ fixed only $X_{D^c}$ is dephased. For each fixed value of $X_{D^c}$ the superposition before tracing $R$ is pure and its marginal on $R$ is the conditional mixture over $X_D$, since $Z$ contains $x$. Hence $H(L\mid u_D)=H(X_{D^c},R)$ and
\[
 I(u_D;L)=H(X_J\mid R)-H(X_{D^c}\mid R).
\]
At the start this equals zero by recovery. On moving $Q_t$ out of $R$ it increases by \eqref{p2:complement}. At the end the phase states are orthogonal by character orthogonality, so they recover $u$. Combine the first zero-gain output with the next output. Theorem~\ref{p2:condition} gives the fixed-length equivalence for arbitrary product inputs. One register is immediate by recovery.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.01cm,y=1cm]
\foreach \i/\s in {0/ZW,1/Q_l,2/\cdots,3/Q_{t+1},4/Q_t,5/Q_{t-1},6/\cdots,7/Q_1}{
 \ifnum\i<4 \fill[sea!13] (1.42*\i,0)rectangle+(1.38,.82);
 \else \fill[navy!9] (1.42*\i,0)rectangle+(1.38,.82);\fi
 \node at (1.42*\i+.69,.41){$\s$};}
\draw[rust,very thick] (5.66,-.14)--(5.66,1);
\draw[->,rust,thick](5.66,1.09)--(7.08,1.09);
\node[sea]at(2.83,-.42){emitted $L$};
\node[navy]at(8.52,-.42){hidden $R$};
\end{tikzpicture}
\caption{Moving $Q_t$ from $R$ to $L$ changes both $H(X_J\mid R)$ and $H(X_{D^c}\mid R)$. Keeping the coherent label $Z$ makes their difference valid at every cut of the same state.}
\end{figure}

Fanizza \cite{b4-fanizza} uses purification and Fourier measurement to realize dual entropy vectors and to violate classical entropy inequalities under quantum conditioning. The history version here uses one encoding for every prefix. In particular a classical violation at the dual price yields a quantum violation at the original price. A counterexample to closure of $\cl$ under duality would settle the general implication negatively.

\section{Five readers}\label{p2:sec5}
\begin{proposition}\label{p2:flags}
Every price passing $\cl$ satisfies all 24 inequalities (1)--(24) of \cite{b2-dfz} on any five subsets of readers, including overlapping subsets.
\end{proposition}
\begin{proof}\proofmark{flags}
Write $A,B,C,D,E$ for the five subsets and concatenate letters for union. Evaluate $I(A;B\mid C)$ as $h(AC)+h(BC)-h(ABC)-h(C)$. In each inequality subtract the left side from the right, expand and cancel. The positive terms give input sets, the negative terms output sets. Repetitions count. The two lists have equal length $n$. A binary invertible $n$ by $n$ matrix $M$ gives a test if, for every letter in output set $t$, row $M_t$ lies in the span of earlier rows and the coordinate vectors of the inputs containing that letter. This suffices even if a reader belongs to several letters. On independent fair bits the outputs are then independent fair bits and \eqref{p2:cp} is the desired inequality.

For inequality (1) assign $u_1,\ldots,u_7$ in order to $AB, AC, BC, AD, BD, CE, DE$. The rows are
\[
\begin{array}{c|rrrrrrr}
\text{predictors}&C&D&B&AE&CDE&ABD&ABC\\\hline
\text{indices added modulo two}&236&457&135&67&7&5&3
\end{array}
\]
The first three rows sum to $u_1+u_2+u_4+u_6+u_7$. Each reader in $A$ can subtract the first three of these inputs. Each reader in $E$ has $u_6,u_7$ directly.

The full finite certificates are in \texttt{five-protocols.tsv} (also printed with the ray constructions on p.~\pageref{certificates} and the following pages). Each row gives the source inequality, ordered input and predictor sets and the binary matrix by decimal row masks, with column one the low bit. For each required prediction erase the known columns in the current and earlier rows, reduce against the earlier rows by binary elimination, and test for zero. Separately reduce the unmodified matrix and test for rank $n$. The supplied \texttt{five\_readers.py} also expands the displayed inequalities and compares all coefficients. There are 206 independent rows across 24 tests and 515 individual predictions. The largest $n$ is thirteen.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p2:five}]\proofmark{five}
The other inequalities in the five-variable description \cite[\S4]{b2-dfz} are elemental polymatroid inequalities and four forms of Ingleton under permutation. The latter hold on arbitrary groups by the five-bit protocol of Proposition~\ref{p4:five}. In detail, for inputs $u,v,w,x,y$ on $AB,AC,AD,BC,BD$, use $u+v+w,u+x+y,v+x,v,w$ on $A,B,CD,ABC,ABD$ over the binary field. This and Proposition~\ref{p2:flags} prove necessity.

It remains to put every generating ray into $\mc$. Start with $h(U)=\one_{\{U\cap T\ne\varnothing\}}$, a single unit edge to a sink reached from the terminals in $T$. We may permute, add and scale such prices. We may cap any resulting price at a positive height by placing an edge of that capacity from its old sink to a new sink. For addition, use separate copies with sufficiently expensive edges from each terminal to its copies, so each component can choose its minimizing side independently. We may also dualize by Theorem~\ref{p2:reverse}, taking the current singleton values for the bounds.

\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Orbit size&1&5&10&12&15&20&30&60&120\\
Number of orbits&4&9&16&2&4&12&19&78&18\\\bottomrule
\end{tabular}
\end{center}
The construction table \texttt{five-rays.tsv} uses these operations in order. Five initial rows are indicator prices, 81 are capped sums, and 76 are duals. Each vector gives the 31 nonempty coordinates in binary order, $A$ the low bit. Each triple gives a rational weight, an earlier index, and the permutation listing which input bits to read in positions one through five. The cap height is the last entry of the target. For example one of the two size-twelve orbits is obtained by summing the five indicators of edges of a pentagon and capping at four. The other is its dual.

Form the 1,905 distinct rows from the elemental inequalities and the permutations of (1)--(24) and (36)--(39) in \cite{b2-dfz}. For each of the 162 vectors check its construction coordinate by coordinate, primitivity over the integers, nonnegative pairing with every row, and rank at least 30 on the rows with pairing zero. For the last check elimination modulo 1009 gives a nonzero minor over the integers. This proves extremality, since the nonzero vector itself is in the kernel. Enumerate the 120 relabellings and check disjointness of the orbits. The table above records the results of these checks by \texttt{five\_readers.py}. The total of 7,943 distinct rays exhausts the published count \cite[\S4]{b2-dfz}. No numerical linear programming output enters the verification.

The cone is pointed, and positive combinations of its rays pass $\mc$. The implications in Section~III.1 finish the proof. Fewer readers can be padded by dummy readers.
\end{proof}

\begin{research}\label{question-1}
On six readers do directed cut prices exhaust the cone of prices passing every classical prediction test? If the inclusion is strict, can a rational price outside the directed cut cone still satisfy all the quantum tests?
\end{research}

\section{Which assignments need to be tested?}\label{p2:sec6}
For a matroid $M$ on $S$, let $r$ be its rank. A cyclic flat is a flat whose restriction has no coloop. A coloop belongs to every basis. Both $\cl$ and $\qu$ descend to minors. Deletion simply omits readers. For contraction by $C$ add $C$ to every input set and every predictor set in a recovering classical test. The added price cancels by recovery. In a recovering quantum test each reader in $C$ has gain $I(X;Q_t\mid Q_{<t})$, at least every other gain. Integrate levels and cancel the same constant price. Lemma~\ref{p2:basic} applies.

\begin{theorem}\label{p2:flat}
To check either test on a matroid rank it suffices to use one independent input per proper nonempty cyclic flat, assigned to that flat. In the classical case allow stochastic public messages with the mutual information prices in \eqref{p2:qi}. One may use independent uniform inputs of arbitrary finite sizes in both cases.
\end{theorem}
\begin{proof}\proofmark{flat}
For each assignment $A_j$ close it and remove the coloops of the resulting restriction. The remainder $F_j$ is still closed, since none of the removed coloops is spanned by the rest. It is cyclic, and
\[
             r(A_j)=r(F_j)+|A_j\setminus F_j|.
\]
Indeed all removed coloops have to occur in every spanning set. Replace the assignments by $F_j$. Write $E_i$ for the resulting index sets at the readers. In either stochastic test put $f_t(D)=I(X_D;Q_t\mid Q_{<t})$. The old prices are bounded by the new prices plus
\[
  \sum_i\sum_t\big(f_t(E_i\cup D_i)-f_t(E_i)\big)
  =\sum_i I(X_{D_i\setminus E_i};Q\mid X_{E_i})
  \le\sum_j|A_j\setminus F_j|H(X_j).
\]
Here we used subadditivity, monotonicity and the singleton price bound one.

Empty assignments can be averaged into the channel. If a full assignment occurs, put all full inputs together as $U$. Split the gain by the chain rule, first taking the common gain in $U$ and then conditioning on it. Adding a common constant to a vector adds precisely that constant times $r(S)$ to its price. The total common gain is at most $H(U)$. The conditional gains are bounded by averaging the prices for fixed $U$ using convexity and independence. Finally merge identical assignments into one coordinate. The uniform approximation argument of Lemma~\ref{p2:basic} works on the same fixed list, as does the converse to the classical coding assertion when we start from $\cl$ on all assignments.
\end{proof}

Together with Theorems~\ref{p4:chains} and~\ref{p4:three} this proves both tests whenever the proper cyclic flats lie in two inclusion chains or number at most three. One can also reduce the number of effective readers by grouping those with the same pattern on the retained inputs. The induced price on unions of the groups passes $\cl$ whenever the original does, by duplicating knowledge. Thus five different nonempty reader patterns suffice for the implication by Theorem~\ref{p2:five}. Readers with empty patterns receive zero gain.

\section{A nonlinear obstruction on six readers}\label{p2:sec7}
\begin{theorem}[Binary matroids]\label{p2:binary}
For a binary matroid $M$, its rank passes $\cl$ if and only if it passes $\qu$. Both conditions are equivalent to representability of the rank by a directed cut, and to exclusion of $M(K_4)$ as a minor.
For arbitrary matroids the minor exclusion is necessary. Every subspace rank over a finite field passes all linear disclosure tests on independent uniform symbols over that field.
\end{theorem}

\begin{proof}\proofmark{binary}
The binary gammoid characterization of Brylawski and Ingleton, recalled in \cite[\S4]{b2-ox}, identifies the minor-free binary matroids with gammoids. Their ranks are maximum numbers of vertex-disjoint directed paths from specified starts to a fixed target set. Split each vertex into an entrance and exit joined by a unit edge, use sufficiently large capacities for the original arcs and connect target exits to a sink. The max-flow min-cut theorem gives the required directed cut. Thus it remains to refute $\cl$ on $M(K_4)$.

Label the six readers by pairs of $A,B,C,D$, identifying a pair with the \emph{opposite} edge of $K_4$. Each reader sees the two corresponding independent fair bits, denoted $a,b,c,d$. The three pairs through any one letter have rank two, as they form a triangle after taking opposites. Every other triple has rank three. The total budget is eight.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.95cm,y=.95cm]
\foreach \xa/\ttl/\edges in {0/{First message}/{BC,BD,CD},4.35/{Second message}/{AC,AD},8.7/{First residual split}/{AB,AC,BD}}{
\begin{scope}[xshift=\xa cm]
\coordinate (A) at (0,2);\coordinate (B) at (2,2);
\coordinate (C) at (0,0);\coordinate (D) at (2,0);
\foreach \u/\v in {A/B,A/C,A/D,B/C,B/D,C/D}
  \draw[navy!16] (\u)--(\v);
\ifdim\xa pt<1pt
\draw[sig] (B)--(C)--(D)--cycle;
\else\ifdim\xa pt<5pt
\draw[sig] (C)--(A)--(D);
\else
\draw[sig] (C)--(A)--(B)--(D);
\fi\fi
\foreach \i in {A,B,C,D}\node[draw=navy,fill=ice,circle,inner sep=2.3pt] at (\i){$\i$};
\node[navy] at (1,2.65){\ttl};
\end{scope}}
\end{tikzpicture}
\caption{The highlighted pairs are the readers charged at each step. In these labels a triangle has rank three, while three edges through a single letter have rank two.}
\end{figure}

Announce
\[
 Y=\begin{cases}c& b=0,\\d& b=1,\end{cases}
 \qquad Z=a\oplus b\oplus c\oplus d.
\]
Readers $BC,BD,CD$ each gain half a bit about $Y$. The first two know the selected bit half the time. The third knows the answer when $c=d$. These readers have rank three, so the price is at least $3/2$.

The bit $Z$ is fair even given $Y$. Given $Y$, each of $AC,AD$ gains
\[
       1-\tfrac34 H_2(1/3)=H_2(1/4)-\tfrac12
\]
about $Z$, where $H_2$ denotes binary entropy. Indeed, if $c\ne Y$ then $b=1,d=Y$ are known. If $c=Y$ then three equiprobable possibilities remain for $(b,d)$, with the parity split two to one. The argument for $d$ interchanges the branches. The two readers are independent in the matroid.

Conditional on $Y,Z$, flip $c,d$ by $Y$ and $a$ by $Z$. Each reader can implement the flips on its own bits. The four equally likely strings in order $a,b,c,d$ are
\[
                0000,\qquad 1100,\qquad 0110,\qquad 1001 .
\]
Announce whether the string is the first, then whether it is the second if necessary, and distinguish the last two if necessary. The corresponding predictions can be made by $AB,AC,BD$, then $AB,AD,CD$, then $AB,AC,BC$, respectively. Each triple has rank three. Thus both residual bits are charged at three. The total gain is at least
\[
 \boxed{\quad 6+\tfrac32+2(H_2(1/4)-\tfrac12)
       = 8+ \tfrac12\log_2(32/27)>8.\quad}
\]
Lemma~\ref{p2:basic} yields failure of deterministic prediction, allowing larger inputs for its coding step. The four bits themselves violate the classical mutual information inequality.

Finally let $h$ be represented by subspaces $V_i$ over a field, and consider a linear test on independent uniform symbols over that finite field. For each input coordinate vector $e_j$ form the subspace $e_j\otimes\sum_{i\in A_j}V_i$ and let $L$ be their direct sum. Its dimension is the budget in field symbols. Ignore dependent outputs. For each independent new row $y_t$, project the first tensor factor modulo the earlier rows. A predictor $i$ expresses $y_t$ modulo these rows using its known coordinates. Thus the projected $L$ contains the image of $y_t\otimes\sum_{i\in B_t}V_i$, and its dimension falls by at least $h(B_t)$ on killing $y_t$. Summing the drops proves the test. The same argument works for a representation over any extension of the input field. The incidence matrix represents the graphic rank over every field.
\end{proof}

\paragraph{An inequality on six arbitrary sets.}
The experiment also gives a test for a general price. Use six sets of readers indexed by pairs $ij$ of letters. For a collection $L$ of pairs let $h[L]$ be the price of the union of their sets. Let $E$ be all six pairs, $S_i$ the three pairs through $i$, $v=H_2(1/4)-1/2$ and $w=1/2-v$. Then $\cl$ implies
\begin{align*}
 \sum_i h[S_i]\ \ge\ &h[E]+w h[E\setminus\{AB\}]\\
 &+v\big(h[BC,BD,CD]+h[AC,AD]\big)\\
 &+\tfrac12\big(h[AB,AC,BD]+h[AB,AD,BC,CD]\big).
\end{align*}
For $Y$ the additional gains on $AC,AD$ are $w$ each. For $Z$ the two gains are $v$. In the first residual split each reader outside the predicting triple gains $H_2(1/4)-1/2$ by sharing its projection of $0000$ with one more string. In the next split $BC$ also predicts the bit. The analogous gain is $H_2(1/3)-2/3$ for each of the other two readers. Weight the latter by $3/4$ and the final full prediction by $1/2$. The coefficient of $h[E]$ is $v+(3/4)H_2(1/3)=1$. Overlaps only enlarge a reader's available information. Thus linear tests over all fields together miss a necessary inequality for classical prediction.

\paragraph{The gap from arbitrary monotone scores.}
For these four inputs the largest abstract gain at unit input weights is nine. Use four indicators on coordinate sets, namely containment of all four, containment of a pair in $AB,AC,BD$, containment of a pair in $AD,BC,CD$, and nonemptiness. Their sum is cardinality since each triple contains a pair from each path. The prices are $0,3,3,3$. Conversely split all scores into threshold layers. If a layer contains $k$ singletons then its number of pairs minus their rank is at least $3k/4$. For $k=1$ it contains a dependent triple. For $k=2,3,4$ it contains at least $5,6,6$ pairs respectively. Total pair mass is twelve and singleton mass four, giving the upper bound. This argument alone says nothing about attaining nine by quantum observations.

\begin{corollary}\label{p2:tern}
Among ternary matroids, equality of the class passing $\cl$ with the gammoids is equivalent to failure of $\cl$ in both of the following tests. Use independent inputs $A,B,C,D,E$ and seven readers with coordinate lists
\[
          AD,\ AE,\ BD,\ BE,\ CD,\ CE,\ ABC
\]
in the first test and their complements in the second. In the first, take rank three with the five input sets as its only dependent triples. In the second use its dual. The budgets are twice and three times total input entropy respectively. For $\qu$ a failure on either test gives a failure on both.
\end{corollary}
\begin{proof}\proofmark{tern}
The first matroid is $P_7$. For example, with columns $a,\ldots,g$ in that order, use the ternary matrix
\[
 \begin{pmatrix}1&0&0&2&1&1&0\\0&1&0&1&1&0&1\\0&0&1&1&0&1&1\end{pmatrix}
\]
of \cite{b2-sage}. The dependent triples are $abe,acf,adg,bcg,def$. Order the readers $b,e,c,f,g,d,a$. The only proper nonempty cyclic flats are those triples. In the dual they are their complements, of rank three, as follows from the dual rank formula. Theorem~\ref{p2:flat} therefore gives precisely the two tests. Oxley \cite[Theorem 4.1]{b2-ox} shows that the excluded minors within ternary matroids are $M(K_4),P_7,P_7^*$. Use Theorem~\ref{p2:binary}, minor closure and the directed cuts for gammoids. The quantum assertion follows from Theorem~\ref{p2:reverse}.
\end{proof}

\section{Small matroids and principal extensions}\label{p2:sec8}
Both tests in Corollary~\ref{p2:tern} fail at unrestricted length by Theorem~\ref{p5:tern}. Thus $\cl$ and $\qu$ both characterize ternary gammoids. The number of observations needed for failure remains of interest.

A principal extension adds $e$ freely to the span of a set $T$. Its rank on the old ground set is $r$ and
\[
           r'(A\cup e)=\min\{r(A)+1,r(A\cup T)\}.
\]

\begin{proposition}\label{p2:principal}
Principal extension preserves each of $\cl,\qu,\mc$. In a minor-minimal matroid separating $\cl$ from $\qu$, every element belongs to at least two incomparable cyclic flats, and the same is true in the dual.
\end{proposition}
\begin{proof}\proofmark{principal}
For each assignment containing $e$ choose a minimizing term. For the first term drop $e$ and charge an extra unit, and for the second replace $e$ by $T$. Let $D$ be the indices originally seen by $e$, and $D'$ the indices using the second term. Every element of $T$ sees $D'$ after replacement, and every original reader retains its indices. At each level of an increasing score $f$ above zero, the old rank pays for the new request including $e$ as soon as the level is below $f(D')$, because the old request then contains $T$. Above that level one extra unit suffices whenever $e$ is requested. Integrating costs at most $f(D)-f(D')$ extra. The sum of these differences is bounded by the extra input budget, by modularity in $\mc$ and by the chain rule for independent inputs in the other tests. Use Lemma~\ref{p2:basic} for the classical case.

If the cyclic flats containing a noncoloop $e$ have a least member $F$, then $M$ is a principal extension of $M\setminus e$ on $F\setminus e$. Indeed every set spanning $e$ without containing it contains the other elements of a circuit through $e$. Its closure contains the closure of that circuit, a cyclic flat, hence $F$. Conversely $F\setminus e$ spans $e$. Loops and coloops can be removed separately, since their effects are zero or modular. A minimal separation therefore has no such element. If the dual has a principal deletion, its dual minor is a contraction of $M$, which passes $\cl$ and by minimality passes $\qu$. Apply quantum duality, principal extension and quantum duality again. This proves the last assertion without assuming classical duality.
\end{proof}

\begin{theorem}\label{p2:smallmat}
For matroids on at most six elements the four conditions of Theorem~\ref{p2:binary} are equivalent, without any field assumption. On seven elements only $P_7$ and $P_7^*$ need further testing by this argument.
\end{theorem}
\begin{proof}\proofmark{smallmat}
Consider a smallest minor of a non-cut matroid whose rank is still not a cut. By Theorem~\ref{p2:reverse} and Proposition~\ref{p2:principal} neither it nor its dual has a principal deletion, a loop or a coloop. In particular both are simple, since a parallel extension is principal. Pass to the dual if needed to make the rank at most three. Rank at most two is impossible by the cut description for uniform ranks, since a simple rank-two matroid is uniform. In rank three every point must lie on at least two lines of size at least three. These lines are exactly the proper nonempty cyclic flats.

On at most six points a point lies on at most two such lines, since lines through it are otherwise disjoint. With $n$ points and $l$ such lines we have $3l\le2n$ and $n\le\binom l2$ since each point is determined by its two lines. This forces $n=6,l=4$. The four triples meet in six different points, giving $M(K_4)$.

On seven points the same count rules out degree two everywhere. Some point is on three lines. These are triples partitioning the other points into pairs. Every further line of size at least three must be a transversal of all three pairs, and the transversals must cover all six points. If two meet, the two lines through the central point on the other pairs complete a restriction $M(K_4)$, contrary to minimality. Thus exactly two disjoint transversals occur, giving $P_7$ as in Corollary~\ref{p2:tern}. Taking duals preserves $M(K_4)$ up to isomorphism and exchanges the last two candidates. Theorem~\ref{p2:binary} excludes every matroid containing $M(K_4)$ from $\cl$.
\end{proof}

\paragraph{Consequences for measurements.}
In Theorem~\ref{p4:menus}, the sharp single-source coefficient for a list of nested reports now gives the sharp overall maximum whenever the price passes $\cl$ on five readers or is a binary matroid rank passing $\cl$. Indeed the proof for a directed cut applies. The same holds on the natural matroid of any integer price on five readers passing $\cl$, by the block construction of Theorem~\ref{p4:lift}. The number of readers after expanding the blocks can be arbitrarily large.

\section{The two seven-element tests}\label{p2:sec9}

\begin{theorem}\label{p2:seven}
The best factors for $\mc$ on $P_7$ and $P_7^*$ are $13/12$ and $19/18$ respectively. Both ranks satisfy the unit quantum inequality on every history with at most three registers, of arbitrary finite dimensions. Consequently on matroids of size at most seven, $\cl$ implies the quantum inequality through three registers.
\end{theorem}
\begin{proof}\proofmark{seven}
The reduction in Theorem~\ref{p2:flat} works for $\mc$ at any factor at least one. For the singleton corrections use modularity of the sum. Remove empty inputs by restricting the scores to the others. If $U$ is the set of full inputs, subtract the common scores $f_t(U)$ and use $D\mapsto f_t(D\cup U)-f_t(U)$. Identical patterns can be merged by taking all associated coordinates together. This leaves the seven reader patterns of Corollary~\ref{p2:tern}.

For $P_7$ take weights $(2,1,1,1,1)$ on $A,B,C,D,E$. Use the following six indicator scores, specified by the minimal sets on which they equal one.
\[
\begin{array}{c|l|r}
 &\text{minimal sets}&\text{price}\\\hline
1&A,\ BC,\ BD&3\\
2&ACDE&0\\
3&A,\ B,\ C,\ D,\ E&3\\
4&AD,\ CD,\ AE&3\\
5&AB,\ AC,\ BE,\ CE,\ DE&3\\
6&ABC,\ ABDE&1
\end{array}
\]
Their sum on $D'$ is $|D'|+\one_{\{A\in D'\}}$, so the gain is thirteen at cost twelve. For the reverse bound, use the matrix
\[
 \Lambda=\begin{pmatrix}0&0&-3\\0&0&3\\-2&2&0\\4&1&0\end{pmatrix},
 \qquad \lambda(D')=\Lambda_{|D'\cap ABC|,|D'\cap DE|},
\]
with indices starting at zero. For every upset $U$ omitting the empty set,
\[
    6r(\{i:D_i\in U\})\le \sum_{D'\in U}\lambda(D').
\]
This is a finite check. Start with the empty upset. Process nonempty masks in decreasing binary order, keeping all choices and also adjoining the current set to every choice already containing all its strict supersets. This gives $7,580$ cases. The check and the six lower scores are in \texttt{disclosure\_checks.py}. The sum of $\lambda$ over sets containing each given coordinate is thirteen. Integrating over the levels of the scores and summing proves the upper bound. Reversal preserves additive excess while replacing $2\sum a_j$ by $3\sum a_j$ on the complementary assignments. This gives the other factor.

\paragraph{Short histories.}
The following finite argument uses only increasing scores with modular sum for which every partial sum is supermodular. This last condition holds because $F_j(D')=I(X_{D'};Q_{\le j})$ is the difference of a modular entropy and a submodular conditional entropy. We can append recovery within the last register, increasing its gains. The reduction of Theorem~\ref{p2:flat} preserves the number of registers, since fixing a full input gives a history of the same length. To handle the dual, reverse the scores algebraically by \eqref{p2:complement}. When $p$ original stages remain, the reversed prefix is $a(D')-F_p(J)+F_p(J\setminus D')$, still supermodular. This preserves length and excess for arbitrary input entropies. Thus it suffices to check $P_7$.

Normalize total input entropy to one, the zero case being immediate. Each price is the maximum over the thirty bases of the sum of their three gains. Merge adjacent stages with the same maximizing basis. Linearity on that common maximizing region preserves the sum of prices. For each remaining sequence of $k$ bases, bound the sum on those bases by two. For $k=1$ the claim follows from the modular sum. For $k=2,3$ the check in \texttt{short\_histories.py} is as follows.

Take nonnegative variables $x=(f_j(D'),a_i)$, indexed over all 32 masks at each stage and the five inputs. Use the valid equalities $Ax=e_0$ consisting of one row
$\sum_j f_j(\varnothing)+\sum a_i=1$
and one row $\sum_j f_j(D')-\sum_{i\in D'}a_i=0$ for each nonempty mask. The first row uses $f_j(\varnothing)=0$. Use $Tx\le0$ for increasing scores and elementary supermodularity of every proper prefix. To form the negative objective vector $c$ start at zero and subtract one at the mask of every reader in the chosen basis at each stage. Verify integers $d>0,u,v,w$ with
\[
     dc=T^tu+A^tv+w,\quad u\le0,\quad w\ge0,\quad v_0\ge-2d .
\]
Multiplication by $x$ proves the bound. Permuting $A,B,C$ and exchanging $D,E$ leaves the constraints unchanged. The two lengths have $76$ and $2,112$ representatives, respectively. Only the integer identities are used in the proof. The solver suggests multipliers to check.
\end{proof}

\section{The exceptional four-register inequality on seven points}\label{p2:sec10}

For $P_7$ use the five inputs and the seven readers of Corollary~\ref{p2:tern}. Concatenated letters now denote a subset of the five inputs. The rows below give the four bases in chronological order. The middle two rows share $ABC$. Cancelling that reader leaves the four pairs that enter the middle difference.
\begin{equation}\label{p2:order}
\begin{array}{c|ccc}
 1& AD&BD&CE\\
 2& AE&CD&\color{sea}ABC\\
 3& AD&BE&\color{sea}ABC\\
 4& BD&CD&CE
\end{array}
\end{equation}
Write $B_j$ for row $j$ and $H_j[B]=\sum_{D\in B}H_j(D)$. Let $G=\sum_j\sum_{D\in B_j}f_j(D)$ and $a=\sum_i a_i$.

\begin{theorem}\label{p2:four}
The unit quantum inequality on at most four registers for either $P_7$ or $P_7^*$ is equivalent to the single assertion
\begin{equation}\label{p2:oneineq}
 \boxed{\quad\sum_{j=1}^3\big(H_j[B_{j+1}]-H_j[B_j]\big)
             \le H_1(A)+H_1(B)+H_1(C)+H_1(E).\quad}
\end{equation}
Use arbitrary joint classical $A,B,C,D,E$ and arbitrary $Q_1,Q_2,Q_3$ in $H_j$. It suffices to take $Q_2,Q_3$ classical. Thus the question is whether a seven-variable inequality holds under one common quantum conditioning register. For the classical four-stage test on $P_7$ use seven classical variables, with $Q_1$ constant. For $P_7^*$ the classical test instead uses the reversed order of complementary bases, with complementary reader patterns and the right side from \eqref{p2:law}.

The sharp four-stage factors under the supermodular prefix relaxation of Theorem~\ref{p2:seven} are $45/44$ and $67/66$, respectively. These are upper bounds for quantum histories. For classical mutual information, pricing after averaging at each stage, the respective upper bounds improve to $49/48$ and $79/78$. Theorem~\ref{p2:pseven} strengthens these further to $1$ and $88/87$.
\end{theorem}

\begin{proof}\proofmark{four}
Use the reduction and integer verification of Theorem~\ref{p2:seven}. For $k=4$ there are $61,000$ representatives after deleting consecutive repetitions. For $60,999$ representatives the same bound $v_0\ge-2d$ holds in the certificate. For \eqref{p2:order} the checker verifies $22(v_0+2d)\ge-d$. To reproduce the enumeration, order the readers as $AD,AE,BD,BE,CD,CE,ABC$, take lexicographically ordered triples omitting those with a common letter, and number the remaining triples from zero. Retain the lexicographically least word in each orbit. The exceptional word is $(5,20,9,24)$. The following witness in mask order $0,\ldots,31$ with $A$ the low bit has weights $(4,4,6,5,3)$ and earns 45 at cost 44:
\[
\begin{array}{c|c}
 j & f_j\\\hline
 1 & \mathtt{00000000022402240000222202242547}\\
 2 & \mathtt{00000225000044450202022512124445}\\
 3 & \mathtt{00020223020202230022022312231233}\\
 4 & \mathtt{04466666557777773557777766777777}
\end{array}
\]
The dual reversal preserves the excess with budget $3a$ in place of $2a$. For fixed basis weights the reversed basis is the complement in the seven readers, since the gain at a reader becomes the full gain minus its old gain. This proves both relaxed factors. In the quantum case Theorems~\ref{p2:condition} and \ref{p2:reverse} implement this reversal at fixed length by combining the zero-information initial output with the first reversed register. For the order \eqref{p2:order} the multiplicities in $B_1$ are $(1,1,1,2,1)$. Substitution in \eqref{p2:law} proves the equivalence. The same enumeration applies to classical gains, keeping the reversal algebraic until the classical inequalities are imposed.

For the last bounds add the Zhang--Yeung inequalities described below to the exceptional system. A tuple $(s,r,U,V,W,Z,T)$ uses the transcript through time $s$ and $X_T$ as common conditioning. Bit 32 in an argument adds the public messages from time $s+1$ through $r$. For the first rank use
\[
      (1,2,16,33,4,8,0),\qquad(2,3,4,33,8,16,0).
\]
For the dual use
\[
\begin{array}{ll}
 (1,2,2,4,33,8,16), & (1,2,8,16,33,4,2),\\
 (1,2,8,16,4,33,2), & (2,3,2,4,32,16,9).
\end{array}
\]
Apply these to the \emph{dual} residuals
$H'_s(T)=a(T)+H_{4-s}(T^c)-H_{4-s}(J)$, $J=ABCDE$, expressed in the original score coordinates. Here $a(T)$ is the sum of the input weights in $T$. Indeed the law of reversed scores is \eqref{p2:complement}. For arguments including the later block the entropy of that block cancels by balance, leaving $H_r$ in place of $H_s$. The integer checks in \texttt{short\_histories.py} give $24(v_0+2d)\ge-d$ and $26(v_0+2d)\ge-d$ respectively. Dividing the excess by the respective budgets gives the stated classical bounds.
\end{proof}

\begin{proposition}\label{p2:middle}
A violation of \eqref{p2:oneineq} requires a violation of Ingleton's inequality in $H_2$ on $A,C,D,E$. More precisely, on a recovering history put $f_j(X\mid Y)=f_j(XY)-f_j(Y)$ and evaluate $I_j$ using $H_j$. Then
\begin{align*}
 G-2a={}&I_2(A;C)-I_2(A;C\mid D)-I_2(A;C\mid E)-I_2(D;E)-L,\\
 L={}& f_1(ABC)+f_1(E\mid A)+I_1(C;D)\\
 &+f_2(D\mid A)+f_2(E\mid C)+f_2(B\mid D)+I_2(B;E\mid D)\\
 &+f_3(E\mid AC)+f_3(C\mid AD)+f_3(D\mid BE)+I_3(B;E\mid AC)\\
 &+f_4(E\mid BD)+f_4(A\mid CD)+f_4(B\mid CE)+f_4(A\mid BCE).
\end{align*}
\end{proposition}
\begin{proof}\proofmark{middle}
Insert $H_j=\sum_{t>j}f_t$ and expand each conditional mutual information in four entries. Subtract $G$ from the first four terms minus $L$. The remaining coefficients of $f_t$ agree for all four times. On summing over times their pairing with the modular total is $-2$ on each singleton weight. The checker verifies this coefficient identity on the 128 coordinate vectors. Every term of $L$ is nonnegative. For the arbitrary-law form take initial weights $H_1(\{i\})$, so $f_1$ is increasing by subadditivity and conditioning. Summation by parts identifies the same excess with that in \eqref{p2:oneineq}.
\end{proof}

\paragraph{Why tests at separate times miss a constraint.}
Four increasing scores can have modular sum and supermodular cumulative scores, earn 49 at a cost of 48, and even pass the following additional family of classical tests. Set $a=(5,4,6,5,4)$ and $H_j(D')=\sum_{i\in D'}a_i-F_j(D')$. Use consecutive masks $0,\ldots,31$ with $A$ the low bit. Each digit is one value of $f_j$.
\[
\begin{array}{c|c|c|c}
j& f_j &\text{basis in reader notation}&\text{gain on basis}\\\hline
1&\mathtt{00000000022402240000222302242457}&AD,BD,CE&6\\
2&\mathtt{00000226000044460303032613144647}&AE,CD,ABC&13\\
3&\mathtt{01030323030303231133133323332333}&AD,BE,ABC&9\\
4&\mathtt{04466666557777773557777766777777}&BD,CD,CE&21
\end{array}
\]
For each prefix the table $H_j$ passes the Zhang--Yeung inequality
\begin{align*}
 I(U;V)\le {}&2I(U;V\mid W)+I(U;W\mid V)+I(V;W\mid U)\\
             &+I(U;V\mid Z)+I(W;Z)
\end{align*}
on every four subsets, even with a further common conditioning subset. Evaluate all terms with $H_j$ in place of entropy. For a classical history this is necessary by applying \cite[Theorem 3]{b2-zy} conditionally and averaging. For verification remove the conditioning subset from the four arguments, allow arbitrary overlaps on the remainder, and take $U\le V$ in mask order by symmetry. The same checker verifies all $2,957,812$ comparisons. Thus three is sharp for this relaxation. 
However the displayed scores are impossible for a classical history. Condition on the first two messages and take $U=C,V=AY_3,W=D,Z=E$. In order, the left term and the five unweighted right terms are $4,0,0,0,2,1$. Thus the necessary inequality would read $4\le3$. Nor can the reversed scores be realized classically. With the reversed first message given, use $U=BD,V=BE,W=BC,Z=AY'_2$. The six values become $5,0,0,0,3,1$. These computations use only the two adjacent residual tables, since the entropy of the additional message cancels. They do not exclude quantum realization.

\section{Correlated private deliveries and quantum observations}\label{p2:sec11}

The reader partitions in \cite[discussion of probes with reader partitions]{b3-i} suggest allowing a reader's record to change between observations. The conditional cost can depend even on quantum information already present.

Let $R$ be an optional initial register. At a private step append a classical letter $U$ to the records $V_i$ of the readers in $A$. The records start empty. At a public step expose a quantum register $Q_t$. Write $Z$ for $R$ together with all earlier public registers. All the private letters are classical in a single joint state with the registers. Define the private cost vector and the public gain vector, at their respective steps, by
\[
       c_i=\one_{\{i\in A\}}H(U\mid V_i Z),
       \qquad g_i=I(V_i;Q_t\mid Z).
\]
These numbers depend only on the state. No simultaneous access by distinct observers to copies of an unknown quantum system is assumed.

\begin{theorem}[Correlated deliveries]\label{p2:delivery}
Fix a polymatroid $h$, a number $k$ of public steps and a factor $K\ge1$. The bound \eqref{p2:qi} with factor $K$ on its right for $k$ registers and all independent inputs and assignments is equivalent to
\begin{equation}\label{p2:private}
           \sum_{\rm public}\hh(g)
                 \le K\sum_{\rm private}\hh(c)
\end{equation}
for every fixed schedule with $k$ public steps, arbitrarily many private deliveries and arbitrary joint states as above. With unrestricted length the same optimal factor holds for a finite tree controlled by previous public classical outcomes, pricing conditionally at the nodes and then averaging. For a single delivery $\hh(c)$ is the least asymptotic bit price when each recipient decodes using its own record and side information, with a fixed schedule of recipient sets.
\end{theorem}

\begin{proof}\proofmark{delivery}
For one delivery to several recipients we need a single code whose prefixes work at different lengths. Let $B$ denote one recipient's side information, including its record. On $N$ copies, hash each possible $U^N$ independently to a uniform binary string. The first $m$ bits are a two-universal hash. We give the error estimate to make explicit why one code works.

Write $\rho=\rho_{UB}$ and $\sigma=I_U\otimes\rho_B$. For a test $\Pi$ block diagonal in $U^N$, the mean decoding error is bounded by
\[
        2\Tr\rho^{\otimes N}(I-\Pi)
         +4\,2^{-m}\Tr\sigma^{\otimes N}\Pi
\]
by the hashing bound of Renes and Renner \cite[Lemma 1]{b2-rr}. Take the positive spectral projection of $\rho^{\otimes N}-2^{1-m}\sigma^{\otimes N}$. The trace inequality in \cite[Lemma 2]{b2-rr} bounds the display by
\[
       2\cdot2^{(1-m)(1-s)}
               (\Tr \rho^s\sigma^{1-s})^N,\qquad 0<s<1 .
\]
The base-two logarithm of the trace is $(1-s)H(U\mid B)+o(1-s)$ by differentiation on the supports. Thus any prefix rate above $H(U\mid B)$ gives vanishing mean error. Use each recipient's own prefix length. Summing the error bounds over the finitely many delivery and recipient pairs fixes codes good for them all, taking the rate slack to zero sufficiently slowly. The prefix recipient sets are nested and their total price divided by $N$ tends to $\hh(c)$. Conversely Fano and data processing require at least $H(U\mid B)-o(1)$ bits per copy at each recipient. Subadditivity of $\hh$ bounds the price of any fixed bit schedule below by the price of its vector of received lengths. This proves optimality.

For the whole experiment let $C_i$ contain the code bits allocated to reader $i$ over the entire schedule, including future deliveries. Index each distinct code position only once even if several readers receive it. At a public step,
\[
               H(V_i^N\mid C_i Z^N)=o(N).
\]
Indeed expand the record in delivery order. Given the earlier record, each letter has vanishing entropy per copy by its own decoder and Fano's inequality. Further conditioning on the other bits and the intervening registers can only decrease this entropy. Consequently
\[
    I(C_i; Q_t^N\mid Z^N)
        \ge N I(V_i; Q_t\mid Z)-o(N)
\]
by inserting $V_i^N$ on the left and using the chain rule. This step allows the code for a later delivery to have been assigned at the start.

Add an independent fair bit modulo two to every code position and take the resulting bits as the independent inputs, assigned to the corresponding prefix recipient sets. Expose all the added bits and $R^N$ jointly with $Q_1^N$ in the first public register. Given the added bits each assigned input list is a relabelling of $C_i$. The added bits themselves are independent of the original experiment. Thus every priced gain dominates the preceding lower bound, by the chain rule at the first register and equality of the conditional descriptions thereafter. The independent input cost divided by $N$ tends to the right hand cost in \eqref{p2:private}. Apply \eqref{p2:qi} with factor $K$ and pass to the limit. The converse delivers the independent inputs one at a time before any observation and takes $R$ constant.

For a finite tree give each node its own slot in an order respecting ancestry. Fill unused slots with constants. At the slot of a node its activity is known in the classical part of the public past. On that event all earlier off-path slots are constant, while outside it the new variable is constant. Hence its cost or gain vector equals the probability of the node times its conditional vector there. Positive homogeneity proves the averaged assertion. This last construction may increase the number of public slots.
\end{proof}

In particular the five-reader and binary matroid characterizations apply to \eqref{p2:private} without any restriction on the dependence of the private letters. With one public step the unit bound holds for every polymatroid. With no private deliveries after the last public step this follows already by the chain rule and diminishing conditional entropy, or by the theorem since \eqref{p2:qi} then follows from monotonicity and subadditivity.

\section{Testing a selection of times}\label{p2:sec12}

For a list of scores $f_t$ as in $\mc$ with integer input weights $a_j$, write $F_i=\sum_{t\le i}f_t$. Fix a positive integer $k$. Impose the following extra condition. Take any $k$ or fewer prefix times. For that selection there is a sequence of binary linear observations of independent uniform strings of lengths $a_j$ such that at every selected time $i$,
\[
             I(X_D;Y_{\le i})=F_i(D)\qquad(D\subseteq[m]).
\]
The observations must recover the inputs at the end. They can depend on the selection. A vector of bits can be issued at one time.

\begin{theorem}\label{p2:local}
For every fixed $k$, the best factor in the monotone score inequality is unchanged by this extra condition. Thus a price passes the unit test on all lists satisfying this condition if and only if it is a directed cut price.
\end{theorem}
For any proposed factor strictly below the optimum, the violating lists can even admit simultaneous realizations on every selection of a positive fraction of all times. The fraction is allowed to depend on the proposed factor.

In particular every prefix can have the information profile of a linear observation, even with joint realizations for any prescribed number of prefixes, while the full list violates the inequality for a price representable over every field.

\begin{proof}\proofmark{local}
Start with a strict violation at any proposed finite factor. Rational approximation inside the cone of increasing lists with modular sum preserves strictness, since the defining system has integer coefficients. Clear denominators and split each score into indicators of nested nonempty upsets by taking its integer levels. Their prices sum to the old price. Write $L$ for the resulting list of length $l$ and $a(D)=\sum_{j\in D}a_j$ for its sum.

To realize the indicator of an upset with minimal sets $T_1,\ldots,T_s$ as a single increment, give coordinate $j$ one fresh bit for each $T_i$ containing it. Let $P_i$ be the parity on the bits of $T_i$ using its own copies. Disclose first all $P_i+P_1$ for $i>1$ and later $P_1$. If $D$ contains $q$ of the $T_i$, the two cumulative informations about $X_D$ are
\[
                         (q-1)_+,\qquad q.
\]
Indeed the known parities number $q$ and the other parities remain independent fair bits. The first disclosure gives the even subspace of relations, whose intersection with the span of the known parities has dimension $(q-1)_+$. Call the first profile $p$. A single parity on $T$ realizes $u_T(D)=\one_{\{T\subseteq D\}}$ outright.

Repeat $L$ for $N$ rounds. Prepend one score $B=M\sum_{T\ne\varnothing}u_T$. At the end append the difference between the new modular budget $\sum_{j\in D}(Na_j+C)$ and $B(D)+Na(D)$. The positive integers $M,C$ below are independent of $N$. Taking $C$ at least the largest marginal of $B$ makes the last score increasing.

Fix the selected times within the repeated part, including the time just after $B$ if requested. If there are none, only final recovery matters. Otherwise the profile required at the first one is
\[
                B+ra+P
\]
for $r$ complete rounds and a partial sum $P$ within one round. Each gap between successive selected times consists of complete rounds and at most two fragments of $L$. Realize each complete round in a gap by ordinary input bits, $a_j$ at coordinate $j$. For each individual score in the fragments reserve the parity construction above. Issue its first disclosure by the first selected time and its second in the corresponding gap. At most $2kl$ such constructions are needed.

At the first selected time also disclose the $r$ complete rounds directly. It remains to realize
\[
                         B+P-\sum p
\]
there. The $u_T$ form an integer basis of all integer functions vanishing at the empty set, by inclusion and exclusion. Only finitely many expressions $P-\sum p$ occur, independently of $N$. Choose $M$ large enough to make all resulting coefficients nonnegative. Use a separate parity for each copy of $u_T$ in this expansion.

All pieces use disjoint bits. Complete rounds together use at most $Na_j$ bits at coordinate $j$. All other pieces use a bounded number, so a single $C$ suffices for every selection. Issue the entire input at the final time. This proves the required simultaneous realization at the chosen times. The repeated scores earn $N$ times the original left side, and the extra input cost is bounded independently of $N$. Hence strict violation persists for large $N$. More precisely, $M$ and $C$ may be chosen at most a constant times $1+k$, since the number of reserved constructions is at most $2kl$ and each has bounded coefficients in the fixed basis. Thus the added cost is $O(1+k)$, with the constant depending only on the starting violation. Taking $k=\lfloor\epsilon N\rfloor$ for a sufficiently small fixed $\epsilon>0$ proves the positive fraction assertion. The characterization by cuts follows from Section~III.1.
\end{proof}

The distinction is already visible for $M(K_4)$. The four scores following Theorem~\ref{p2:binary} earn nine on a budget of eight. Applying the construction gives lists with ratio at least $9/8-o(1)$ for fixed $k$. A single linear history on the entire list would contradict Theorem~\ref{p2:binary}. To see this also for information gains, refine each vector message into individual bits. An independent new row gives each reader either one bit or zero according as the row is predictable or not. Subadditivity of the price bounds the unrefined gain by that for the rows.

\section{A matroid formulation of the unrestricted question}\label{p2:sec13}

\begin{maintheorem}\label{p2:univ}
Fix $g\ge1$. If any price passes $\cl$ and fails $\qu$ with $k$ observations, the same is true of a nonbinary matroid rank with the following properties.
\begin{enumerate}
\item Its cyclic flats are all unions of a partition into blocks. Both girth and cogirth exceed $g$, and $r(U)+r(V)-r(U\cup V)\ge\min(g,|U|,|V|)$ for every partition $U,V$ of its ground set.
\item A violation uses independent uniform bit strings as inputs, assigned to block unions. Only the first observation is quantum. The other $k-1$ observations are independent uniform bit strings, jointly independent of the inputs before conditioning on the first observation.
\end{enumerate}
\end{maintheorem}
\begin{proof}\proofmark{univ}
We include the construction to explain why all of these restrictions are simultaneous. Following Theorem~\ref{p4:girth}, perturb the price by adding a small positive multiple of the sum of $h_C(A)=\one_{\{A\cap C\ne\varnothing\}}$ over nonempty $C\subseteq S$. These directed cut prices form a basis of the normalized set functions, since evaluation at $S$ minus evaluation at $S\setminus A$ recovers coefficient sums over $C\subseteq A$. Thus the new price is interior to the prediction cone. The strict violation on the given instance persists. All proper inclusion increments are positive, as are $h(T)+h(S\setminus T)-h(S)$ for nontrivial partitions. Approximate by a rational point retaining these properties and scale to an integer price $h$ with singleton prices and partition slacks greater than $g$.

Take disjoint blocks $P_i$ of sizes $h(\{i\})+g$ and write $P(T)=\bigcup_{i\in T}P_i$. Set
\[
           r(X)=\min_{T\subseteq S}\{h(T)+|X\setminus P(T)|\}.
\]
The minimized cost is jointly submodular, by its expression as $h$ plus directed edge costs. Thus $r$ is an increasing integer polymatroid bounded by cardinality, hence a matroid rank. At $P(T)$ the unique minimizing set is $T$, since any omitted block costs more than its singleton and strict increase rules out extras. Deleting one point leaves the rank unchanged and inserting any outside point raises it. Conversely at a cyclic flat $X$, any point outside the minimizing block union is a coloop in $X$, and every omitted point of that union belongs to the closure. Hence the cyclic flats are precisely the block unions.

The girth follows because any nonempty $T$ costs more than $g$. Deleting $g$ elements leaves at least the singleton price in each block and preserves full rank. For the connectivity bound take minimizers at $U,V$. A block missed by both pays its entire size. By subadditivity all such blocks together cover any shortfall from $h(S)$ with at least $g$ to spare. When the minimizers cover $S$, an overlap pays more than $g$ by submodularity, a nontrivial partition has the chosen slack, and an empty minimizer pays the size of its side.

On block unions all gains are constant within each block and prices agree with $h$. Theorem~\ref{p2:flat} therefore transfers classical validity, and using the original assignments expanded to block unions transfers quantum failure. Theorem~\ref{p2:binary} excludes binary ranks. In Theorem~\ref{p2:condition} choose powers of two for the compression alphabet sizes, at most one extra bit per string. Enlarge the later register dimensions to powers of two by isometries before the Weyl construction. This gives the claimed bit strings.
\end{proof}

\section{A spectral test for the unrestricted implication}\label{p2:sec14}

Theorem~\ref{p2:condition} leaves a continuous search over all conditioning systems. We give an equivalent sequence of finite matrices with no state parameters. The same construction applies to any linear inequality in commonly conditioned entropies of functions of one classical variable.

Fix a finite alphabet $\Omega$ of size $g$, a list of partitions $P$ of $\Omega$ and real coefficients $c_P$. An outcome $x$ gives the name $P(x)$ of its cell. We allow different outcomes to give the same names in every partition. Write
\[
              \mathcal L=\sum_P c_P H(P(X)\mid R).
\]
For the slack in \eqref{p2:law}, take outcomes labelled by the inputs and the later classical keys. Let $P_j$ record the keys through time $j$, with $P_1$ constant. Replace each $H_j(D)$ by the entropy of $(P_j,X_D)$ given $R$ minus the entropy of $P_j$ given $R$. This specifies the list and its coefficients. We always take the right side minus the left.

\paragraph{The matrices.}
Choose a word $x$ of length $N$ on $\Omega$. Let $G$ be the symmetric group on its positions, $K$ the stabilizer of the word, and $H_P$ the stabilizer of the word of cell names $P(x)$. We have $K\le H_P\le G$. In the permutation representation on $\C[G/K]$, put
\[
 D_H=\sum_{\mu\in\widehat H}\log_2(\dim\mu)\,\Pi_\mu^H,\qquad
 Z_P=\log_2[H_P]\,I+D_{H_P}-D_G .
\]
Here $\Pi_\mu^H$ projects onto all copies of the irreducible representation $\mu$ of $H$. It is given by averaging the representing matrices of $u\in H$ with coefficients $(\dim\mu)\overline{\chi_\mu(u)}$, where $\chi_\mu$ is its character. Each $Z_P$ preserves the subspace fixed by $K$. The operators for different partitions need not commute.

\begin{theorem}[Permutation representations]\label{p2:orbit}
Consider a family of inequalities $\mathcal L\ge0$ closed under repetitions of outcome labels and under taking words with the same partitions applied coordinatewise. More precisely, for a list in the family we include any finite outcome set labelled by words in its alphabet, with the corresponding lists of cell names and the same coefficients. The family from \eqref{p2:law} has this property, even at fixed assignments and fixed length.

The family holds with arbitrary common quantum conditioning if and only if, for every list and word, on $\C[G/K]^K$ one has
\begin{equation}
 \boxed{\quad \sum_P c_P Z_P +
         \log_2 |K\backslash G/K|\,
             \sum_P(c_P)_+\, I\succeq0 .\quad} \label{p2:orbitmatrix}
\end{equation}
This matrix has order $|K\backslash G/K|\le(N+1)^{g^2}$. At fixed $g$ there are at most $(N+1)^g$ words to check up to permutation. The classical criterion uses just the trivial representation, on which $Z_P=\log_2[H_P]$. One may keep or omit the scalar correction in that criterion.

A failed matrix test gives a violation with a uniform orbit of pure states in a single irreducible representation. Their average is the normalized identity. Conversely any strict quantum failure yields a failed matrix test at a finite $N$.
\end{theorem}

\begin{proof}\proofmark{orbit}
Let $M=|K\backslash G/K|$. A basis of the fixed space consists of the indicators of the $K$-orbits of $G/K$. These orbits are indexed by the contingency tables of the original and permuted words, giving the size bound. For $K\le H\le G$, the multiplicities $m_\mu=\dim\mu^K$ in $\C[H/K]$ satisfy
\[
        \sum_\mu m_\mu\le\sum_\mu m_\mu^2
              =|K\backslash H/K|\le M.
\]
Indeed a map out of the permutation representation is determined by the $K$-fixed image of its base coset. Matrices commuting with $H$ are constant on the orbits of pairs of cosets. This proves both multiplicity identities.

\paragraph{A uniform orbit.}
In any unitary representation take a $K$-fixed unit vector $v$. Draw $u$ uniformly in $G$, report the classical names $uP(x)$ and give $uv$ as the conditioning state. Denote the average of $|uv\rangle\langle uv|$ over a subgroup $H$ by $\sigma_H$. For each partition,
\[
 H(uP(x)\mid R)=\log_2[H_P]+S(\sigma_{H_P})-S(\sigma_G).
\]
Indeed the names determine a coset and the conditional averages on its translates have the same spectrum. Write the $H$-orbit span as a sum of irreducible spaces tensored with multiplicity spaces. It is an image of $\C[H/K]$. Schur's lemma gives
\[
 \sigma_H=\bigoplus_\mu \frac{I_\mu}{\dim\mu}\otimes B_\mu,\qquad
       \Tr B_\mu=\|\Pi_\mu^H v\|^2 .
\]
Consequently $S(\sigma_H)-\langle v,D_Hv\rangle$ is the entropy of $\bigoplus B_\mu$, between zero and $\log_2 M$. If $v$ belongs to one irreducible copy for $G$, the error for $G$ is zero.

Each $D_{H_P}$ acts within every irreducible copy for $G$ because it belongs to the group algebra. The fixed space decomposes accordingly. A negative eigenvalue in \eqref{p2:orbitmatrix} therefore gives a $K$-fixed unit vector in one such copy with $\mathcal L<0$, since only the positive coefficients can increase its value above the quadratic form. The orbit average there is scalar. This proves necessity and gives the stated witness.

\paragraph{From an arbitrary state to a word.}
Refine each outcome into the terms of a pure-state decomposition, keeping its labels. With this fixed refined alphabet take $N$ independent copies. The slack is $N\mathcal L$. Give the count vector of the refined outcomes to the conditioning system. Each entropy changes by at most $g\log_2(N+1)$, using $g$ for the refined alphabet size. Conditional on any count vector the law is uniform on a word orbit and the conditioning vector is the corresponding permutation of a tensor product fixed by $K$.

In this representation the cyclic span of the vector is an image of $\C[G/K]$ and hence embeds isometrically as a subrepresentation by orthogonal decomposition. Apply \eqref{p2:orbitmatrix} there. Both subgroup and full group errors lie in $[0,\log_2 M]$, so the conditional slack at that count is at least
\[
     -\left(\sum_P(c_P)_+ +\sum_P|c_P|\right)g^2\log_2(N+1).
\]
Averaging, dividing by $N$ and taking the limit proves sufficiency. In particular the errors cannot conceal a fixed strict violation. With no conditioning vector the same count argument uses only the log indices. Classical conditioning follows by averaging over the given classical value.
\end{proof}

The matrix order bound concerns fixed alphabet size. The argument gives no cutoff in $N$ or $g$. Related uses of symmetric group representations in quantum entropy, including the role of multiplicity spaces, appear in Christandl, \c{S}ahino\u{g}lu and Walter \cite{b2-csw}. Here the subgroups stabilize classical names, and the matrix tests act on the fixed space for their common refinement.

\paragraph{How large a representation can witness failure?}
If a fixed list has slack $-\eta<0$ in a state, the proof gives a negative eigenvalue at most $-\eta N+O(\log N)$ for some word at every sufficiently large $N$. Suppose all the scalar tests pass. In a summand of dimension $d$ the change from the scalar quadratic form is bounded below by $-(\sum_P |c_P|)\log_2 d$, since every subgroup constituent has dimension at most $d$. Thus these witnesses must use exponentially large irreducible representations. Their fixed spaces still have polynomial dimension.

\paragraph{Computing the matrices.}
At fixed $g$ the matrices can be assembled in polynomially many bit operations in $N$ with the logarithms left symbolic for rational coefficients of bounded bit length. This statement concerns construction. Deciding the sign of a nearly zero eigenvalue involves a further precision question.

The coefficient formula in \texttt{orbit\_test.py} uses the unnormalized orbit indicators as a basis, so the identity form is diagonal with orbit sizes. Write $n_i$ for the letter counts. A subgroup $H_P$ is a product of symmetric groups, one for each cell $C$ of letters. Since the dimensions in a tensor product multiply, $D_{H_P}$ is the sum of the individual operators. For one cell put $m=\sum_{i\in C}n_i$. Take two $g$ by $g$ arrays of indeterminates $X,Y$ and write $L=XY^t$. For $\lambda\vdash m$ of dimension $d_\lambda$, form
\[
 \frac{d_\lambda\prod_{i\in C}n_i!}{m!}
 \left(\prod_{i\notin C}L_{ii}^{n_i}\right)
 [\prod_{i\in C}t_i^{n_i}]\,
 s_\lambda\big(\diag(t_i:i\in C)L_{C,C}\big).
\]
Here the Schur polynomial is evaluated on eigenvalues. The coefficient of $X^U Y^V$ is the bilinear form entry of $\Pi_\lambda^{S_m}$ between the indicators of tables $U,V$.

Indeed, sum the two table monomials over words before and after permuting the positions of the cell. The required column sums in $U,V$ already impose the word counts, so the summation can be unrestricted. For a fixed permutation the result is a product of entries $L_{x_{\sigma j},x_j}$. Summing also over the possible original letters in the cell with weights $t_i$, a cycle of length $l$ contributes the trace of the $l$th power of the displayed matrix. The character average of these products is $s_\lambda$ by the Frobenius formula. At the selected counts all $m!/\prod_{i\in C}n_i!$ words give the same character average, by conjugation. This proves the formula.

Only shapes of length at most $g$ contribute. Use the Jacobi--Trudi determinant and the complete symmetric functions from $1/\det(I-zL')$, with $L'$ the displayed matrix. The number of variables is fixed, the degrees are $O_g(N)$ and all coefficients have polynomial bit length by the determinant expansion and the power series recurrence. Dimensions follow from the hook formula. The orbit size at $U$ is $\prod_i n_i!/\prod_{ij}U_{ij}!$.

\section{A construction for noncommuting conditioning states}\label{p2:sec15}

The following test can be applied directly to a finite ensemble. It works for all the partitions of its outcome set at once. Split mixed states into pure states with repeated labels. For probabilities $p_i$ and unit vectors $v_i$ on the resulting index set $V$, let
\[
     G_{ij}=\sqrt{p_i p_j}\langle v_i,v_j\rangle,\quad
     F(U)=\Tr(G_U\log_2 G_U),\quad
     w_T=\sum_{U\subseteq T}(-1)^{|T|-|U|}F(U).
\]
Here $G_U$ is a principal submatrix, $F(\varnothing)=0$ and $0\log 0=0$. The conditioning register $R$ holds $v_i$ at outcome $i$.

\begin{theorem}\label{p2:split}
Say that $P$ splits $T$ if its cell name is nonconstant on $T$. For every partition $P$,
\[
      H(P(X)\mid R)=\sum_{T:\,P\text{ splits }T}w_T .
\]
Let $\mathcal P$ be any family of partitions closed under joint refinement. Suppose for all $P,Q\in\mathcal P$, including $P=Q$, and all families $\mathcal D$ closed under subsets,
\begin{equation}\label{p2:match}
      \boxed{\quad\sum_{\substack{T\in\mathcal D\\ P,Q\text{ both split }T}} w_T\ge0 .\quad}
\end{equation}
Then the conditioned entropies on $\mathcal P$, with all their joint refinements, are a limit of scaled ranks of subspaces over finite fields. In particular a price passing $\cl$ satisfies \eqref{p2:law} for this ensemble if $\mathcal P$ contains the partitions of the inputs and later messages. There is no bound on their number.

The test holds for all partitions if any two incomparable sets of negative weight meet in at most one index. This includes forests and graphs of maximum degree two for the graph joining $i\ne j$ when $G_{ij}\ne0$.
\end{theorem}
\begin{proof}\proofmark{split}
A matrix of columns $\sqrt{p_i}v_i$ restricted to a cell $C$ gives the same positive eigenvalues in its two Gram products. Hence the entropy is $F(V)-\sum_{C\in P}F(C)$. Expanding by M\"obius inversion gives the identity. For the test we can ignore all singletons.

\paragraph{One matrix for all the partitions.}
Approximate the weights by rational numbers satisfying \eqref{p2:match} with the same weak signs and clear denominators. This is possible by rational polyhedrality. Introduce $w_U$ columns for each positive $U$ and $-w_T$ rows for each negative $T$. In the row labelled $T$ allow a nonzero entry only in columns with $U\subset T$.

For each pair $P,Q$, keep just the rows and columns whose sets they both split. The remaining matrix admits a matching covering its rows. Indeed for any choice of rows take as $\mathcal D$ all subsets of their labels. Its positive terms in \eqref{p2:match} count precisely the neighbouring columns. The absolute sum of its negative terms is at least the number of chosen rows. Hall's theorem applies.

Each such matching gives a square minor whose determinant is a nonzero polynomial in the allowed entries, since its matching monomial occurs once. The product over all pairs is nonzero, so we can make every restricted matrix have full row rank at once over a sufficiently large finite field. For example, take the field size greater than the degree of the product and use the polynomial root bound successively in each variable.

For a partition $P$ let $L_P$ be the kernel of the full matrix restricted to vectors supported on the columns split by $P$. A row whose label is unsplit vanishes on these columns. Taking $Q=P$ gives
\[
   \dim L_P=\sum_{U:\,P\text{ splits }U}w_U,\qquad
   \dim(L_P\cap L_Q)=\sum_{U:\,P,Q\text{ both split }U}w_U
\]
where the second formula uses the pair test. Now $P\vee Q$ splits exactly the union of the two lists. Thus $L_P+L_Q\subseteq L_{P\vee Q}$ with equal dimensions. By induction this gives all joint ranks. Evaluating bases of the subspaces on a uniform vector gives classical variables with these joint entropies up to one common scale. Expand the conditional entropies in \eqref{p2:law} as differences of joint entropies given $R$ and pass to the limit.

\paragraph{Which subset families matter?}
For a given $P,Q$, retain only the subsets of the maximal negative sets in $\mathcal D$ split by both. This can only decrease the left side of \eqref{p2:match}. For a single maximal set $T$ the sum over its subsets is
\[
        p(T)\,I(P(X);Q(X)\mid R)_{\{X\in T\}}\ge0 .
\]
Here $X$ is the refined index and the information is computed in the normalized ensemble on $T$. This follows by the first identity applied to $P,Q,P\vee Q$, since normalization adds only a modular term to the rescaled $F$. When the maximal sets meet in at most one index these sums add without overlap. This proves the assertion for incomparable negative sets, including the case of a nested family.

\paragraph{A test on the phases.}
More generally, on an induced graph on $T$, suppose that every simple cycle $i_1,\ldots,i_k,i_1$ of length $k\ge3$ satisfies
\[
      \Re\prod_{j=1}^{k}(-G_{i_j i_{j+1}})\ge0,\qquad i_{k+1}=i_1.
\]
Then $w_T\ge0$ for $|T|\ge2$. In particular the induced graph of a negative set must contain a cycle violating the sign condition. A disconnected induced graph has zero weight by additivity. This proves the two graph assertions, since in maximum degree two the only connected induced graphs containing cycles are whole cycle components.

To see the sign, for $t>0$ divide $G_T+tI$ on both sides by the square root of its diagonal and write the result as $I-B$. Put $d(U)=\det(I-B_U)>0$ for $U\subseteq T$. We claim that $-\log d(U)$ has nonnegative coefficients in the basis $\one_{\{A\subseteq U\}}$. This basis is closed under multiplication. For a vertex $i\in U$, the expansion by the permutation cycle containing $i$ gives
\[
 \frac{d(U)}{d(U\setminus i)}
    =1-\sum_{C\subseteq U:\ i\in C} b_C\,
                    \frac{d(U\setminus C)}{d(U\setminus i)} .
\]
The sum runs over unoriented simple cycles through $i$, also allowing pairs. The coefficient $b_C$ is $|B_{ij}|^2$ for a pair and twice the real part of the product of the $B$ entries around a longer cycle. All are nonnegative.

Induct on the vertex set. On $U\setminus i$, the logarithm of each ratio inside the sum is the difference of $-\log d$ there and after deleting the other cycle vertices. It retains just the terms meeting those vertices, so its coefficients are nonnegative. Exponentiate, then multiply by the indicator that the remaining cycle vertices are present. The sum lies in $[0,1)$ by positivity of the determinant. Expanding $-\log(1-x)$ shows that the increment of $-\log d$ on adding $i$ has nonnegative coefficients. This proves the claim, starting with a single vertex. The series converge pointwise on a finite set, so inversion commutes with their limits.

Normalizing the diagonal changes the log determinant by a modular term. For $|T|\ge2$ the coefficient on $T$ of $-\log\det(G_U+tI)$ integrates over $t>0$ to $(\log 2)w_T$. Indeed integrate $-\log(x+t)$ at each eigenvalue from zero to a cutoff. The terms at the cutoff cancel in the limit since dimension and trace are modular. This gives the sign, including for singular $G$. For pairs the conclusion also follows from supermodularity \cite{b2-fg}.
\end{proof}

\paragraph{Why a separate matching for each pair helps.}
One sufficient test is to allocate nonnegative amounts $z_{TU}$ from positive proper subsets $U$ of each negative $T$. Require $\sum_T z_{TU}\le w_U$ and, for each pair in $T$, require at least $-w_T$ in total from the subsets containing that pair. Two partitions splitting $T$ always split some common pair. Otherwise one is constant across every two different cells of the other and hence on $T$. Thus a fixed allocation implies \eqref{p2:match}.

The converse fails even for five equiprobable pure states with pairwise noncommuting projectors. Take
\[
        50G=\begin{pmatrix}
        10&-4&-4&-2&-2\\
        -4&10&1&7&-4\\
        -4&1&10&-4&7\\
        -2&7&-4&10&-8\\
        -2&-4&7&-8&10
        \end{pmatrix}.
\]
This matrix is positive definite and all normalized overlaps have modulus strictly between zero and one. In units of $50w_T$, ten sets have negative weight. The $52$ partitions give $682$ distinct lists of sets split by both members of a pair. Testing all nonempty antichains of negative sets in each list gives $68{,}247$ sums over their subsets, each greater than $0.039$.

For the fixed allocation, add the following demands, writing the set before the slash and the pair after it.
\[
\begin{gathered}
 123/23,\ 124/14,\ 1234/23,\ 1234/14,\ 135/15,\ 1235/23,\ 1235/15,\\
 245/25,\ 1245/14,\ 1245/25,\ 345/34,\ 1345/34,\ 1345/15,\ 2345/34,\ 2345/25 .
\end{gathered}
\]
Each $z_{TU}$ can occur at most once in this sum. The demands exceed the total available weight of contributing subsets by more than $0.19$. The check in \texttt{partition\_match.py} isolates the eigenvalues of every principal submatrix by rational intervals, bounds the logarithms by the series for $2\operatorname{arctanh}((x-1)/(x+1))$ after scaling to $[1,2]$, and verifies all the strict bounds with integer arithmetic.

\paragraph{A restriction on any separation.}
Take the uniform pure orbit of Theorem~\ref{p2:orbit} for a price passing $\cl$ and failing $\qu$. Among the joint partitions of the inputs and later messages there must be two violating \eqref{p2:match} on a union of families of subsets of incomparable negative sets. Two of these negative sets share at least two indices. Each induces a connected graph containing a cycle with strictly negative real part in the phase test. Thus the obstruction must already be present in a single irreducible representation with scalar average state.

\section{The four-stage bound on the seven-point matroid}\label{p2:sec16}

We now resolve the classical inequality in Theorem~\ref{p2:four} for $P_7$. The two time intervals adjoining the middle table have different roles. The first can be removed by conditioning. The second needs an auxiliary copy. The argument keeps track of the error when the copy is imperfect.

\begin{theorem}\label{p2:pseven}
For $P_7$ the sharp classical factor through four stages is one, with arbitrary input alphabets and prices applied to average gains. For $P_7^*$ it is at most $88/87$.

In \eqref{p2:oneineq} take the later registers classical, denoted by $Y,W$, and write $Q$ for the common quantum register. At each value of $Y$ extend the state by a classical $D'$ so that $(A,B,C,W,D',Q)$ has the same state as $(A,B,C,W,D,Q)$. The excess in \eqref{p2:oneineq} is at most
\[
                        I(D';DE\mid ABCWYQ).
\]
In particular the quantum bound holds when for each fixed $A,B,C,W,Y$ the conditional states of $Q$ indexed by $D,E$ commute. The common eigenbasis may depend on all five fixed values.

In any violation there is a value of $Y$ where Ingleton fails on $A,C,D,E$ given $Q$, where both $H(A\mid CDEQ)$ and $H(C\mid ADEQ)$ are positive, and where $(A,C,D,E)$ has at least five support points.
\end{theorem}

\begin{proof}\proofmark{pseven}
Take the exceptional order of Theorem~\ref{p2:four}. Write $H_1$ for entropy given $Q$. At a fixed $Y=y$ write $H$ for entropy given $Q$ there, including $W$ in the argument when needed. Form
\begin{align*}
 M_y={}&H(BD)+H(CD)+H(AE)+H(CE)-H(A)-H(C)-H(D)-H(BE)\\
       &+H(ABCW)+H(ADW)+H(BEW)-H(BDW)-H(CDW)-H(CEW).
\end{align*}
The slack in \eqref{p2:oneineq}, right side minus left, is $\E M_Y$ plus
\begin{align*}
 &H_1(A)+H_1(B)+H_1(C)-H_1(ABC)+I_1(A;E)+I_1(C;D)\\
 &\hspace{12mm}+I_1(D;Y\mid A)+I_1(B;Y\mid D)+I_1(E;Y\mid C).
\end{align*}
All these contributions are nonnegative. This follows by expanding the three differences of bases and applying the chain rule. In particular the only expression left to bound concerns a single public message $W$.

\paragraph{Copying one variable.}
In the following identity suppress the conditioning on $Q$ and the fixed $y$. Use $R$ for $D'$. Then
\begin{align*}
 M_y+I(R;DE\mid ABCW)
   ={}& I(E;WR\mid A)+I(E;R\mid C)+I(W;R\mid BE)\\
      &+H(AB\mid CDW)+I(ABD;R\mid CEW)+I(B;E\mid R)\\
      &+I(C;W\mid ER)+H(E\mid BWR)+H(A\mid EWR).
\end{align*}
To verify this, expand the right side and subtract $I(R;DE\mid ABCW)$. The remaining terms involving $R$ are
\[
 H(BR)+H(CR)+H(AWR)-H(R)-H(BWR)-H(ABCWR).
\]
Replace $R$ by $D$ in these terms by equality of the copied marginals. This gives $M_y$. Every term of the displayed sum is nonnegative, proving the error bound. A copy extension always exists by taking $R=D$, though its error can be positive.

For classical conditioning, draw $R$ independently of $D,E$ from the conditional law of $D$ given $A,B,C,W,Y,Q$. This is the copy lemma \cite[Lemma 2]{b2-zy}. In the commuting case use this same construction in each local common eigenbasis, keeping the eigenvector as the state of $Q$. The old marginal is unchanged. In the conditional mutual information the basis choice is part of the conditioning data, so the error vanishes. For the classical sharpness assertion use Theorem~\ref{p2:four} for the other orders, and disclose one input to attain equality.

\paragraph{Two further necessary conditions.}
In the same convention for $H$ and $I$, expansion gives
\begin{align*}
 M_y+H(A\mid CDE)
  ={}& I(B;E\mid A)+I(D;W\mid AB)+I(D;E\mid C)+I(A;B\mid D)\\
     &+I(CE;W\mid AD)+I(A;W\mid BE)+I(C;E\mid ABW)\\
     &+H(A\mid BDW)+H(AE\mid CDW)+H(AB\mid CEW),\\
 M_y+H(C\mid ADE)
  ={}& I(E;DW\mid A)+I(B;E\mid C)+I(D;AW\mid BC)\\
     &+I(B;C\mid D)+I(C;W\mid BE)+I(C;W\mid ADE)\\
     &+H(AC\mid BDW)+H(AE\mid CDW)+H(B\mid CEW).
\end{align*}
A violation forces $M_y<0$ for some $y$. At this same value, $-M_y$ is the Ingleton defect in Proposition~\ref{p2:middle} less the terms starting with $I_2(B;E\mid D)$, evaluated at $y$. This follows by the same expansion, or by removing from that proposition precisely the nonnegative first-interval terms above.

The two positive conditional entropies require a pair of support points differing only in $A$ and a pair differing only in $C$. Therefore projection onto $(D,E)$ loses at least two points, even if the pairs share an endpoint. On at most two projected points one of $D,E$ is a function of the other. If for instance $D$ is a function of $E$, then $I(D;E)=H(D)$ and $I(A;C)\le I(A;C\mid D)+H(D)$, excluding the required defect.

\paragraph{The dual order.}
For the integer certificate in \texttt{conditional\_copy.py}, order the classical variables as $A,B,C,D,E,Y,W$ and write $S$ for the slack in \eqref{p2:law} for the reversed complementary bases and complementary reader sets, with the first register constant. Use two separate extensions. Copy $E$ over $BCDY$ in the first and over $ABDY$ in the second. Each copy is conditionally independent of all remaining original letters given its four conditioning letters.

The certificate expands $58S+2\sum_{i=A}^E H(i)$ as a sum of 152 nonnegative integer multiples of elemental conditional mutual informations and conditional entropies, plus 18 signed multiples of the copy equalities. For each extension the equalities are the entropy differences on the copy and $E$ with every subset of the conditioning letters, and the zero conditional mutual information just specified. The checker generates the rows and compares every integer coefficient, treating the two copies separately. The same file verifies the three identities above without an optimizer.

The slack is therefore at least $-\sum_{i=A}^E H(i)/29$. Average over the initial message, using the original input entropies to bound this sum. The cost is three times their sum, so the factor is at most $1+1/87$. The cyclic flat reduction preserves this bound and the number of stages.
\end{proof}

\paragraph{The permutation criterion.}
The implication $\cl\Rightarrow\qu$ is equivalent to the assertion that the inequalities on the trivial representations for a price force \eqref{p2:orbitmatrix} on every summand. A separation requires at least six readers. For matroid ranks it requires at least eight, by Theorem~\ref{p5:tern}. The matroids of Theorem~\ref{p2:univ} must exclude $M(K_4)$ and have at least four proper nonempty cyclic flats. The almost entropic cone and the cone of prices passing $\cl$ play different roles. A violation of a classical entropy inequality under quantum conditioning does not by itself exhibit a price passing $\cl$.
\par\endgroup

\begingroup
\piece{IV}{Ternary matroids and integral capacities}{5}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p5:proof:#1]{\ref*{p5:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p5:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\hh}{\widehat h}
\newcommand{\cl}{\mathsf P}
\newcommand{\qu}{\mathsf Q}
\newcommand{\ct}{\mathsf C}
\newcommand{\up}[1]{\mathord{\uparrow}#1}
\newcommand{\gm}{\mathsf G}
\newcommand{\UU}{\mathcal U}

\section{Prices for overlapping observations}\label{p5:sec1}
Seven readers receive parts of five independent inputs $A,B,C,D,E$. In order, their records are
\begin{equation}\label{p5:seven}
          AD,\quad AE,\quad BD,\quad BE,\quad CD,\quad CE,\quad ABC.
\end{equation}
Any three readers have rank three unless their records have a common letter. Each of the five triples with a common letter has rank two. This defines the rank-three matroid $P_7$. Give each letter a budget of twice its entropy. If we announce the letters one at a time, charging each announcement at the rank of its readers, we exhaust the budget. Can we earn more by changing the announcements?

An announcement may use any function of the inputs. For a reader to predict it, the reader's own record and the public past must determine the answer. We charge the conditional entropy of the announcement given the past, multiplied by the rank of its predictors. We show that the total charge can exceed the budget. This takes some time. Even stochastic messages priced by average information gains respect the budget through four stages by Theorem~\ref{p2:pseven}.

The same construction works for the complementary records with the dual rank. These two failures complete a classification on every ternary ground set. They also lead to a different question. How far beyond the gammoids can a cut still prove the quantum bound?

\begin{table}[H]
\pdfbookmark[1]{Table of results}{p5:front-results}
\centering\small
\caption{Table of results. The last column links to the proofs.}\label{p5:tab:results}
\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule
Setting & Conclusion & Proofs\\
\midrule
Arbitrary prices & A necessary inequality for every family of subspaces generated by independent columns. & \pfat{proj}\\
Gaussian observations & A common matrix bound tests every length. & \pfat{all}\\
Matroid ranks & One projection test refutes a rank and its dual together. & \pfat{dual}\\
Ternary matroids & Prediction, quantum validity and cut representation characterize gammoids. & \pfat{tern}\\
$M(K_4), P_7, P_7^*$ & Lower bounds for the prediction and quantum factors from a rotated square and eight projections. & \pfat{factors}\\
Arbitrary matroids & One system tests real and integral cuts. The admissible multiples have an eventual divisibility criterion. & \pfat{cube}, \pfat{scale}, \pfat{multiset}\\
Eight elements & Three ranks require halves. Odd integral dilations still fail. & \pfat{half}, \pfat{connect}\\
Excluded minors & Complete enumeration for cuts and gammoids through eight elements. & \pfat{census}\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Conventions.}
On a finite reader set $S$ take a monotone function $h$ with $h(\varnothing)=0$. Assign independent inputs $X_1,\ldots,X_m$ to sets $A_j\subseteq S$. Reader $i$ sees the coordinates in $D_i=\{j:i\in A_j\}$. For $v\ge0$ put
\[
       \hh(v)=\int_0^\infty h(\{i:v_i>u\})\,du .
\]
For a matroid rank this is the maximum of $\sum_{i\in B}v_i$ over bases $B$, by the greedy algorithm. This is the prediction model of \cite[\S\S51--52]{b3-i} in join form. We use natural logarithms. The following conditions quantify over all assignments, all finite alphabets and all finite lengths.

\begin{description}\setlength{\itemsep}{3pt}
\item[$\cl$.] For every deterministic recovering transcript $Y$ and sets $B_t$ predicting $Y_t$ on the support, as above,
\[
       \sum_t h(B_t) H(Y_t\mid Y_{<t})\le\sum_j h(A_j) H(X_j).
\]
\item[$\qu$.] For arbitrary finite-dimensional registers $Q_t$ jointly prepared with the classical inputs, with conditional mutual information defined by von Neumann entropy,
\[
   \sum_t\hh\big((I(X_{D_i};Q_t\mid Q_{<t}))_i\big)\le\sum_j h(A_j)H(X_j).
\]
\item[$\ct$.] A finite directed graph with nonnegative real capacities has terminals $S$ and a sink. For every $U\subseteq S$, $h(U)$ is the least outgoing capacity of a vertex set containing $U$ and omitting the sink.
\end{description}

\section{A finite test using orthogonal projections}\label{p5:sec2}
The implications $\ct\Rightarrow\qu\Rightarrow\cl$ hold for any price. For the first, choose a minimum cut for each assignment $A_j$. Label each vertex $v$ by the set $D_v$ of cuts containing it. Write $f_t(D)=I(X_D;Q_t\mid Q_{<t})$. Each $f_t$ is increasing by strong subadditivity. Its superlevel sets on the vertex labels are admissible cuts for the corresponding readers, since terminal $i$ has label containing $D_i$. An arc $uv$ spends per unit capacity at most
\[
 \sum_t(f_t(D_u)-f_t(D_v))_+
 \le I(X_{D_u\setminus D_v};Q\mid X_{D_v})
 \le\sum_{j\in D_u\setminus D_v}H(X_j).
\]
Here we enlarged $D_u$ to $D_u\cup D_v$ and used the chain rule. Summing proves the first implication. Classical announcements as registers give the second.

The reverse direction starts with a test using just a real matrix. For a matrix $Y$ of full column rank $m$, let $P_D$ project orthogonally onto the span of the columns indexed by $D$. The matrix can have more rows than columns.

\begin{theorem}\label{p5:proj}
If $h$ passes $\cl$, then for positive semidefinite matrices $W_t$ of order equal to the number of rows of $Y$ with $\sum_tW_t=I$,
\begin{equation}\label{p5:p}
 \boxed{\quad \sum_t\hh\big((\Tr W_tP_{D_i})_i\big)
       \le\sum_j h(A_j).\quad}
\end{equation}
In particular one can take the diagonal entries of each $P_{D_i}$, pricing one row at a time. Any strict reverse inequality yields a violation with finite independent inputs and deterministic prediction. For a polymatroid, any factor $K\ge1$ valid on the right of $\cl$ is also valid on the right of \eqref{p5:p}.
\end{theorem}

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[ax] (.05,.18) -- (13.65,.18) node[below left]{time};
\draw[ax] (.25,.1)--(.25,3.35) node[right]{$\log\det\Sigma[D]$};
\draw[navy,thick] (.49,2.85)--(2.3,2.54);
\foreach \k in {0,1,2,3}{
\begin{scope}[shift={($(2.3,2.54)+\k*(2.15,-.46)$)}]
\draw[sig] (0,0)--(.48,-.03)--(1.03,-.28)--(1.48,-.33)--(2.15,-.46);
\fill[sea] (0,0)circle(1.5pt);
\draw[sea!45,dashed](0,0)--(0,{-.46-.46*(3-\k)});
\end{scope}}
\fill[sea](10.9,.7)circle(1.5pt);
\draw[navy,thick](10.9,.7)--(12.75,.44);
\node[navy]at(1.13,2.43){$\lambda I$};
\node[sea,above]at(2.3,2.57){$G$};
\node[sea,above]at(4.45,2.15){$sG$};
\node[sea,above]at(6.6,1.68){$s^2G$};
\node[sea,above]at(8.75,1.25){$s^3G$};
\node[sea,above]at(10.9,.78){$s^4G$};
\node[navy,above]at(12.39,.56){$s^4\mu I$};
\draw[rust,thick,|-|] (4.45,2.99)--(6.6,2.99)node[midway,above]{one round};
\end{tikzpicture}
\caption{One reader's log determinant. The labels give the full covariance at each boundary. Each round has the same drops. The two changes at the ends cost a fixed amount as the number of rounds grows.}
\end{figure}

\begin{proof}\proofmark{proj}
We first pass from prediction to finite stochastic messages, then to Gaussian messages. The last step returns to a finite matrix by repeating a short covariance path.

\paragraph{Finite messages.}
Condition $\cl$ implies submodularity. Disclose the parity of two independent fair bits followed by the first bit. Predictors include the intersection and then the union of the two assignments. Thus $\hh$ is convex. We recall the coding argument of Lemma~\ref{p2:basic} to make the finiteness assertion explicit.

Take an arbitrary finite stochastic sequence $U_t$ generated from the inputs. A finite independent seed known to no reader can contain the random choices at every input. In $N$ independent trials, collect at each public history of probability $p>0$ all trials visiting it. Conditional on their indices, the records there are independent with the conditional law. Write $U$ for the next message there and $R$ for a reader's record. For $n$ visits assign each message string a random binary code. Given $R^n$, list strings of conditional probability at least $\exp[-n(H(U\mid R)+\epsilon)]$. With probability tending to one the true string is listed, and after $n(H(U\mid R)+2\epsilon)/\log 2$ bits, rounded up, the probability of any other match is at most $e^{-n\epsilon}$.

Include an empty record to decode the entire public past. Use the same code at a node for every reader and allocate each prefix for $\lceil N(p+\epsilon)\rceil$ visits. Declare failure if any visit count is outside $N(p\pm\epsilon)$ or any decoder fails. For $\epsilon$ smaller than half the least positive $p$, averaging fixes codes with failure probability $o(1)$. Send the failure flag first and constants on failure. On success the empty-record decoder recovers the history indices in chronological order. Every reader predicts the suffix after its prefix. At the end send the inputs and seeds without predictors.

The coded slots have total length in nats $NH(U_1,\ldots,U_l)+O(N\epsilon)+O(1)$ and joint entropy given the flag at least $NH(U_1,\ldots,U_l)-o(N)$. The total weighted deficit from full slot entropies is bounded by $h(S)$ times the unweighted deficit. Apply $\cl$, divide by $N$ and let $\epsilon$ decrease. The suffix lengths give exactly the integral defining $\hh$ of the conditional gains at each node, weighted by its probability. Convexity gives the inequality of $\qu$ for the average gains of the stochastic messages.

\paragraph{Gaussian increments.}
Let $\Sigma_0\succeq\cdots\succeq\Sigma_l\succ0$ with both endpoints diagonal. Take independent centred Gaussian vectors $U_t$ of covariance $\Sigma_{t-1}-\Sigma_t$ and a further independent vector of covariance $\Sigma_l$. Let $X$ be their sum. The coordinates of $X$ are independent, and remain conditionally independent after all $U_t$ are known.

Quantize each coordinate of $X$ separately to a finite alphabet, giving $Z$. Quantize the messages on increasing finite partitions generating their Borel fields. After these messages append the $Z_j$ in order. Reader $i\in A_j$ knows $Z_j$, so the last messages earn at least the sum of $h(A_j)$ times the corresponding residual conditional entropies. At fixed $Z$ let the message partitions refine. The conditional entropies converge by bounded martingale convergence. Conditional independence leaves $H(Z_j\mid U_1,\ldots,U_l)$ for each residual. Subtracting leaves just $I(Z_j;U_1,\ldots,U_l)$ on the right.

Now refine the coordinate partitions. Mutual informations with each message prefix converge by finite approximation of relative entropy, and all are finite by positive definiteness. Take differences for the successive gains. Multiplying by two cancels the Gaussian factor, so with $d_t(D)=\log\det\Sigma_{t-1}[D]-\log\det\Sigma_t[D]$ we have
\begin{equation}\label{p5:cov}
       \sum_t\hh\big((d_t(D_i))_i\big)
       \le\sum_j h(A_j)\log(\Sigma_{0,jj}/\Sigma_{l,jj}).
\end{equation}
The subtraction before taking limits avoids any cost for recovering continuous data.

\paragraph{Repetition.}
Set $G=Y^\top Y$. For $0<\epsilon<1$ successively subtract $\epsilon Y^\top W_tY$ from $G$, ending at $sG$ with $s=1-\epsilon$. Repeat this round $N$ times, scaling all covariances by $s$ after each round. Choose $\lambda I\succeq G\succeq\mu I\succ0$. Add an initial step from $\lambda I$ and a final step to $s^N\mu I$. Dropping these two gains in \eqref{p5:cov} and dividing by $N$ shows that one round earns at most $-\log s\sum_j h(A_j)$ in the limit.

For $Y_D$ the columns indexed by $D$, each drop in that round is
\[
 \epsilon\Tr\big((Y_D^\top Y_D)^{-1}Y_D^\top W_tY_D\big)+O(\epsilon^2)
   =\epsilon\Tr(W_tP_D)+O(\epsilon^2).
\]
Use zero for the empty set. Divide by $\epsilon$ and take the limit. If \eqref{p5:p} fails strictly, some positive $\epsilon$, finite $N$, finite quantizations and finite block length already give a violation.

\paragraph{Preserving a multiplicative factor.}
For the quantitative assertion, simply appending the quantized inputs would leave a surplus at factor $K>1$. Instead we reduce the entropy of the inputs themselves. The following argument works for any standard Borel variables $X_j,U=(U_1,\ldots,U_l)$ with independent $X_j$ that are also conditionally independent given $U$, and with $I(X;U)<\infty$.

Generate a book $C_j$ of $M_j=\lceil\exp(nI(X_j;U))\rceil$ independent length-$n$ words of law $P_{X_j}^n$, independently for different $j$. Choose uniform independent indices $L_j$, giving words $X_j^n$. Generate $U^n$ by the product channel. Without conditioning on the books the joint law is the original product of $n$ trials. Put $C=(C_j)_j$. Independence of the books both unconditionally and conditionally on $U^n$ gives
\[
                I(C;U^n)=\sum_j I(C_j;U^n)=o(n).
\]
For conditional independence, first sample the selected words given $U^n$, then put each at a uniformly random position in its book and fill the other positions independently. To prove the estimate let $i_j$ be the log likelihood ratio of the joint law of $(X_j,U)$ to its product of marginals. The output likelihood given $C_j$ is the average of the $M_j$ likelihoods. Given the selected word and the output, the remaining likelihoods have mean one. Jensen's inequality therefore yields
\[
      I(C_j;U^n)\le
      \E\log\left(1+\exp\left(\sum_{a=1}^n i_j(X_{ja},U_a)-\log M_j\right)\right)
      =o(n)
\]
by the $L^1$ law of large numbers. The negative part of a log likelihood ratio is integrable under the numerator law.

For any record $D$ and output prefix $V$,
\[
 I(L_D;V^n\mid C)=nI(X_D;V)+I(C_{D^c};V^n\mid X_D^n)-I(C;V^n).
\]
This is the chain rule, since the selected words in $D$ are determined by the books and indices there. The middle term is bounded by $I(C_{D^c};U^n\mid X_D^n)=I(C_{D^c};U^n)$ by the two independence properties. Hence each prefix information differs from its original value times $n$ by $o(n)$.

Apply the stochastic inequality at factor $K$ for fixed books, using the indices as finite inputs. Finite partitions of the outputs suffice by convergence of conditional entropies of the finite indices. Average over books and use convexity of $\hh$. Subtract consecutive prefix informations and divide by $n$. We obtain the stochastic inequality with budget $K\sum_j h(A_j)I(X_j;U)$. For the Gaussian increments this is precisely \eqref{p5:cov} at factor $K$. Repetition and differentiation now give \eqref{p5:p} with the same factor.
\end{proof}

\begin{corollary}\label{p5:dual}
A strict violation of \eqref{p5:p} for a matroid rank gives a strict violation for its dual, with the same excess and complementary reader records.
\end{corollary}
\begin{proof}\proofmark{dual}
Restrict the ambient space to the column span and compress each $W_t$ to it. In orthonormal coordinates $Y$ is now square. Use $Y^{-\top}$ for the dual. Its columns outside $D$ span the orthogonal complement of the original columns in $D$. For $a=\Tr W_t$ and the original score vector $v$ the new scores are $a\one-v$. Complementation of bases gives
\[
    \widehat{r^*}(a\one-v)=a(|S|-r(S))-\sum_i v_i+\widehat r(v).
\]
Sum over $t$, using $\sum_t v_i=|D_i|$ and $\sum_t\Tr W_t=m$. The added terms are precisely the change in the budget since $r^*(S\setminus A)=|S|-|A|-r(S)+r(A)$.
\end{proof}

\section{The ternary classification}\label{p5:sec3}
A gammoid has a directed graph with specified starts indexed by the elements of the matroid and a set of targets. A set is independent if vertex-disjoint paths can link all its starts to distinct targets. Write $\gm$ for this property.

\begin{maintheorem}\label{p5:tern}
For every ternary matroid, and for every matroid on at most seven elements, the following conditions are equivalent.
\[
       \cl,\qquad \qu,\qquad \ct,\qquad \gm,\qquad
       \text{absence of the minors }M(K_4),\,P_7,\,P_7^* .
\]
\end{maintheorem}
\begin{proof}\proofmark{tern}
Splitting each vertex of a linkage graph with a unit arc gives $\gm\Rightarrow\ct$ by max-flow min-cut. Prediction descends to minors. Omit readers for deletion. For contraction by $C$, give $C$ every input and add it to every predicting set. Recovery cancels the constant term $r(C)$.

\paragraph{The seven readers.}
For the assignments \eqref{p5:seven} take the coordinate projections for $W_t$ and the matrix below. A string in the second column lists the readers whose scores are added in the corresponding row.
\[
 Y=\begin{pmatrix}
 4&2&2&-2&3\\
 0&-2&0&4&0\\
 4&-2&-1&2&3\\
 1&1&-4&3&1\\
 0&-3&0&0&-4
 \end{pmatrix}
 \qquad
 \begin{array}{crr}
  t&B_t&\sum_{i\in B_t}(P_{D_i})_{tt}\\ \hline
 1&167&1367977/710145\\
 2&345&67487072/41175111\\
 3&147&1635521/775290\\
 4&367&116628437/52740102\\
 5&234&188077328/88710605
 \end{array}
\]
Indeed $\det Y=-972$, and the entries follow by taking the diagonal of $Y_D(Y_D^\top Y_D)^{-1}Y_D^\top$. Every listed triple is a basis. The sum exceeds the budget ten by
\[
               \frac{3318373130477}{516578619219345}>0 .
\]
Apply Theorem~\ref{p5:proj} and Corollary~\ref{p5:dual}. Five rows here describe one infinitesimal round. The number of public announcements in a finite violation can be much larger.

\paragraph{The six readers.}
Use opposite pairs for $K_4$ in the order $AB$, $AC$, $AD$, $BC$, $BD$, $CD$. Each common-letter triple is a triangle. Use the pair labels as records. The four columns and the charged bases are
\[
  \begin{pmatrix}
 100&100&100&100\\0&2&1&3\\0&0&2&2\\0&0&0&1
 \end{pmatrix},
 \qquad 234,\quad136,\quad245,\quad456 .
\]
The same calculation gives excess $1248379450813/16423865627610$ over eight. A different proof using four fair bits appears in Theorem~\ref{p2:binary}.

For ternary matroids the excluded-minor characterization of gammoids is Oxley's theorem \cite[Theorem~4.1]{b2-ox}. We include the short argument for arbitrary fields and nonrepresentable matroids on at most seven elements, since it also starts the enumeration below.

\paragraph{Minimal obstructions.}
A cyclic flat is a flat whose restriction has no coloop. If a noncoloop $e$ has a least cyclic flat $F$ containing it, then it is a principal extension of the deletion, freely placed on the span of $F\setminus e$. Indeed a set spanning $e$ contains the other elements of a circuit through $e$. The closure of that circuit is cyclic, hence contains $F$. Conversely $F\setminus e$ spans $e$. Gammoids are closed under principal extensions. Add a new start with arcs to the starts in the spanning set. A linkage using it chooses one extra start there. They are also closed under minors and duality \cite{b5-gam}. Loops and coloops can be restored directly.

Thus a minor-minimal nongammoid and its dual are simple and have no point with such a least cyclic flat. Rank at most two after simplification gives a uniform matroid and hence a gammoid. Up to duality it remains to consider rank three. Each point must be on at least two lines of size at least three. Call these the lines. If all degrees are two, the points correspond to distinct pairs of lines, so for $l$ lines and $v$ points,
\[
                3l\le 2v,\qquad v\le\binom l2.
\]
For $v\le7$ this forces $l=4,v=6$, giving $M(K_4)$. Otherwise a point lies on three lines, necessarily triples partitioning the other six points into pairs. Every other line must be a transversal of these pairs. Two transversals meeting in a point, together with the central lines on the other two pairs, give four triples meeting pairwise in six distinct points. Their restriction is $M(K_4)$, as no further triple fits on those six points. Minimality therefore forces two disjoint transversals covering the six points. These are exactly the five lines of \eqref{p5:seven}. This proves the remaining assertion.
\end{proof}

\section{All Gaussian chains as matrix inequalities}\label{p5:sec4}
The first-order test in Theorem~\ref{p5:proj} uses a common contraction factor at every coordinate. Allowing rotations within blocks and a different rate for each input recovers the entire covariance test \eqref{p5:cov}. In particular one can remove the time parameter and all logarithms.

Fix the assignment and permit arbitrary positive block sizes for the inputs. In \eqref{p5:cov} use block diagonal endpoints and the log determinant ratio of each endpoint block on the right. This is equivalent to repeating each assignment on its scalar coordinates. A separate change of variables in each block makes both endpoints diagonal.

For $G\succ0$ let $K_i(G)$ denote the inverse of $G[D_i]$ padded with zeros, using zero for an empty record. Write $\mathcal B(h)$ for the base polytope of a polymatroid, that is, all $b\ge0$ with $b(S)=h(S)$ and $b(U)\le h(U)$ for every $U$. Its support function on nonnegative vectors is $\hh$ by the greedy algorithm.

\begin{maintheorem}\label{p5:all}
For a polymatroid $h$ the following three assertions are equivalent, allowing all block sizes.
\begin{enumerate}
\item Inequality \eqref{p5:cov} holds for every covariance chain.
\item For every $G\succ0$, block diagonal $R$ and finite family $Z_t\succeq0$ with $\sum_tZ_t=R^\top G+GR$,
\begin{equation}\label{p5:algebra}
    \sum_t\hh\big((\Tr K_i(G)Z_t)_i\big)
       \le 2\sum_j h(A_j)\Tr R_j .
\end{equation}
\item For every $G\succ0$ there exists a real symmetric $H$ such that
\begin{equation}\label{p5:major}
     H\succeq\sum_i b_iK_i(G)\quad(b\in\mathcal B(h)),\qquad
     (GH)_{jj}=h(A_j)I .
\end{equation}
\end{enumerate}
In the second assertion it suffices to use $R_j$ equal to a scalar times the identity plus a skew-symmetric matrix.
\end{maintheorem}

\begin{proof}\proofmark{all}
Write $C(s)=\exp(-sR)$. Starting at $G$, subtract in succession the positive matrices
\[
        \int_0^\epsilon C(s)^\top Z_t C(s)\,ds .
\]
Their sum is $G-C(\epsilon)^\top G C(\epsilon)$. Repeat the round by congruence with powers of $C(\epsilon)$. A block congruence changes none of the log determinant drops. As before start at $\lambda I$ and finish after $N$ rounds at $\mu C(N\epsilon)^\top C(N\epsilon)$. The budget in block $j$, divided by $N$, tends to $2\epsilon h(A_j)\Tr R_j$. Taking first $N\to\infty$ and then $\epsilon\downarrow0$ proves \eqref{p5:algebra}.

For fixed $G$ index the $Z$'s by the finitely many vertices $b$ of $\mathcal B(h)$. Assign each term in \eqref{p5:algebra} to a maximizing vertex and merge terms assigned to the same vertex. Equivalently the supremum of
\[
    \sum_b\Tr\left(Z_b\sum_i b_iK_i(G)\right)-2\sum_j h(A_j)\Tr R_j
\]
under the displayed constraint on the sum must be zero. Pair that constraint with a symmetric multiplier $H$, adding $\Tr H(R^\top G+GR-\sum_b Z_b)$ to the objective. The supremum over $Z_b\succeq0$ and free blocks $R_j$ is finite precisely under \eqref{p5:major}. The primal problem has a strictly feasible point, taking $R=I$ and splitting $2G$ equally between the vertices. Semidefinite duality gives the equivalence, with attainment.

\paragraph{Encoding time by rotations.}
It remains to recover an arbitrary chain from \eqref{p5:algebra} with the stated restriction on $R$. Diagonalize the endpoints simultaneously by block congruence, taking the first to $I$. Split the blocks into scalar coordinates with the same assignments. Write the last endpoint as $e^{-B}$ with $B$ nonnegative diagonal. Interpolate linearly to get a decreasing path $\Sigma(u)$ on $0\le u\le1$, one interval $I_t$ per step. The matrix
\[
       G(u)=e^{uB/2}\Sigma(u)e^{uB/2}
\]
is continuous and periodic. The positive matrix functions
$Z_t(u)=-\one_{I_t}(u)e^{uB/2}\Sigma'(u)e^{uB/2}$ satisfy almost everywhere
\[
       \sum_t Z_t(u)=BG(u)/2+G(u)B/2-G'(u).
\]

On each scalar coordinate use the real trigonometric polynomials of degree at most $p$ on the unit circle, of dimension $l=2p+1$. Write $T(F)$ for multiplication by a matrix function $F$ compressed to these polynomials and $D$ for differentiation on them. Integration by parts makes $D$ skew-symmetric. Differentiation commutes with the Fourier projection, so $[D,T(G)]=T(G')$. Hence $T(G),T(Z_t)$ satisfy the constraint of \eqref{p5:algebra} for $R=B/2+D$, with the scalar diagonal terms acting on entire blocks.

Divide by $l$ and let $p$ grow. For every record $J$,
\[
 \frac1l\Tr\big(T(G[J])^{-1}T(Z_t[J])\big)
  \longrightarrow
  \int_{I_t}\Tr\big(\Sigma(u)[J]^{-1}(-\Sigma'(u)[J])\big)\,du
  =d_t(J).
\]
Indeed $T(G[J])$ has spectrum in a fixed positive interval. Uniformly approximate inversion by a polynomial there and $G[J]$ by a trigonometric polynomial. Products of the latter compressions differ from compression of the product by bounded operators of bounded rank, since only a fixed number of end frequencies can leave the window. The same argument permits one final bounded multiplier $Z_t[J]$ on the right by placing the finite-band factors on the left. The normalized trace of a single compression is the integral of the matrix trace. Passing to the limit proves the formula. The skew part has zero trace, so the right side tends to the desired endpoint budget.
\end{proof}

Thus a single infeasible system \eqref{p5:major} refutes prediction. Feasibility for all sizes tests precisely the Gaussian inequalities. The argument uses no assumption that all classical information profiles are Gaussian.

\section{Integral and real capacities}\label{p5:sec5}
The distinction between the two kinds of cut is visible on a single Boolean lattice. Let $M$ be loopless and coloopless of rank $r(S)=k$ and let $F_1,\ldots,F_m$ be its nonempty proper cyclic flats. Use $D_i=\{j:i\in F_j\}$. An upset $\UU$ consists of subsets of $[m]$ and is closed under passing to supersets. Write
\[
      E(\UU)=\{i:D_i\in\UU\},\qquad
      w(\UU)=\sum_{D\in\UU}w_D,\qquad
      \up T=\{D:T\subseteq D\}.
\]
Take signed weights on the nonempty subsets. We omit $\varnothing$ from all upsets below.

\begin{theorem}\label{p5:cube}
For $d>0$, a directed cut represents $dr$ if and only if the following system has a real solution.
\begin{equation}\label{p5:sys}
  w(\up{\{j\}})=d\,r(F_j),\qquad
  w(\UU)\ge d\,r(E(\UU))\quad\text{for every upset }\UU .
\end{equation}
For positive integral $d$, integral capacities are equivalent to an integral solution. At $d=1$ this last condition is equivalent to $M$ being a gammoid.
\end{theorem}

\begin{proof}\proofmark{cube}
Choose a minimum cut for each $F_j$ and label every vertex by the set of cuts containing it. A terminal outside $F_j$ cannot be in that cut since adding the terminal would raise the rank. Thus terminal $i$ has label $D_i$ and the sink has label $\varnothing$.

For each arc from label $U$ to label $V$, place its capacity on every step of a chain from $U$ down to $U\cap V$ deleting one label at a time. Define $w$ to be the outgoing minus the incoming weight on this lattice. The mass on an upset counts exactly the weighted chains leaving it. If $U$ belongs to the upset and $V$ does not, the chain must leave it. Hence this mass dominates the old capacity out of vertices labelled in the upset, which is at least $dr(E(\UU))$. For a coordinate upset, the chain leaves precisely when the old arc does. This gives equality.

Conversely put $w_\varnothing=-\sum_{D\ne\varnothing}w_D$. Route positive masses down to negative masses, splitting into unit masses in the integral case. This is possible by the capacitated marriage theorem. Any family of demands has access to the positive masses on its upward closure. On that closure the total signed mass is nonnegative, including when the closure contains $\varnothing$. Replace each route by single deletions. The resulting downward arcs have divergence $w$.

Give all upward arcs a capacity larger than $dk$. Introduce a terminal for each reader with an arc of capacity $d$ to its label. Connect $\varnothing$ to the sink with capacity $dk$. Any cut costing less than $dk$ gives an upset excluding $\varnothing$. For requested terminals $X$ it costs at least
\[
    d\,r(E(\UU))+d\,|X\setminus E(\UU)|\ \ge\ d\,r(X).
\]
The reverse inequality follows by using coordinate upsets, the empty upset or the entire lattice, since
\begin{equation}\label{p5:cyc}
 r(X)=\min\big\{|X|,k,\min_j \{r(F_j)+|X\setminus F_j|\}\big\}.
\end{equation}
To see equality, close $X$ and discard the coloops of its closure. All discarded elements are in $X$ and the remainder is cyclic and closed.

At $d=1$ an integral solution gives a gammoid. Expand each finite downward capacity into unit arcs and do the same at the exits. Use a vertex for each unit arc, including the terminal arcs. One vertex leads to another if the head of the first arc can reach the tail of the second by upward steps alone, allowing zero steps. The exit vertices are the targets. Vertex-disjoint linkages correspond to integral flows by path decomposition, since a total flow of at most $k$ never exhausts an upward arc. The converse follows by splitting vertices as before.
\end{proof}

The resulting linkage graph has at most $|S|+k+\sum_j r(F_j)$ vertices. Indeed every downward unit arc deletes just one label and is counted once by the coordinate equalities. This bound depends on the cyclic flats, even though the test uses all their subsets.

\begin{corollary}\label{p5:scale}
A rank is a real cut if and only if some positive integral multiple is an integral cut. For an integer $d\ge1$, put $d$ copies of each element in a block $P_i$ and write $P(T)=\bigcup_{i\in T}P_i$. Then $dr$ is an integral cut if and only if the matroid with rank
\begin{equation}\label{p5:lift}
     R_d(X)=\min_{T\subseteq S}\{d\,r(T)+|X\setminus P(T)|\}
\end{equation}
is a gammoid. The set of such multipliers is invariant under duality and can only increase on taking minors.
\end{corollary}
\begin{proof}\proofmark{scale}
Clear denominators in a rational solution of \eqref{p5:sys}, which exists whenever this finite rational system is feasible. Loops and coloops can be handled by isolated terminals and direct arcs. Formula \eqref{p5:lift} gives an increasing integral submodular function bounded by cardinality, since the minimized function is jointly submodular in $X,T$. On whole blocks $R_d(P(T))=dr(T)$. An integral cut for $dr$ gives one for $R_d$ by attaching unit arcs from the copies to their old terminals. Conversely force the whole block with arcs of large capacity from one new terminal per block. Use Theorem~\ref{p5:cube} at scale one.

Dualizing \eqref{p5:lift} and replacing the minimizing set by its complement gives the same formula for $r^*$. Deletion of a whole block corresponds to deletion of its element, since a minimizing set can omit it. Contraction follows by duality. Apply minor and dual closure of gammoids.
\end{proof}

\section{A forced half on eight elements}\label{p5:sec6}
The three rank-four matroids in the table each have just five circuit-hyperplanes $A,\ldots,E$, and its other four-sets are bases. Each entry lists the circuit-hyperplanes containing that element.
\begin{equation}\label{p5:three}
\begin{array}{c@{\quad}cccccccc}
 &1&2&3&4&5&6&7&8\\ \hline
 M_1&ABC&ABD&ACD&AE&BCD&BE&CE&DE\\
 M_2&ABC&ABD&ACE&AD&BCD&BE&CE&DE\\
 M_3&ABC&ABE&ACD&ADE&BC&BD&CE&DE
\end{array}
\end{equation}
Any two listed hyperplanes meet in at most two points. Hence at most one completion of a triple to a four-set is forbidden, which proves basis exchange. Their nonempty proper cyclic flats are just those hyperplanes.

\begin{theorem}\label{p5:half}
All three ranks pass $\qu$. Each has a cut with half-integral capacities. For each rank $r$ and each positive integer $d$,
\[
        dr\text{ has an integral cut}\quad\Longleftrightarrow\quad 2\mid d .
\]
The three matroids are pairwise nonisomorphic and self-dual.
\end{theorem}
\begin{proof}\proofmark{half}
In all three cases the same formula works at scale two.
\begin{equation}\label{p5:mass}
       w_D=|\{i:D_i=D\}|+\one_{\{|D|=3\}}-\one_{\{|D|=2\}} .
\end{equation}
Every coordinate sum is $4+6-4=6$. To check the lower bounds one need only check bases. For a basis $B$ subtract one demand of size two at each $D_i$ with $i\in B$. The resulting weights must have nonnegative sum on every upset. Indeed, maximizing $|B\cap E(\UU)|$ over bases gives the required rank. The total after subtraction is zero. As in the proof of Theorem~\ref{p5:cube}, match every negative unit to a positive unit at a superset. This verifies \eqref{p5:mass} in $3\cdot65$ small bipartite matchings. We give the full procedure below.

The obstruction to integer capacities uses just one upset per example. In order take $H=ABE,BDE,BCE$. Every solution of \eqref{p5:sys} satisfies
\begin{equation}\label{p5:forced}
                         2w(\up H)=d .
\end{equation}
\emph{A cut representation of $M_1$.} Write a comma for union of principal upsets, so $B,AE$ denotes the sets containing $B$ or containing both $A$ and $E$. In each column sum the indicators of all displayed upsets.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Upper bound & Lower bound\\ \midrule
$ABCDE$ & $BCDE$\\
$BCD,E$ & $ABDE$\\
$AC,AD,DE$ & $ABCE,ABDE$\\
$AB,AE,BE$ & $AE,CE,DE$\\
$B,AE$ & $BD,BE,DE$\\
$B,ACD$ & $AD,AE$\\
$A,CE$ & $BC,BE$\\
$A,C,BD,E$ & $AB,BD,CD$\\
$A,B,D,E$ & $AB,AC,AD$\\
 & $A,B,D,E$\\
 & $A,B,C,D,E$\\ \bottomrule
\end{tabular}
\end{center}
For $x_j=\one_{\{j\in D\}}$ and $u=\one_{\{H\subseteq D\}}$ the column sums are $(3,3,1,1,3)\cdot x-2u$ and $(2,2,1,2,2)\cdot x+2u$. The sums of the ranks of the corresponding reader sets are 32 and 28. Integrate against $w$ and use \eqref{p5:sys}. Thus
\[
            33d-2w(\up H)\ge32d,\qquad
            27d+2w(\up H)\ge28d .
\]
The other two examples have the same numbers. Their coefficient vectors are respectively $(1,3,1,3,3),(2,2,1,2,2)$ and $(1,3,3,1,3),(1,2,2,2,2)$. The lists in records 52 and 57 of \texttt{eight.jsonl} are verified on all 32 masks by \texttt{matroid\_prices.py}, which also checks the matchings. Thus an integral solution requires $d$ even. Scaling \eqref{p5:mass} proves sufficiency, and $\ct\Rightarrow\qu$ applies. Permuting the eight points, sorting the five hyperplanes and taking the least tuple gives three distinct tuples, unchanged on replacing all hyperplanes by their complements. This checks the final assertions.
\end{proof}

\begin{corollary}\label{p5:connect}
For every $t\ge4$ there are matroids of rank and corank $t+4$ with the same even multipliers and with
\[
      r(X)+r(S\setminus X)-r(S)\ge\min\{|X|,|S\setminus X|,t-4\}.
\]
In particular the discrepancy persists at arbitrarily high connectivity.
\end{corollary}
\begin{proof}\proofmark{connect}
A free extension preserves the multiplier set. The old matroid is a deletion, and in the other direction one adds a terminal paying $d$ directly to the old sink, then caps the total by $d$ times the old rank with a new sink. The new price is the scaled rank of the free extension. By duality the same holds for free coextensions.

Start at any example on $E$ in \eqref{p5:three}. Make $t$ free coextensions on $J$ and then $t$ free extensions on $K$. Dualizing the free extension formula gives the final rank
\[
       \min\{|X|,\ t+r_M(X\cap E)+|X\cap K|,\ t+4\}.
\]
Both sides of a partition of sizes at least $t$ have rank at least $t$. If one has size $b<t$, it has rank $b$ and the other has rank at least $\min(t+4,2t-b)$. These are precisely the required bounds.
\end{proof}

\section{The excluded minors through eight elements}\label{p5:sec7}
A matroid is an excluded minor for a class if it is outside the class and every proper minor is in the class. For an earlier approach to finding excluded minors for gammoids see \cite{b5-al}. Both classes below are minor closed by Corollary~\ref{p5:scale}.

\begin{maintheorem}\label{p5:census}
Up to isomorphism, the eight-element excluded minors are distributed as follows.
\[
\begin{array}{lrrrr}
                         &\text{rank }3&\text{rank }4&\text{rank }5&\text{total}\\ \hline
 \text{Gammoids} &3&79&3&85\\
 \text{Real cut ranks}&3&76&3&82
\end{array}
\]
The difference consists of \eqref{p5:three}. On eight elements every possible separation of $\cl$ from $\qu$ is among eight rank-four sparse paving matroids, given below.
\end{maintheorem}
\begin{proof}\proofmark{census}
By Theorem~\ref{p5:tern}, every smaller nongammoid already fails $\cl$. Thus it suffices to enumerate the minimal nongammoids. We give the generation argument first, then the tests on the generated data. All masks and integer certificates are in \texttt{eight.jsonl}, with verification in \texttt{matroid\_prices.py}. No catalogue or optimization routine enters the verification.

\paragraph{Rank three.}
The lines of size at least three have pairwise intersections of size at most one. A line of size at least five leaves at most three points outside. Each point on the line needs another line using a distinct pair outside, which is impossible. List all families of triples and four-sets satisfying the intersection bound.

\paragraph{Rank four.}
Each nonempty proper cyclic flat has rank two or three by simplicity. A rank-two flat on $s$ points has complement of dual rank $6-s$, so $3\le s\le4$ by cosimplicity. A cyclic plane has size four or five by the same argument. Let $L$ list the lines and $D$ the complements of the five-point planes. A four-point line is also the complement of a dual four-point line. Up to duality one may assume $|L|\ge|D|$.

Generate $L$ by the same intersection rule. Two lines meeting at a point span a cyclic plane, hence are triples whose union has complement in $D$. Two members of $D$ meeting at a point obey the dual rule. A line meets a five-point plane in at most one point unless contained in it, in which case it must be a triple since the plane has no coloop. Add all choices for $D$ with these restrictions, including the forced members.

A cyclic four-point plane is a circuit, so meets each line in at most one point. Its complement meets each member of $D$ in at most one point by duality. Two such planes meet in at most two points, since any three of their points are independent. List the compatible families. Require total incidence at least sixteen, since every element needs two incidences. These are necessary conditions. Every retained certificate is also checked against the rank axioms and its cyclic flats recovered anew from \eqref{p5:cyc}.

\paragraph{Removing repetitions.}
At each stage generate compatible families from the empty family by adding any compatible member. Use one choice per orbit under the current setwise stabilizer. Cache the lexicographically least sorted image of each partial family under the group fixing the previous stages. Equal keys give equivalent completions. At the end use both the matroid and its dual in the key, keeping the ranks attached to the sets.

\paragraph{Filters.}
Discard principal extensions on either side as in Theorem~\ref{p5:tern}. A sufficient test for a strict gammoid assigns a multiplicity to each proper nonempty cyclic flat $F$ in order of increasing size,
\[
       b_F=|F|-r(F)-\sum_{G\subsetneq F}b_G,\qquad
       b_S=|S|-r(S)-\sum_{F\subsetneq S}b_F.
\]
Require all these numbers nonnegative and $\sum_{F\subseteq X}b_F\le |X|-r(X)$ for every $X$. To see sufficiency, use $b_F$ copies of $F$ as a transversal presentation. Its rank on $U$ is the minimum over $V\subseteq U$ of
\[
     |U\setminus V|+b(S)-\sum_{F\subseteq S\setminus V} b_F,
      \qquad b(S)=\sum_F b_F.
\]
This is at least $r^*(U)$ by the inequalities. For equality take $S\setminus V$ to be the closure of $S\setminus U$. Removing coloops from that closure preserves nullity and the contained cyclic flats. The defining recursion therefore gives equality there. The dual of a transversal matroid is a strict gammoid \cite{b5-gam}.

For a simple rank-three matroid the test amounts to
\[
    \sum_{L\in\mathcal L} (|L|-2)\le |\bigcup\mathcal L|-3
       \quad\text{for each family of at least two lines}.
\]
Indeed each line receives its nullity, and two lines span. Necessity for rank-three cut representations, including all rank-three gammoids \cite{b5-cuts}, follows by charging the arcs of the minimum shores. Choose a minimum source shore $X_L$ for each line in the single-sink model. It contains just the prescribed terminals, since a line is a flat. Delete vertices from which the sink is unreachable along positive arcs. They may always be included at zero additional cost, and no terminal of a simple matroid is deleted. Hence a zero-capacity shore is empty.

For two lines through $p$, the union costs at least three and the intersection at least one. Submodularity forces equality. Intersect the latter shore with another line shore. If this line contains $p$, the intersection again costs one. If it misses $p$, the union costs at least three, so the intersection is empty. Now charge an arc one unit if its tail belongs to a shore but its two ends lie together in no shore. The total charge weighted by capacities dominates the capacity of the union. Adding a new shore $X$ increases the charge by its capacity minus the charge of the family of its intersections with the previous shores, as is seen on each arc. For each point shared with the previous lines, these intersections include a shore of capacity one, and an intersection from any other point or from a disjoint line cannot meet that shore. The family charge is therefore at least the number of shared points. Summing gives
\[
  3\le 2|\mathcal L|-\sum_{p\in\cup\mathcal L}
           \big(\#\{L\in\mathcal L:p\in L\}-1\big),
\]
which gives precisely the asserted bound.

 For two or three lines it follows from the intersection bound. Parallel elements can always be restored by principal extensions. In rank four check the simplified one-element contractions on both sides by this test. In rank three check the deletions, since contractions have rank two. Reject a proposed minimal obstruction whenever a proper minor fails. In applying the sufficient test one may also assign the remaining multiplicity to the whole ground set in the presence of coloops. If the cyclic part is proper it already receives the full nullity.

\paragraph{Counts and certificates.}
In rank four the generation gives 393 candidates before the principal test, 243 afterwards and 82 after the strict gammoid and minor tests. Isomorphism and duality leave 71. In rank three three candidates survive. Each row of the data gives an index, rank, list of cyclic flats with ranks, certificate type and its data. Bits of masks count upwards from the first position. Signs and ranks are all checked over the integers.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Certificate & Rank four & Self-dual among these & Rank three\\
\midrule
Integral network & 8 & 7 & 0\\
Forced half & 3 & 3 & 0\\
Projection violation & 54 & 40 & 3\\
Separation of the cut system & 6 & 4 & 0\\
\bottomrule
\end{tabular}
\end{center}

For an integral network each pair $(D,j)$ contributes a unit deletion of bit $j$ of $D$, numbering bits from zero. Compute divergence, verify the coordinate sums and use the basis matching test of Theorem~\ref{p5:half}. For that test set the weight at the empty set to make the total $dk$. At every basis subtract the demands at its labels. For each remaining negative unit find an unused positive unit at a superset, moving an earlier match recursively if necessary. The search marks each positive unit once per augmentation. Existence of the resulting matchings proves every required upset inequality.

For a projection certificate the list following the type gives extra copies of assignments, numbered from zero. Use one column per original flat, then the copies in the indicated order. For every row of the stored integer matrix compute the diagonal entries of the projections over the rationals and maximize over bases. The sum strictly exceeds the sum of the column prices. By Corollary~\ref{p5:dual} this also certifies the dual.

The final certificate type gives nonnegative integers $a_j$ and weighted upsets $(c_l,\UU_l)$ specified by their minimal members. The checker verifies
\[
   \sum_l c_l r(E(\UU_l))>\sum_j a_j r(F_j),\qquad
   D\longmapsto \sum_{j\in D}a_j-\sum_l c_l\one_{\{D\in\UU_l\}}
        \quad\text{is increasing}.
\]
The increasing residual vanishes at the empty set and is a nonnegative sum of upset indicators. Integration against a solution of \eqref{p5:sys} would contradict the strict inequality.

Thus the rank-four count for real cuts is $2(54+6)-(40+4)=76$. All three forced halves must be added for gammoids. All proper minors pass by the minor tests. Rank three contributes its three obstructions and rank five their duals. Only the last certificate type leaves $\cl$ undecided. These are records 28, 33, 35, 54, 56 and 59, with the duals of 28 and 33. All their nonempty proper cyclic flats are circuit-hyperplanes.
\end{proof}

\paragraph{The remaining tests.}
The following records admit a separating cut inequality but have no projection certificate in the enumeration. The numbers in the middle column specify the four-point circuit-hyperplanes. For the two additional duals take complements. Write $\kappa$ for the least factor with a cut price $r\le g\le\kappa r$. It bounds both information factors from above.
\begin{center}\small
\begin{tabular}{@{}clcc@{}}
\toprule
Record & Circuit-hyperplanes & Self-dual & $\kappa$\\ \midrule
28 & $1234,\ 1256,\ 3456,\ 1357,\ 2378,\ 4678$ & no & $47/45$\\
33 & $1234,\ 1256,\ 3456,\ 1378,\ 2478$ & no & $16/15$\\
35 & $1234,\ 1256,\ 3456,\ 1378,\ 2578,\ 4678$ & yes & $19/18$\\
54 & $1234,\ 1256,\ 1357,\ 2468,\ 3478,\ 5678$ & yes & $28/27$\\
56 & $1234,\ 1256,\ 1357,\ 2468,\ 4578,\ 3678$ & yes & $28/27$\\
59 & $1234,\ 1256,\ 1357,\ 3468,\ 4578,\ 2678$ & yes & $28/27$\\
\bottomrule
\end{tabular}
\end{center}
For the last column take the lower inequalities of \eqref{p5:sys} at scale one and replace each coordinate equality by an upper bound $\kappa r(F_j)$. This characterizes the sandwich. Necessity uses the same chains, since each terminal label contains $D_i$ and the sets are upsets. Sufficiency follows by the same network and \eqref{p5:cyc}. The data give integer weights on nonempty masks divided by \texttt{den}. The matching check proves feasibility. The weighted upset sum in the last certificate type gives exactly the displayed ratio of charged rank to coordinate cost, proving optimality. The dual rows of 28 and 33 give the same ratios.

For instance, record 33 needs only five independent inputs, by the cyclic flat reduction in Theorem~\ref{p2:flat}. Its records in order are
\[
       ABD,\quad ABE,\quad ACD,\quad ACE,\quad BC,\quad BC,\quad DE,\quad DE.
\]
Each input costs three times its entropy. A failed matrix bound \eqref{p5:major} for these records would eliminate both this example and its dual. Indeed it would give a violating covariance chain, which can also be reversed after inversion. Jacobi's identity gives
$\log\det(\Sigma^{-1}[J^c])=\log\det\Sigma[J]-\log\det\Sigma$.
Consequently each reversed complementary drop is the full drop minus the old one. As in Corollary~\ref{p5:dual}, the dual excess is unchanged after diagonalizing endpoints.

\subsection{How large a factor is necessary?}
For either test write $K$ for the smallest factor multiplying the budget on the right. The four-bit test on the six readers in Theorem~\ref{p2:binary} already excludes the factor one. The size of the loss can be seen more clearly in two dimensions.

\begin{corollary}\label{p5:factors}
For both classical prediction and quantum gains at unrestricted length,
\[
 K(M(K_4))\ge\frac{6+\sqrt5}{8},\qquad
 K(P_7)>1.0107537,\qquad K(P_7^*)>1.0071691 .
\]
\end{corollary}
\begin{proof}\proofmark{factors}
Label six readers by the edges of a tetrahedron, identifying each edge with the opposite pair of vertices. The four inputs sit at the vertices. The readers seeing one input form a triangle of rank two, so the projection budget is eight. Rotate a unit square in the plane by an angle $\theta\in(0,\pi/4)$, labelling its vertices $0,u,v,u+v$ with $u=(\cos\theta,\sin\theta)$ and $v=(-\sin\theta,\cos\theta)$. Replace each vertex $x$ by a column $(1,\epsilon x,\epsilon^2\one_{\{x=u+v\}})^\top$. The columns are independent. Each pair spans in the limit the first axis and its edge direction in the middle plane, as is seen by subtracting the columns and dividing by $\epsilon$. The first row earns three. Each middle axis charges the two parallel sides closer to it and the diagonal closer to it. The sides are disjoint, so the triple is a basis. The total in the limit is at least
\[
    3+4\cos^2\theta+1+\sin(2\theta)=6+2\cos(2\theta)+\sin(2\theta).
\]
Taking $\tan(2\theta)=1/2$ gives $K_{\cl}(M(K_4))\ge(6+\sqrt5)/8$.

Here $K_{\cl}$ denotes the classical factor. The following eight rows strengthen the numerical bound on the seven readers.
\[
 \begin{pmatrix}
 -247&82&-58&-9&-143\\
 86&-255&54&5&150\\
 -254&254&500&210&-500\\
 500&-455&-390&-340&335\\
 82&-246&58&-143&-9\\
 -257&86&-53&151&5\\
 -458&500&392&336&-341\\
 255&-254&-500&-500&210
 \end{pmatrix}
 \qquad
 \begin{matrix}167\\367\\245\\124\\457\\257\\134\\136\end{matrix}
\]
Using the bases at right, the excess lies strictly between $0.107537$ and $0.107538$, by rational arithmetic in \texttt{matroid\_prices.py}. The dual excess is identical. Theorem~\ref{p5:proj} and the monotone-score upper bounds of Theorem~\ref{p2:seven} give
\[
 \begin{aligned}
       1.0107537 &< K_{\cl}(P_7)\le 13/12,\\
       1.0071691 &< K_{\cl}(P_7^*)\le 19/18 .
 \end{aligned}
\]
The same intervals hold for the optimal quantum factors, since prediction is a special case and the monotone-score bounds apply after recovery.

\end{proof}

\subsection{Which integral multiples occur?}
\begin{proposition}\label{p5:multiset}
Write $D(M)$ for the positive integers $d$ such that $d\,r_M$ is an integral cut. Then $D(M\oplus N)=D(M)\cap D(N)$. If $D(M)$ is nonempty, it consists of multiples of its greatest common divisor and contains every sufficiently large such multiple. A single multiplier works for all real cut ranks if and only if their least multipliers are bounded.
\end{proposition}
\begin{proof}\proofmark{multiset}
Restriction to either summand gives one inclusion by Corollary~\ref{p5:scale}. For the other, combine disjoint networks, identifying the sinks. The same construction with common terminals shows closure under addition. Let $a=\min D(M)$. The residues attained modulo $a$ form a subgroup since they are closed under addition in a finite group. They are therefore precisely the multiples modulo $a$ of the greatest common divisor of $D(M)$. Starting from the least attained representative of each such residue, add $a$ repeatedly. Finally a bound $b$ on the first multiplier makes $\operatorname{lcm}(1,\ldots,b)$ work for all the ranks. The converse is immediate.
\end{proof}

\paragraph{The eight-element case.}
A separation of the classical and quantum tests on at most eight elements would require a rank in the last list to pass every classical test and fail a quantum one. A separating inequality for the cut system alone establishes neither assertion.
\begin{research}\label{question-2}
Is there a universal bound on the number of observations needed to reject every failing matroid price, independent of its ground set? Does such a bound exist for each fixed ground-set size if the input alphabets are unrestricted?
\end{research}

\par\endgroup

\begingroup
\piece{V}{Output entropies and matrix tests}{1}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p1:proof:#1]{\ref*{p1:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p1:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\proj}[1]{|#1\rangle\langle #1|}
\newcommand{\op}{\mathcal T}
\newcommand{\cH}{\mathcal H}
\newcommand{\id}{\operatorname{id}}
\newcommand{\sS}{\mathfrak S}
\newcommand{\cF}{\mathcal F}

\section{One input and several channels}
Let $\Phi_j$ be quantum channels from $\C^D$ to $\C^{d_j}$, meaning completely positive trace-preserving maps on their matrices. Write $s_j(z)=S(\Phi_j(\proj z))$ for a unit vector $z$, with $S(\rho)=-\Tr\rho\log\rho$ in natural units and $0\log0=0$. We want a bound on
\[
            m(c)=\min_{\|z\|=1}\sum_j c_j s_j(z)
\]
for arbitrary real coefficients. Different signs occur in coherent information, conditional entropies and comparisons between experiments. Mixed inputs are included by purifying the common input and tracing out the added factor in each channel.

Put $\cH_N=\Sym^N(\C^D)$, $N\ge1$, and $L=N+D$. In the normalized occupation basis indexed by $n_i\ge0$, $\sum_i n_i=N$, use the annihilation operators $a_i\ket n=\sqrt{n_i}\ket{n-e_i}$, zero if $n_i=0$. Form the positive matrices
\begin{equation}\label{p1:mat}
 Y_j=\sum_{i,k=1}^D\Phi_j(|i\rangle\langle k|)\otimes a_i a_k^*,
 \qquad B_j=-\Tr_{\rm out}\left[\frac{Y_j}{L}\log\frac{Y_j}{L}\right].
\end{equation}
The trace removes the output space, leaving a matrix of order $\binom{N+D-1}{D-1}$. Indeed $[a_i a_k^*]$ is a Gram matrix of operators with partial trace $L I$. Thus $Y_j$ is positive with the same partial trace. The $B_j$ need not commute.

\begin{maintheorem}\label{p1:bounds}
Set $\lambda_N=\lambda_{\min}(\sum_jc_j B_j)$, $\eta=(D-1)/L$ and
\[
 \alpha_j=d_j^2/L,\qquad \beta_j=h_2(\eta)+\eta\log d_j,
\]
where $h_2$ is binary entropy in natural units. Then
\begin{equation}\label{p1:main}
 \lambda_N-\sum_j |c_j|(\alpha_j+\beta_j)
       \le m(c)\le\lambda_N+\sum_{c_j<0}|c_j|\alpha_j .
\end{equation}
\end{maintheorem}

\begin{table}[H]\centering\small
\pdfbookmark[1]{Table of results}{p1:front-results}
\caption{Table of results. The numbers lead to the proofs.}\label{p1:tab:results}
\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.105\linewidth}@{}}
\toprule
Setting & Conclusion & Proofs\\
\midrule
All string lengths & Trace inequalities characterize unrestricted conditioning and admit a dual matrix test. & \pfat{trace}, \pfat{extension}\\
Channel entropies & Two-sided spectral bounds on every linear combination. & \pfat{bounds}\\
Positive compressions & Relative variance controls the Jensen gap of $x\log x$, including at zero. & \pfat{gap}\\
Simultaneous approximation & One distribution works for all channel entropies, with one-sided errors. & \pfat{joint}\\
Optimal rates & Identity and measurement channels attain the two error orders. & \pfat{sharp}\\
Fixed probabilities & A matrix for each partition gives lower and upper bounds for common quantum conditioning. & \pfat{partition}\\
Permutation matrices & Negative eigenvalues beyond the error give violations at the original probabilities. & \pfat{word}\\
Mixed states & Alphabet-independent errors for fixed dimensions and ranks. & \pfat{mixed}\\
\bottomrule
\end{tabularx}
\end{table}

For example, an entropy inequality for all states on a fixed tensor product can be tested by taking the channels to be the required partial traces after purification. It holds if and only if the right side of \eqref{p1:main} is nonnegative for every $N$. For fixed dimensions and a strict gap the bounds give a finite decision. At equality the limiting test uses all orders. The matrix order is polynomial in $N$ for fixed $D$.

\paragraph{Relation to earlier work.}
The coherent-state resolution and its polynomial moments are standard in the finite quantum de Finetti theorem \cite{b1-lnr}. We use those moments to control an operator logarithm even at singular outputs. The answer concerns a common distribution for all channels, so one can take differences of entropies. Schur--Weyl methods for entropy vectors include the recoupling result of Christandl, \c{S}ahino\u{g}lu and Walter \cite{b2-csw}. In Section~V.5 we compare the coherent-state construction with the permutation test of Theorem~\ref{p2:orbit}, proving the estimate directly. The permutation test allows words of arbitrary length. Our conclusion there concerns the original fixed list of classical names and a pure conditioning state per letter.

\section{An entropy estimate for a compression}
Let $V$ be an isometry into a Hilbert space carrying a bounded positive operator $X$. Put $Y=V^*XV$ and $f(x)=x\log x$. A spectral gap at zero would let us bound the second derivative of $f$. We use a variance that vanishes with $Y$ instead.

\begin{lemma}\label{p1:gap}
If $V^*X^2V-Y^2\preceq bY$ for $b\ge0$, then
\[
       0\preceq V^*f(X)V-f(Y)\preceq b\,\one_{(0,\infty)}(Y).
\]
\end{lemma}
\begin{proof}\proofmark{gap}
In the splitting into the range of $V$ and its orthogonal complement write the top row of $X$ as $(Y,C)$. Then $CC^*=V^*X^2V-Y^2$. Put $R=(Y+tI)^{-1}$ and let $W$ be the lower diagonal block of $(X+tI)^{-1}$. The block equations give
\[
 0\preceq t\left[V^*(X+tI)^{-1}V-R\right]
        =t R C W C^* R\preceq R CC^* R\preceq b RYR .
\]
The integral of the left difference over $t>0$ gives the Jensen gap, by the formula for $\log x$ integrating $(1+t)^{-1}-(x+t)^{-1}$ and cancelling affine terms. One may first integrate on a compact interval and take limits by spectral calculus. The integral of $RYR$ is the support projection of $Y$.
\end{proof}

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[ax](-.15,0)--(4.63,0)node[right]{$t$};
\draw[ax](0,-.04)--(0,2.43);
\fill[ice,domain=0:4.46,samples=130] (0,0) -- plot(\x,{.44/((.44+\x)^2)})--(4.46,0)--cycle;
\draw[sig,domain=0:4.46,samples=130] plot(\x,{.44/((.44+\x)^2)});
\draw[rust,thick,dashed,domain=0:4.46,samples=130] plot(\x,{1.45/((1.45+\x)^2)});
\node[sea,anchor=west]at(.7,1.52){$y=0.44$};
\node[rust]at(3.31,.66){$y=1.45$};
\begin{scope}[shift={(6.1,0)}]
\node[anchor=west]at(0,1.94){$\ds\int_0^\infty\frac{1}{(y+t)^2}\dd t=\frac1y$};
\node[anchor=west,sea]at(0,.79){$\ds\int_0^\infty\frac{y}{(y+t)^2}\dd t=1$};
\end{scope}
\end{tikzpicture}
\caption{For an eigenvalue $y>0$ of the compression, the relative variance inserts the factor $y$ in the numerator. Both plotted curves have area one on the half-line. At $y=0$ the integrand vanishes. This is the step which permits singular outputs.}
\end{figure}

\section{One distribution for all channels}
Write $\mu$ for rotation-invariant probability on the complex unit sphere. The map
\[
 \op_N(F)=\binom{N+D-1}{D-1}\int F(z)\otimes\proj{z^{\otimes N}}\dd\mu(z)
\]
is a unital compression of multiplication by $F$. Indeed the integral of the projectors commutes with the unitary group and has trace one. The isometry sends a vector to its inner product with $z^{\otimes N}$ times the square root of the binomial coefficient, and acts trivially on any matrix factor.

\begin{theorem}\label{p1:joint}
For every channel in \eqref{p1:mat},
\begin{equation}\label{p1:one}
  0\preceq B_j-\op_N(s_j)\preceq\alpha_j I,\qquad
  \left|\langle z^{\otimes N},B_j z^{\otimes N}\rangle-s_j(z)\right|
                      \le \alpha_j+\beta_j .
\end{equation}
In particular, given any density matrix $\sigma$ on $\cH_N$, a single probability law on unit vectors gives for every $j$ an average of $s_j$ in $[\Tr\sigma B_j-\alpha_j,\Tr\sigma B_j]$.
\end{theorem}
\begin{proof}\proofmark{joint}
Omit $j$ and write $d=d_j$. For monomials of degree $r$ in both $z$ and $\bar z$, integration gives
\begin{equation}\label{p1:mom}
 \op_N(z_{i_1}\cdots z_{i_r}\bar z_{k_1}\cdots\bar z_{k_r})
   =\frac{a_{i_1}\cdots a_{i_r}a_{k_1}^*\cdots a_{k_r}^*}
          {L(L+1)\cdots(L+r-1)} .
\end{equation}
Apply the projector integral at $N+r$ and contract the extra slots. Each annihilation on $z^{\otimes n}$ gives a factor $\sqrt n\,z_i$ and removes one copy. The ratio of the two binomial coefficients cancels the factors from these contractions to give \eqref{p1:mom}.

Put $A(z)=L\Phi(\proj z)$, so $\op_N(A)=Y$. Write the channel as an isometry $U$ followed by a partial trace over an environment with index $r$, and put $b_{ar}=\sum_i U_{ar,i}a_i$. Then $Y_{ab}=\sum_r b_{ar} b_{br}^*$. The degree-two formula and the commutator $[b_{cs},b_{cr}^*]=(UU^*)_{cs,cr} I$ give
\begin{align*}
  [\op_N(A^2)]_{ab}
     &=\frac L{L+1}\sum_{c,r,s} b_{ar}b_{cs} b_{cr}^* b_{bs}^*\\
     &=\frac L{L+1}\left[(Y^2)_{ab}
                 +\sum_{r,s}b_{ar}(\Tr_{\rm out}UU^*)_{s,r} b_{bs}^*\right].
\end{align*}
The transpose of $\Tr_{\rm out}UU^*$ is between zero and $dI$, since $UU^*\preceq I$. The correction matrix is therefore at most $dY$. In particular
\[
                 \op_N(A^2)-Y^2\preceq dY .
\]
Lemma~\ref{p1:gap} applies. Taking the output trace and dividing by $L$ gives the first bound of \eqref{p1:one}, since the linear terms involving $\log L$ cancel. A matrix state gives the common law with density $\binom{N+D-1}{D-1}\langle z^{\otimes N},\sigma z^{\otimes N}\rangle$ relative to $\mu$.

For $\sigma=\proj{z^{\otimes N}}$ let $w$ have that law. Its mean input is $(N\proj z+I)/L$, by \eqref{p1:mom}. For $D>1$ this mean is a mixture of $\proj z$ and the uniform state on its orthogonal complement with proportions $1-\eta,\eta$. The entropy of the mean output differs from $s(z)$ by at most $h_2(\eta)+\eta\log d$ by the entropy bounds for a binary mixture. To bound the mean of the entropies from below, a sharper argument avoids paying twice for mixing.

Indeed the law of $w$ is invariant under rotations fixing $z$. For each $w$ let $r=1-|\langle w,z\rangle|^2$. Averaging the relative phase gives the mixture of $\proj z$ and a pure orthogonal state with weights $1-r,r$. The Holevo information of the phase ensemble at the output is at most $h_2(r)$ by data processing, since that is its value at the input. Concavity bounds its average output entropy below by $(1-r)s(z)-h_2(r)$. Average and use $\E r=\eta$. The upper bound follows from concavity and the mean output bound. For $D=1$ the input is fixed. Apply the first part of \eqref{p1:one} to finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p1:bounds}]\proofmark{bounds}
For a lowest eigenvector the common law in Theorem~\ref{p1:joint} bounds the minimum from above by its average, with only negative coefficients incurring the error $\alpha_j$. In the other direction use $z^{\otimes N}$ at a minimizing input. These arguments give \eqref{p1:main}. They also describe the two inclusions between the convex hull of the entropy vectors and the convex set of simultaneous expectations of the $B_j$, with the coordinate errors in \eqref{p1:one}.
\end{proof}

\begin{proposition}\label{p1:sharp}
For fixed dimensions the orders $1/N$ and $(\log N)/N$ in the two assertions of \eqref{p1:one} cannot be improved uniformly for \eqref{p1:mat}.
\end{proposition}
\begin{proof}\proofmark{sharp}
For the identity channel with $D>1$, $s=0$ and $Y$ is $N+1$ times the projection to $\Sym^{N+1}$ in $\C^D\otimes\cH_N$. This follows by composing the creation map with its adjoint. Thus $B=\log(L/(N+1))I$. For basis measurement of a qubit the eigenvalues of $B$ are $h_2((k+1)/(N+2))$ for $0\le k\le N$ by the occupation formula. Their minimum exceeds the true minimum zero by order $(\log N)/N$.
\end{proof}

\section{Classical names conditioned on a quantum system}
A letter $i$ of probability $p_i$ carries a pure conditioning state $\proj{u_i}$. Denote the conditioning system by $R$. For a partition $P$ let $h_P=H(P(i)\mid R)$, using von Neumann entropy of the joint classical-quantum state minus the entropy of $R$. We keep all the names of the same letter together. For a fixed alphabet of $g$ letters, vectors in $\C^g$ suffice by taking their span.

For variable probabilities and prescribed partitions the channel formulation is particularly simple. The matrix $G$ with entries $\sqrt{p_i p_j}\langle u_i,u_j\rangle$ ranges over all density matrices of order $g$. Let $\Delta_P$ zero the entries between different cells of $P$. Then
\[
                         h_P=S(\Delta_P G)-S(G).
\]
Indeed a matrix and its Gram product in the opposite order give the same positive eigenvalues, applied first to all columns and then separately to the cells. Use Theorem~\ref{p1:bounds} with $D=g^2$ to purify $G$. This tests a fixed list with free probabilities. A mixed conditioning state per letter can be split into pure states with repeated names, which may increase the alphabet.

\paragraph{Fixed probabilities.}
Take $p_i=n_i/N$ with $n_i$ nonnegative integers summing to $N$. A zero count may be omitted. Put $\cF=\bigotimes_i\Sym^{n_i}(\C^g)$ and use the product $\op$ of the maps $\op_{n_i}$ from Section~V.3, now with $D=g$. For a cell $C$ of size $k$ and total count $n_C$ write
\[
  A_C^0=\sum_{i\in C}n_i\proj{u_i},\qquad
  A_C=\sum_{i\in C}(n_i+g)\proj{u_i},\qquad
  Y_C=\op(A_C)=k I+\sum_{j\text{ in }C}(0\,j).
\]
The last sum swaps an extra copy of $\C^g$ at position zero with each of the $n_C$ tensor positions. The sum preserves $\C^g\otimes\cF$. This formula follows from $a_i a_l^*=\delta_{il}+a_l^*a_i$ in each symmetric factor. Write $\Omega$ for the full letter set and define
\begin{equation}\label{p1:fixed}
 F_C=\Tr_0 f(Y_C),\qquad
 W_P=F_\Omega-\sum_{C\in P}F_C,\qquad
 N h_P=\Tr f(A_\Omega^0)-\sum_{C\in P}\Tr f(A_C^0).
\end{equation}
The last identity follows from the entropy of a block diagonal state. Put $\ell=\log(e(N+g^2+1))$.

\begin{theorem}\label{p1:partition}
For all partitions simultaneously we have
\[
       \|W_P-N\op(h_P)\|\le4(g+1)g^2\ell .
\]
Every fixed tuple $(u_i)$ gives a unit vector $v=\bigotimes_i u_i^{\otimes n_i}$ with
\[
        |\langle v,W_P v\rangle-Nh_P|\le 12(g+1)g^2\ell .
\]
Thus the minimum of $\sum c_P h_P$ at these probabilities lies between
\[
  \lambda-12(g+1)g^2\ell\|c\|_1/N\quad\text{and}\quad
  \lambda+4(g+1)g^2\ell\|c\|_1/N,\qquad
  \lambda=\lambda_{\min}\left(\sum c_P W_P/N\right).
\]
\end{theorem}
\begin{proof}\proofmark{partition}
For each $i$ the first moment of $(n_i+g)\proj{u_i}$ is $Y_i$, which is $n_i+1$ times a projection. Its second moment is $(n_i+g)Y_i$. Cross terms agree in both orders with products of first moments by independence of the sphere integrals. Thus
\[
                   \op(A_C^2)-Y_C^2=(g-1)Y_C .
\]
By Lemma~\ref{p1:gap} the trace error is at most $g(g-1)$ per cell.
Replacing $A_C$ by $A_C^0$ costs at most $(kg+g)\ell$ in trace. Indeed the ordered eigenvalues only decrease, their total decrease is $kg$, and the change in $f$ on $[0,1]$ has absolute value at most one per eigenvalue. On $[1,N+g^2]$ use the derivative bound $\ell$. The map $\op$ is a contraction on real functions. Sum these bounds for the cells and for $\Omega$ to get the first assertion.

For the vector $v$ the law in the coherent-state integral is a product. Let $w_i$ denote the random unit vectors. By \eqref{p1:mom}, the mean of $\proj{w_i}$ is a mixture of $\proj{u_i}$ and a state orthogonal to it with second weight $\epsilon_i=(g-1)/(n_i+g)$. Take $g>1$, the one-letter case being immediate. For a cell with $n=n_C>0$, put
\[
 \rho=\sum_{i\in C}\frac{n_i}{n}\proj{u_i},\quad
 \sigma=\sum_{i\in C}\frac{n_i}{n}\proj{w_i},\quad
 \epsilon=\sum_{i\in C}\frac{n_i}{n}\epsilon_i,\quad
 b(x)=h_2(x)+x\log g .
\]
The mean $\E\sigma$ and $\rho$ share the positive part $\sum_{i\in C}(n_i/n)(1-\epsilon_i)\proj{u_i}$ of trace $1-\epsilon$. Thus $|S(\E\sigma)-S(\rho)|\le b(\epsilon)$ by the mixture bounds. Moreover
\[
    S(\E\sigma)-\E S(\sigma)\le
             \sum_{i\in C}(n_i/n) b(\epsilon_i).
\]
Indeed retaining the label $i$ in the output can only increase the Holevo information about the random tuple. Given $i$, the output is pure for each tuple and its average has entropy at most $b(\epsilon_i)$.

Since $b(x)\le x\log(eg/x)$, $n_i\epsilon_i\le g$ and each $\epsilon_i\ge1/(N+g)$, we have $n_i b(\epsilon_i)\le2g\ell$. The same argument gives $nb(\epsilon)\le2kg\ell$. The error in the expected trace of $f(A_C^0)$ is therefore at most $4kg\ell$. Summing over the cells and the full set adds at most $8g^2\ell$ to the first estimate. The eigenvalue bounds follow by evaluating at a minimizing tuple and using the probability law of a lowest eigenvector for the other direction.
\end{proof}

\section{From a permutation eigenvector to the original letters}
Place the letters in a word of type $(n_i)$. Let $G=\sS_N$ act on positions, $K$ preserve letters and $H_P$ preserve the names of the cells. Thus $H_P$ is a product of symmetric groups on the positions of individual cells. In a unitary representation put
\[
 D_H=\sum_{\lambda\in\widehat H}\log(\dim\lambda)\,\Pi_\lambda^H,\qquad
 Z_P=\log[H_P]\,I+D_{H_P}-D_G ,
\]
where the projections are onto full isotypical components. All $Z_P$ preserve the $K$-fixed space. The test in Theorem~\ref{p2:orbit} uses the $K$-fixed space of $\C[G/K]$. Its orbit construction can change one letter into a word of cell names. Here a negative eigenvalue of sufficient size yields a violation for the original names.

\begin{theorem}\label{p1:word}
Put $b_N=16(g+1)g^2\ell$. For every state $\tau$ on $\C[G/K]^K$ there is a probability law of tuples of pure states in $\C^g$ with
\[
          |\Tr(\tau Z_P)-N\E h_P|\le b_N
\]
for every partition at once, at the original probabilities $n_i/N$. Conversely every tuple has a matrix state giving the same estimate with $h_P$ in place of $\E h_P$. In particular
\begin{equation}\label{p1:test}
  \left|\lambda_{\min}\left(\sum_P c_P Z_P/N\right)
       -\min_{(u_i)}\sum_P c_P h_P\right|\le b_N\|c\|_1/N.
\end{equation}
A lowest eigenvalue below $-b_N\|c\|_1$ before division by $N$ gives a strict violation on the original alphabet. Nonnegativity at fixed rational probabilities is equivalent to the lower bound $-b_N\|c\|_1$ at every positive multiple of their count vector.
\end{theorem}

\begin{proof}\proofmark{word}
The representation on $\C[G/K]$ embeds into $(\C^g)^{\otimes N}$ by identifying a word with a tensor of basis vectors. The $K$-fixed space in the full tensor product is $\cF$. Conversely the cyclic span of any $K$-fixed vector is a quotient of $\C[G/K]$ by sending the base coset to that vector and extending equivariantly. Orthogonal decomposition, or polar decomposition of this map, embeds the span isometrically into $\C[G/K]$. This preserves all matrix elements of group algebra operators. Thus it suffices to compare $Z_P$ with $W_P$ on $\cF$.

\paragraph{The cost of adding one box.}
Fix a nonempty cell of $k$ letters and $n$ positions. Write $D_C$ for $D_{\sS_n}$ acting on those positions. We show
\begin{equation}\label{p1:box}
     \|F_C-(f(n)I-D_C)\|\le 4 g^2\ell.
\end{equation}
By Schur--Weyl duality decompose the $n$ positions according to diagrams $\lambda$ with at most $g$ rows, padding with zeros. On adjoining position zero the sum of swaps in $Y_C$ is the Jucys--Murphy element. On the branch adding one box in row $a$ its eigenvalue is the content $x_a=\lambda_a+1-a$ \cite{b1-jm,b1-young}. The output trace is scalar on the original $\lambda$ block, since it commutes with both the symmetric and unitary groups. Its value there is
\[
                 \sum_{a=1}^g w_a f(k+x_a),\qquad
      w_a=\prod_{b\ne a}\left(1+\frac1{x_a-x_b}\right).
\]
Indeed tensoring the unitary representation with the defining one adds one box with multiplicity one. Taking the trace divides the new unitary dimension by the original one, giving $w_a$ by the Weyl dimension formula. Forbidden additions have weight zero. For a block meeting $\cF$, every argument with positive weight is nonnegative by positivity of $Y_C$ there. Equivalently the product of $k$ symmetric powers has diagrams with at most $k$ rows. Evaluate $f$ on the full tensor space using any extension to negative arguments before restriction.

\paragraph{Why the weights cost only logarithmically.}
The $x_a$ are strictly decreasing integers. Expansion at infinity in
\[
         \prod_a\left(1+\frac1{z-x_a}\right)
                =1+\sum_a\frac{w_a}{z-x_a}
\]
gives $\sum w_a=g$ and $\sum_a(w_a-1)x_a=\binom g2$. Also $\sum_{a\le j} w_a\ge j$. Indeed omitting the factors indexed by $b>j$ only decreases the first $j$ weights and the reduced weights sum to $j$. Consequently
\[
 0\le\sum_a(w_a-1)\lambda_a
 \le\sum_a(w_a-1)x_a=\binom g2
\]
by partial summation since each consecutive gap of $\lambda$ is at most that of $x$. On integer arguments $f$ has successive differences between zero and $\ell$. Another partial summation bounds $\sum_a(w_a-1)f(\lambda_a)$ between zero and $\ell\binom g2$. Replacing $\lambda_a$ in the weighted terms by $k+x_a$ costs at most $g^2\ell$, since each argument moves by at most $g$.

Finally the hook formula gives the symmetric group dimension
\[
         d_\lambda=n!\,\frac{\prod_{a<b}(x_a-x_b)}
                                  {\prod_a(\lambda_a+g-a)!}.
\]
Its log differs from $\log(n!/\prod_a\lambda_a!)$ by at most $\binom g2\ell$, since both the numerator product and the added factorial factors lie between one and $(n+g)^{\binom g2}$. The integral bounds for the logarithm give $|\log r!-(f(r)-r)|\le\ell$ for $0\le r\le N$. Thus $|\log d_\lambda-f(n)+\sum_a f(\lambda_a)|\le 2g^2\ell$. This proves \eqref{p1:box}.

\paragraph{The common law.}
Apply \eqref{p1:box} to each cell and to $\Omega$. The log dimensions add on direct products, and $\log[H_P]$ differs from $f(N)-\sum_C f(n_C)$ by at most $(g+1)\ell$. We have
\[
              \|Z_P-W_P\|\le(4g^2+1)(g+1)\ell .
\]
For the forward estimate take the law given by $\op$ in Theorem~\ref{p1:partition}. For the converse take the product vector there. In its proof the second error is at most $4(g+1)g^2\ell+8g^2\ell$, so even after adding the displayed bound both errors fit $b_N$. This proves \eqref{p1:test}. The final equivalence follows by dividing by $N$ along multiples.
\end{proof}

\section{Mixed conditioning states with prescribed probabilities}
When the dimension of the conditioning register is fixed, we can avoid refining the letters and can allow irrational weights. Let $p_i$ be any probabilities on $g$ letters. Letter $i$ carries an arbitrary state $\rho_i$ of order $d$ and rank at most $r\le d$. Purify each one by a vector in $\C^D$ with $D=dr$. Use $N$ copies in each of the $g$ factors and put $L=N+D$. On factor $i$ let $X_i=Y_i/L$ be \eqref{p1:mat} for tracing out the purifying space, tensored with identities on the other factors. Define
\[
 X_C=\sum_{i\in C}p_i X_i,\qquad
 U_P=\Tr_{\rm out} f(X_\Omega)-\sum_{C\in P}\Tr_{\rm out} f(X_C).
\]
The order of $U_P$ is $\binom{N+D-1}{D-1}^{g}$.

\begin{theorem}\label{p1:mixed}
Write $a=d^2/L$, $b=h_2((D-1)/L)+((D-1)/L)\log(dD)$. For every matrix state there is one distribution of ensembles with the stated probabilities, ranks and dimension for which the expectations of $U_P$ differ from the mean conditional entropies by at most $a$ for all $P$. Conversely each ensemble admits one vector whose expectations have errors at most $a+2b$. In particular, for $\mu_N=\lambda_{\min}(\sum_P c_P U_P)$,
\[
  \mu_N-(a+2b)\|c\|_1\le\min_{(\rho_i)}\sum_P c_P h_P
                              \le\mu_N+a\|c\|_1 .
\]
\end{theorem}
\begin{proof}\proofmark{mixed}
Use the product of the $g$ coherent-state integrals, denoted by $T$. For $R_C=\sum_{i\in C}p_i\rho_i$, independence cancels the cross terms. The variance estimate in the proof of Theorem~\ref{p1:joint} gives
\[
 T(R_C^2)-X_C^2\preceq \frac dL\sum_{i\in C}p_i^2 X_i
         \preceq \frac dL\big(\max_{i\in C}p_i\big)X_C .
\]
Consequently $T(\Tr f(R_C))-\Tr_{\rm out} f(X_C)$ lies between zero and $a\max_{i\in C}p_i$ times the identity. These upper bounds sum to at most $a$ over all cells. The error for $\Omega$ has the same sign and size at most $a$, so subtraction costs at most $a$.

For a product of coherent vectors, condition on any cell of positive mass. The mean of its normalized output is a mixture of the original output and another state with second weight $(D-1)/L$. Its entropy is at most the original entropy plus $b$. For the lower bound, the entropy of the mean is at least $1-(D-1)/L$ times the original entropy. Its excess over the mean entropy is the Holevo information of the random tuple at the output. Retaining the letter and its purification can only increase this information. Given the letter, the mean purified state has entropy at most $h_2((D-1)/L)+((D-1)/L)\log D$ and each sample is pure. Thus the mean output entropy is within $b$ of the original. Multiplication by the cell probabilities and subtraction of the full-set term costs at most $2b$, since the classical entropy of the names is fixed. This proves the bounds.
\end{proof}

\paragraph{Application to shared observations.}
Suppose a price inequality has been written as a linear combination of the conditioned entropies of classical names. In particular an entropy of $X_D$ given a classical history $Y$ and $R$ contributes the two partitions $(X_D,Y)$ and $Y$ with opposite coefficients. A strict violation at arbitrary probabilities persists at rational ones by continuity. Theorem~\ref{p1:word} therefore permits fixed lists to be tested separately. It requires no closure hypothesis on the list under taking words. The bounds depend on the number of pure letters, which can grow when mixed states are refined.

\section{A trace test for unrestricted conditioning}
Consider a finite list of partitions $P$ of a finite alphabet $\Omega$, with real coefficients $c_P$. For $n$ copies, $P^n$ gives the string of cell names. The requirement on the list is
\begin{equation}\label{p1:allpowers}
 \sum_P c_P H(P^n(X)\mid R)\ge0
\end{equation}
for every $n$, arbitrary laws on $\Omega^n$ and every finite quantum register $R$. In particular the letters need not be independent. We specify below when taking powers is automatic.

Write $\tau=\Tr/r$ for normalized trace in order $r$. Take positive semidefinite matrices $E_i$ indexed by letters with $\sum_i E_i=I$, and put $E_C=\sum_{i\in C}E_i$. Define
\[
        h_P(E)=\sum_{C\in P}\tau(-E_C\log E_C).
\]
At $r=1$ this is the ordinary entropy of a cell name. For arbitrary $r$, prepare the classical letter and register in the state with diagonal blocks $E_i/r$. Its average quantum state is $I/r$, and its conditional entropy is $h_P(E)$. This realizes one direction of the next equivalence.

\begin{maintheorem}\label{p1:trace}
Condition \eqref{p1:allpowers} is equivalent to
\begin{equation}\label{p1:traceform}
                 \sum_P c_P h_{P^n}(E)\ge0
\end{equation}
in every order on every power. Real matrices suffice. Suppose a state on the original alphabet has slack $-\epsilon<0$ in \eqref{p1:allpowers} at $n=1$. Write
\[
 s=S(R),\qquad a=\sum_P(c_P)_+,\qquad
 T=\sum_P(-c_P)_+\log |P|,
\]
where $|P|$ counts the cells. One obtains a strict violation of \eqref{p1:traceform} whenever
\[
         n\epsilon>2a\big(\log(1+ns)+3\big).
\]
One may take complex order at most $\exp(1+\lceil8nsT/\epsilon\rceil)$ or twice this order over the reals.
\end{maintheorem}

The number of copies in this bound depends on the entropy of $R$. It is independent of its dimension and the alphabet size at fixed $s,a,\epsilon$. The order bound also uses the negative terms. The construction works for every list simultaneously up to the selection of one spectral interval.

\begin{proof}\proofmark{trace}
Take $n$ independent copies of the violating state. Its slack is $-n\epsilon$. Pinch the mean quantum state $\rho$ and every letter block by the spectral projections of $\rho$ for
\[
                   j\le-\log\lambda<j+1,\qquad j=0,1,\ldots
\]
on its support. The mean state does not change. If $p_j$ is the mass of an interval, then $\sum j p_j\le ns$ and
$H(p)\le \log(1+ns)+1$, by comparison with the geometric law of mean $ns$ (the zero case is immediate). For each partition, pinching increases the conditional entropy by an amount in $[0,H(p)]$. Indeed it is an average of unitary conjugations. Copying the interval into an ancilla is an isometry, and discarding the ancilla increases the joint entropy by at most its entropy $H(p)$. After pinching, the conditional entropy is the average of those in the normalized intervals, since the interval can be read from the register.

\paragraph{Completing an interval.}
Let $\rho_j$ be the normalized mean state there and $r_j$ its rank. Put $t_j=(r_j\|\rho_j\|)^{-1}\ge e^{-1}$. Multiply all letter blocks by $t_j$ and add $I/r_j-t_j\rho_j$ to a single fixed letter. This gives a state of the form in \eqref{p1:traceform}. With a binary flag marking the new mass, the conditional entropy of any name equals $t_j$ times its old value. Forgetting the flag adds between zero and $h_2(t_j)$ by the chain rule and nonnegativity of classical conditional entropy given quantum information. After division by $t_j$ the error is at most $e\log2<2$.

Let $V_j$ be the resulting slack divided by $t_j$. The two one-sided errors give
\[
       \sum_j p_j V_j\le -n\epsilon+a(\log(1+ns)+3)<-n\epsilon/2 .
\]
The completion has conditional entropy at most $n\log |P|$ before division, so $V_j\ge-e nT$. Using this latter bound, put $J=\lceil 8nsT/\epsilon\rceil$. By Markov's inequality the total contribution from $j>J$ is at least $-e n\epsilon/8$ (and zero when $s=0$). Some $j\le J$ therefore has negative slack, with $r_j\le e^{j+1}$ by the original eigenvalue bound. Realification doubles every eigenvalue multiplicity and preserves normalized traces.

If a failure begins on a power, apply the same argument to that alphabet and take a further power. This proves necessity of unrestricted validity from the trace tests, while the block construction gives the converse.
\end{proof}

\subsection{A dual formulation with ordinary probabilities}
Write $p_P=c_P$ on the positive list and $q_P=-c_P$ on the negative list. Ignore zero coefficients. Call a family of Hermitian matrices $A_{P,C}$ normalized if
$\sum_{C\in P}\tau e^{A_{P,C}}=1$ for each of its partitions. Write $P(i)$ for the cell containing $i$.

\begin{maintheorem}\label{p1:extension}
On a fixed alphabet at fixed order, \eqref{p1:traceform} with $n=1$ holds for all $E$ if and only if every normalized family $A$ on the positive list admits a normalized family $B$ on the negative list and one traceless Hermitian $Y$ with
\begin{equation}\label{p1:dom}
  \sum_{P:\,c_P<0}q_P B_{P,P(i)}
       -\sum_{P:\,c_P>0}p_P A_{P,P(i)}\succeq Y
                 \qquad (i\in\Omega).
\end{equation}
At order one this says that for any strictly positive probability vectors $a_P$ on the positive cell lists there are such vectors $b_P$ on the negative lists satisfying
\[
        \prod_{P:\,c_P>0} a_P(P(i))^{p_P}
        \le \prod_{P:\,c_P<0} b_P(P(i))^{q_P}\qquad(i\in\Omega).
\]
If this scalar assertion holds, \eqref{p1:dom} holds whenever the positive family commutes, in every order.
\end{maintheorem}

\begin{proof}\proofmark{extension}
We may relax every normalization to $\le1$, since adding a common scalar to a partition restores equality. For each $P$,
\[
 h_P(E)=\inf_{\sum_C\tau e^{A_C}\le1}
                       -\sum_C\tau(E_C A_C).
\]
This follows from nonnegativity of relative entropy applied to the two block matrices with blocks $E_C/r$ and $e^{A_C}/r$, normalizing the latter. Approximate the former by faithful states for equality. For fixed $A$, the assertion to test is therefore
\[
          \min_E\sup_B\sum_i\tau(E_i D_i)\ge0,
\]
where $D_i$ is the left side of \eqref{p1:dom}. The two optimizations commute by Sion's minimax theorem \cite{b1-sion}. The $E$ set is compact and convex, the relaxed $B$ set is convex by convexity of trace exponential, and the objective is bilinear in $E,B$ up to a linear term. For fixed $B$ the minimum is $\max_{Y\preceq D_i}\tau Y$, by semidefinite duality with strictly feasible $E_i=I/|\Omega|$. This duality also follows by pairing $\sum_i E_i=I$ with $Y$.

There is no closure loss. Every $B_{P,C}\preceq(\log r) I$ by normalization. Thus $Y$ is bounded above, and a trace lower bound along a maximizing sequence bounds it below too. Each cell contains a letter, so \eqref{p1:dom} and the upper bounds on the other terms bound that cell's $B$ below. Take limits and subtract a scalar from $Y$ to make it traceless. The converse follows immediately by pairing \eqref{p1:dom} with $E_i$ and summing.

Finally, if $A$ commutes, work in a common eigenbasis. For fixed $A$ the positive linear cost is unchanged by deleting off-diagonal entries of the $E_i$, while each entropy on the negative list can only increase. Thus the minimum is attained for diagonal $E$. Apply scalar validity separately on each diagonal coordinate and average. The scalar product formula follows by exponentiating \eqref{p1:dom} at order one.
\end{proof}

\paragraph{What a separation requires.}
For a classical name list passing the scalar test, even a noncommuting $E$ poses no difficulty if its sums $E_C$ on the positive list commute with one another. Diagonalizing those sums preserves the positive entropies and increases the negative ones. In general, for any orthonormal basis and diagonal projection $\Delta$, the possible negative slack is at most
\[
       \sum_{P:\,c_P>0}p_P\sum_{C\in P}
                     \tau\big[E_C(\log E_C-\log\Delta E_C)\big].
\]
This follows by subtracting the diagonal inequality. The summands are defined on supports, or by a limit. One can minimize the right side over the basis. No commutation is required on the negative list.

\paragraph{Application to successive observations.}
To spell out the unrestricted implication, let $h$ be a monotone submodular price on the subsets of the readers, with $h(\varnothing)=0$. Input $l$ goes to $A_l$ and reader $i$ knows the inputs in $D_i=\{l:i\in A_l\}$. Take any $k$ vectors $b_j$ in the base polytope of $h$, so they are nonnegative, their sums on each subset are bounded by its price and equality holds on the full set. On arbitrary classical tuples $(X,Y_2,\ldots,Y_{k-1})$ put $Z_j=(Y_2,\ldots,Y_j)$ with $Z_1$ empty. Use the following list, expanding each conditional entropy as a difference of joint entropies given $R$:
\[
 \sum_l(h(A_l)-b_1(A_l))H(X_l\mid R)
  +\sum_{j<k}\sum_i(b_{ji}-b_{j+1,i})H(X_{D_i}\mid Z_j R).
\]
Here $b_j(A)=\sum_{i\in A}b_{ji}$. Theorem~\ref{p2:condition} on common conditioning identifies the classical price test with nonnegativity for constant $R$ on all such lists. The quantum test allows arbitrary $R$. Each power is already a list of the same form, since one can group strings coordinate by coordinate. Thus the question is whether the scalar product inequalities for a price force the matrix inequalities \eqref{p1:dom} for that price. This passage preserves the number of stages. It does not require comparing unrelated entropy inequalities.

\begin{research}\label{question-3}
Do the scalar tests for a price force \eqref{p1:dom} in every order for every list arising from successive observations? The positive matrices in any counterexample must resist simultaneous diagonalization. The scalar tests must hold for the price on \emph{every} assignment and at every length.
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{VI}{Rank queries and independent tightenings of a gammoid}{unitVI}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[VI:#1]{Theorem~\ref*{VI:#1}}}
\newcommand{\pglink}[1]{\hyperref[VI:#1]{p.~\pageref*{VI:#1}}}

\section{Tightening a basis}

A gammoid is the matroid of subsets linkable by vertex-disjoint directed
paths to a fixed target set. We construct a single gammoid for which a
change to any one of exponentially many individual rank values produces
a specified eight-element minor. Even an algorithm given the entire
original graph must search for the changed rank.

Write $V_8$ for the V\'amos matroid on four disjoint pairs $A,B,C,D$.
It has rank four. Among four-element sets its only nonbases are
\[
 AB,\quad AC,\quad AD,\quad BC,\quad BD ,
\]
where juxtaposition denotes union. Denote by $V^-$ the matroid obtained
by relaxing $AB$, so that just the other four sets remain nonbases.
We use $V^-$ only as local notation. Tightening a free basis means making
it a circuit-hyperplane while keeping all other bases.

\begin{maintheorem}\label{VI:family}
Let $m=2t\ge2$, $h\ge0$, $r=m+4+h$ and
$\mathcal T=\binom{[m]}t$. There are matroids $M_{\mathcal F}$ of rank
$r$ on the same $2r$ elements, one for each $\mathcal F\subseteq\mathcal T$,
and distinct $r$-sets $B_T$, $T\in\mathcal T$, such that
\[
 r_{\mathcal F}(X)=r_\varnothing(X)-\ind_{\{X=B_T\text{ for some }T\in\mathcal F\}} .
\]
The matroid $M_\varnothing$ is a gammoid. For each $T$ a fixed minor
operation gives $V_8$ if $T\in\mathcal F$ and $V^-$ otherwise.
All members are 3-connected and satisfy
\[
 r_{\mathcal F}(X)+r_{\mathcal F}(E\setminus X)-r
 \ \ge\ \min\{|X|,|E\setminus X|,h+2\}.
\]
\end{maintheorem}

The oracle method of varying transversals of spike legs is classical.
Geelen \cite[\S\S3--4]{geelen} discusses exponential tests for a free
spike and for fixed minors. Here the two outcomes are separated
simultaneously by a network realization on one side and a V\'amos
minor on the other. The connectivity parameter costs two elements per
unit of increase.

\clearpage

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[VI:base]{The gammoid}&Two capacity bounds make every specified basis free.&\pglink{pf:base}\\
\hyperref[VI:minor]{Eight points}&One fixed contraction and deletion reads each bit independently.&\pglink{pf:minor}\\
\hyperref[VI:family]{Connectivity}&A rank change remains confined to a single basis as connectivity grows.&\pglink{pf:family}\\
\hyperref[VI:queries]{Recognition}&Classical and quantum query bounds, certificates and circuit inputs.&\pglink{pf:queries}\\
\hyperref[VI:classes]{Applications}&The same promise separates graph cuts, representability and information inequalities.&\pglink{pf:classes}\\
\bottomrule\end{tabularx}
\end{center}

\section{A gammoid with many free bases}

We start with $m$ disjoint pairs $P_i$, called the selector pairs, and
four disjoint triples $A',B',C',D'$. Put $L=\{A',B'\}$ and
$R=\{C',D'\}$. Give every block a vertex. Each of its elements is a
source with a unit arc to the vertex of its block. The following arcs
lead from the block vertices towards a common sink.
\begin{itemize}
\item For each edge of the complete bipartite graph between $L$ and $R$
there is a shared exit of capacity one, accessible from either endpoint.
\item There are two further vertices with sink capacities $t+2$ and $t$.
Each left triple has one unit arc to the first and each right triple
one to the second. Every selector pair has one unit arc to each.
\end{itemize}
Access to a shared exit can be given unit capacity. The rank of a set
is the maximum flow from its sources. This is a gammoid by replacing
capacities by parallel unit arcs and using the directed line graph,
with the first arcs as ground elements and the final arcs as targets.
It is also an integral cut by max-flow min-cut.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
 block/.style={draw=MidnightBlue,rounded corners=2pt,fill=MidnightBlue!6,minimum width=1.14cm,minimum height=.58cm},
 slot/.style={draw=BurntOrange,fill=BurntOrange!8,rounded corners=2pt,inner sep=3pt},
 e/.style={->,semithick,MidnightBlue},free/.style={->,gray,thin}]
\node[block] (a) at (0,2.7){$A'$};
\node[block] (b) at (0,.7){$B'$};
\node[block] (c) at (6.4,2.7){$C'$};
\node[block] (d) at (6.4,.7){$D'$};
\foreach \p/\q/\z/\lab in {a/c/3.2/A'C',a/d/2.2/A'D',b/c/1.2/B'C',b/d/.2/B'D'}{
 \node[slot] (s\p\q) at (3.2,\z){$\lab$};
 \draw[e] (\p.east)--(s\p\q.west);
 \draw[free] (\q.west)--(s\p\q.east);
}
\node[slot] (l) at (0,-1.22){$t+2$};
\node[slot] (r) at (6.4,-1.22){$t$};
\draw[e] (a.west)--++(-.6,0)|-(l.west);
\draw[e] (b)--(l);
\draw[free] (c.east)--++(.6,0)|-(r.east);
\draw[free] (d)--(r);
\node[block] (i) at (3.2,-1.22){$P_i,\ i\in T$};
\draw[e] (i)--node[above]{$1$}(l);
\draw[e] (i)--node[above]{$1$}(r);
\node[align=left,anchor=west,text width=4.35cm] at (8.2,1.05)
{The two left triples use all four shared exits and two places on the left. Each of the $t$ selected pairs uses one place on each side.};
\end{tikzpicture}
\caption{A full flow for $A'B'P(T)$. Blue arcs carry flow. Each orange
vertex leads to the sink, with unit capacity for the four central exits.
Only one representative of the selected pairs is drawn.}\label{VI:fig:routes}
\end{figure}

For $T\in\mathcal T$ put $P(T)=\bigcup_{i\in T}P_i$. A basis $B$ is
free if every $B-e+f$ with $e\in B$ and $f\notin B$ is a basis.

\begin{lemma}\label{VI:base}
The sets $A'B'P(T)$ are free bases of rank $2t+6$.
\end{lemma}
\begin{proof}\phantomsection\label{VI:pf:base}
Figure~\ref{VI:fig:routes} attains the total sink capacity. Removing one
source in a selected pair allows either of its two places to be vacated.
A new selector source can use either place, and a right triple source
can use the right one. If a source in a left triple is removed, a new
selector source can use its left place. For a new source in a right
triple, vacate instead the unique exit shared by the two triples.
These are all exchanges.
\end{proof}

Contract one distinguished element from each of $A',B'$ and delete
one element of each of $C',D'$. Denote the remaining pairs by $A,B,C,D$.
This gives the desired positive matroid for $h=0$. Gammoids are closed
under minors \cite{ip}. The sets $B_T=ABP(T)$ remain free bases,
since the contracted elements are in every displayed basis and the
deleted elements in none. We now identify their eight-element minors.

\begin{lemma}\label{VI:minor}
Contract $P(T)$ and delete the other selector pairs. The resulting
matroid is $V^-$. Tightening any collection of the $B_U$ changes this
minor to $V_8$ exactly when the collection contains $B_T$.
\end{lemma}
\begin{proof}\phantomsection\label{VI:pf:minor}
Before contracting the two distinguished elements, a linkage containing
all $2t$ selected selector elements has to spend $t$ places on each
side. The residual targets for the four triples are therefore the
four shared exits and two left places, one accessible from each left
triple. This is an ordinary matching problem with six slots. Each left
triple sees three slots, each right triple sees two.

After the two further contractions, consider four remaining elements
with counts $a,b,c,d$ on the four pairs. To complete a basis the
matching demands are $a+1,b+1,c,d$. Hall's inequalities can be tested
on whole groups since all elements in a group have the same neighbors.
Single-group bounds hold. The two left groups see six slots and the
two right groups see four. A mixed pair sees four, so it fails exactly
when both corresponding counts are two. Three groups with both left
groups see all six. Three groups with both right groups see five and
have demand at most five, since the omitted left group needs at least
one. Thus the four mixed pairs are exactly the nonbases.

The contraction set is independent and unchanged by the proposed rank
changes. Only sets containing all selected selector elements and none
of the other selectors occur in this minor. Of the designated bases
only $B_T$ occurs, and it gives $AB$. Lemma~\ref{VI:tighten} justifies all simultaneous changes.
\end{proof}

\begin{lemma}\label{VI:tighten}
In positive rank and corank, a collection of free bases whose distinct members differ by at least
two exchanges can be tightened simultaneously in any subcollection.
Only the ranks of the tightened sets change, each decreasing by one.
\end{lemma}
\begin{proof}\phantomsection\label{VI:pf:tighten}
Keep the remaining bases. In the basis exchange axiom for two kept
bases $U,V$ and $e\in U\setminus V$, suppose an original exchange
$U-e+f$ was removed. Every other $U-e+f'$ with $f'\in V\setminus U$
is then a basis by freeness and is kept by the distance assumption.
Such an $f'$ exists since otherwise the removed basis was $V$.
Every proper subset of a removed basis lies in a neighboring kept
basis, and every strict superset contains one. This proves the rank
description.
\end{proof}

Distinct $T$ differ by at least one exchanged index, hence their
$B_T$ differ by at least two element exchanges. This proves the
rank and minor assertions for $h=0$.
\section{Connectivity and the location of the changed ranks}

\begin{proof}[Proof of Theorem~\ref{VI:family}]\phantomsection\label{VI:pf:family}
At $h=0$ a designated basis $B_T$ and its complement are both bases of
the positive matroid. For the complement, the selected pairs in $T^c$
again occupy $t$ places on each side. Match $C,D$ to all four shared
exits and the two elements to be contracted to the two left places.
The matroid is therefore simple and cosimple, since the two bases
partition the ground set and are also dual bases.

Write $\lambda(X)=r(X)+r(E\setminus X)-r(E)$ for connectivity.
In a partition with both sides of size at least two, if each side meets
both $B_T$ and its complement, freeness gives each side rank at least
one more than its number of elements of $B_T$. Otherwise a side is
contained in one of the two disjoint bases, and its connectivity is
its dual rank, at least two. This proves 3-connectivity of the positive
matroid. Tightening changes only the partitions at the specified bases,
where the new connectivity is $m+3$ since the complementary basis is
unchanged.

Now freely extend by a set $U$ of $h$ elements, then freely coextend
by a set $W$ of $h$ elements. Write $E_0$ for the old ground set,
$k=m+4$, $s$ for the old rank function and $X_0=X\cap E_0$. The rank
after both steps is
\begin{equation}\label{VI:eq:extension}
 s'(X)=\min\{|X|,\ k+h,\ h+s(X_0)+|X\cap U|\}.
\end{equation}
Indeed the extension truncates the direct sum with free elements at
$k$, and the coextension is dual to the corresponding extension.
Gammoids are preserved, since free extension adds a new source with
access to every target in a presentation with $k$ targets, and the
class is dual closed \cite{ip}. One can reduce any larger target set
to $k$ new final targets by complete access from the old targets.
Contracting $W$ and deleting $U$ restores the old matroid.
Formula~\eqref{VI:eq:extension} shows that a change at an old basis $B_T$
affects only $B_T\cup W$. Indeed an element of $U$ masks the drop by
the cap $k+h$, and a missing element of $W$ masks it by $|X|$.
Use these enlarged sets as the new $B_T$.

To check the bound let $Y=E\setminus X$ and abbreviate
$u_X=|X\cap U|$, $w_X=|X\cap W|$. Expand the two minima in
$s'(X)+s'(Y)-(k+h)$. If a cap $k+h$ occurs, the other side has
rank at least its size truncated at $h+2$. Indeed
$s(Y_0)+u_Y\ge\min(2,|Y|-h)$ by simplicity, and similarly for $X$.
The two cardinalities together give $k+h$. The mixed choice of
$|X|$ and the third term on $Y$ gives
\[
 h+w_X+s^*(X_0)\ \ge\ \min(h+2,|X|)
\]
by cosimplicity. The reverse choice is symmetric. The two third terms
give $2h+\lambda_s(X_0)$, at least $h+2$ for $h\ge2$.
If $h=1$ and $X_0$ or $Y_0$ is empty that side has size at most two.
Otherwise $\lambda_s(X_0)\ge1$. The case $h=0$ was already proved.
\end{proof}

The construction preserves the precise location of each changed rank.
This matters for an oracle lower bound, since a single query to an
extension must not aggregate several hidden changes.

\section{Rank oracles and circuits}

\begin{maintheorem}\label{VI:queries}
Let a decision problem on matroids accept all gammoids and reject any
matroid with a $V_8$ minor. Put $K=\binom{m}{m/2}$.
On the promised family of Theorem~\ref{VI:family}, with all block labels
given, the following conclusions hold.
\begin{enumerate}
\item Every positive certificate by rank evaluations needs at least
$K$ entries. Randomized recognition at error at most $\eta<1/2$ needs
at least $(1-2\eta)K$ expected queries on the positive example.
Both bounds are attained on the promise.
\item Bounded-error quantum rank-query complexity is $\Theta(\sqrt K)$.
\item Recognition is coNP-complete on the family specified by a Boolean
circuit deciding $T\in\mathcal F$. The resulting rank circuits have
polynomial size, so recognition from arbitrary circuits promised to
compute matroid ranks is coNP-hard.
\end{enumerate}
For each fixed $0<\alpha<1/2$ the exponential lower bounds persist
under the promise $\lambda(X)\ge\min(|X|,|E\setminus X|,\alpha |E|)$.
\end{maintheorem}

\begin{proof}\phantomsection\label{VI:pf:queries}
Each rank query either has a known answer or reads one specified bit
of the incidence vector of $\mathcal F$. Conversely each bit is read
by querying its designated basis. Acceptance means that all $K$ bits
vanish. A certificate missing any one query also accepts the corresponding
one-bit alternative. Couple a randomized run on the zero vector with
a run on each unit vector using the same randomness. The probability
of querying the differing bit on the zero vector is at least $1-2\eta$,
since the acceptance probabilities differ by that much. Sum over the
bits. Querying all the bits suffices, and guessing a fair bit with
probability $2\eta$ and otherwise reading all bits attains the expectation.

For quantum queries the simulations are coherent. Compute whether the
queried set is designated and its index, make a bit query when applicable
and uncompute, at a cost of at most a constant number of oracle calls.
The reverse simulation uses the same procedure on a designated set.
The quantum search bound \cite{bbbv,bbht} gives the assertion.

Given a circuit on $m$ bits there is a polynomial verifier for a
negative instance, namely a weight-$t$ input on which it accepts.
Given a Boolean formula on $t$ variables take $m=2t$. Require exactly
one chosen index from each consecutive pair, and apply the formula to
the resulting bits. This reduces unsatisfiability to the recognition
problem. A circuit for the rank uses a maximum flow on the fixed
positive network with the specified contractions and deletions, followed
by \eqref{VI:eq:extension} and the single exceptional-set test.
Equivalently, a polynomial-size circuit follows by unrolling a
polynomial-time integral flow algorithm. This proof gives membership
in coNP for the family encoding.

Finally choose $h=\lceil 2\alpha(m+4)/(1-2\alpha)\rceil$. Then
$h\ge\alpha |E|$ and $|E|=O_\alpha(m)$. Since $K\ge 2^m/(m+1)$
both query lower bounds remain exponential.
\end{proof}

\begin{corollary}\label{VI:small}
The circuit hardness in Theorem~\ref{VI:queries} holds even for
constant-depth polynomial-size threshold circuits. The reference rank
before tightening is computable from four pair counts, two selector
counts and the counts in $U,W$.
\end{corollary}
\begin{proof}\phantomsection\label{VI:pf:small}
Before the free extensions, let $a,b,c,d$ count the data elements in
the four pairs of a rank query, and let $n_1,n_2$ count selector pairs
with one and two elements requested. Set
$z=(a+1,b+1,c,d)$ to include the two contracted elements.
For a subset $J$ of the four triple vertices let $i,j$ count its left
and right members. The reference rank is the minimum over $J$ and
$0\le l\le m$ of
\begin{align*}
 &\sum_{k\notin J} z_k
   +2(n_2-l)_++(n_1-(l-n_2)_+)_+\\
 &\hspace{10mm}{}+4-(2-i)(2-j)
    +\min(t+2,l+i)+\min(t,l+j)-2 .
\end{align*}
Place $J$ and $l$ selector vertices on the source side. For fixed $l$
one covers the pairs of largest demand first. This gives the first
line of the formula. Each shared exit costs one if touched, and each
of the last two vertices costs the smaller of its incoming demand and
its capacity. Subtract the contracted rank two. Minimizing accounts
for every cut in Figure~\ref{VI:fig:routes}.

The counts have constant-depth threshold circuits by testing each
possible lower bound in parallel. The fixed number of counts has only
polynomially many joint values, so a lookup computes the formula and
\eqref{VI:eq:extension}. The test for a designated basis uses pair equality,
a cardinality and fixed pins. In the reduction from unsatisfiability
take a 3-CNF formula, so the membership test on designated bases
also has constant depth. For $m=2,4$ this formula gives a direct enumeration of $4+64$ families and their $392$ specified eight-element minors.
\end{proof}

\section{Consequences for representation and information}

\begin{theorem}\label{VI:classes}
Theorem~\ref{VI:queries} applies to each of the following properties.
\begin{enumerate}
\item The matroid is a gammoid, its rank is an integral graph cut, or
its rank is a graph cut allowing arbitrary nonnegative real capacities,
each considered separately.
\item The matroid is representable over a given infinite field, representable
over some field, or algebraic over some field.
\item The rank is almost entropic, satisfies all Ingleton inequalities,
or the matroid has no $V_8$ minor.
\end{enumerate}
\end{theorem}
\begin{proof}\phantomsection\label{VI:pf:classes}
A gammoid rank has an integral flow and cut presentation by splitting
vertices with capacity one and using a terminal per ground element.
Up to a constant, graph cuts are minima of sums of binary submodular
costs. Pinning, identifying bits and adding modular costs preserve this
form. Thus a cut rank remains a cut under minors and on unions of
disjoint blocks.

For a rank $s$, write $I(A;B\mid C)=s(AC)+s(BC)-s(C)-s(ABC)$
and omit the conditioning when $C$ is empty. On the four pairs of
$V_8$ the Ingleton inequality
\begin{equation}\label{VI:eq:ing}
 I(A;B)\le I(A;B\mid C)+I(A;B\mid D)+I(C;D)
\end{equation}
reads $1\le0$. For a graph cut this inequality is necessary by the
four-variable separation criterion \cite[Theorem 22]{zcj}, applied
after identification. It also holds for subspace ranks. Indeed the
intersection of the first two subspaces has dimension $I(A;B)$,
and the dimensions of its images modulo $C$ and $D$ are bounded by
the two conditional terms. The common kernel has dimension at most
$I(C;D)$. A violation in a contraction lifts by adjoining the contracted
set to all four arguments, since the resulting modular offset cancels
in the expanded inequality.

Every finite gammoid is a restriction of a strict gammoid, hence of
the dual of a transversal matroid \cite{ip}. A transversal presentation
gives a matrix with distinct indeterminates on allowed incidences.
A square minor is nonzero exactly when its pattern has a perfect
matching, by the determinant expansion. Simultaneous specialization
of the nonzero minors is possible over any infinite field and all
sufficiently large finite fields. Duality and restriction preserve
representability. This also gives algebraicity. Algebraic matroids are
minor closed by enlarging the base field for contraction, and $V_8$
is not algebraic by Ingleton and Main \cite{im}.

A representation over a finite field gives a rank proportional to the
entropy vector of the corresponding linear forms of a uniform vector.
In particular it lies in the closed cone of entropic vectors. This
cone is closed under grouping and contraction. For the latter, conditional
entropy vectors are averages of the entropy vectors given each value
of the conditioning variables. The Zhang--Yeung inequality
\cite[Theorem 3]{b2-zy} holds throughout this cone and reads
\[
 I(A;B)\le 2I(A;B\mid C)+I(A;C\mid B)+I(B;C\mid A)
                       +I(A;B\mid D)+I(C;D).
\]
On $V_8$ its right hand side is again zero. These arguments also show
that every gammoid excludes $V_8$.
\end{proof}
\begin{corollary}\label{VI:prediction}
The same conclusions hold for validity of the classical prediction
inequality and for validity of its successive quantum observation
version, with the matroid rank as price.
\end{corollary}
\begin{proof}\phantomsection\label{VI:pf:prediction}
We specify the inequalities. Independent finite inputs $X_j$ are given
to sets of readers $A_j$. Write $D_i=\{j:i\in A_j\}$ and
$\widehat s(v)=\int_0^\infty s(\{i:v_i>u\})\,du$ for $v\ge0$.
For jointly prepared finite-dimensional quantum registers $Q_\ell$
with the classical inputs, the inequality is
\[
 \sum_\ell\widehat s\left(
   (I(X_{D_i};Q_\ell\mid Q_{<\ell}))_i\right)
 \le\sum_j s(A_j)H(X_j).
\]
Classically, a deterministic transcript recovers all inputs, and the
left side is replaced by $\sum_\ell s(B_\ell)H(Q_\ell\mid Q_{<\ell})$
where every reader in $B_\ell$ predicts that announcement from the
past and its record. Quantum validity implies classical validity by
using classical registers.

For a gammoid take the flow presentation with a common sink and
unrequested terminals free. Choose an optimal side for each $A_j$,
labeling each vertex $v$ by the indices $D_v$ of sides containing it.
The label at a reader contains its record. For
$f_\ell(D)=I(X_D;Q_\ell\mid Q_{<\ell})$, each positive superlevel set
of $f_\ell(D_v)$ gives an admissible side for the corresponding readers
by monotonicity. Per unit capacity an arc $vw$ is charged at most
\[
 \sum_\ell(f_\ell(D_v)-f_\ell(D_w))_+
 \le I(X_{D_v\setminus D_w};Q\mid X_{D_w})
 \le \sum_{j\in D_v\setminus D_w}H(X_j).
\]
The first step enlarges $D_v$ to its union with $D_w$ and uses the
chain rule. The second uses the entropy bound on the information of a
classical register. Summation proves the quantum inequality.

For the obstruction assign five independent fair bits to the reader groups of the V\'amos minor. Give $u$ to $AB$, $v$ to $AC$, $w$ to $AD$, $x$ to $BC$ and $y$ to $BD$. Announce, modulo two,
\[
 u+v+w,\quad u+x+y,\quad v+x,\quad v,\quad w .
\]
The predicting groups are respectively $A,B,CD,ABC,ABD$.
For instance $C$ knows $v,x$ and $D$ recovers $v+x$ by adding
the first two sums and its own two bits. The fourth announcement is
known to $A,C$ and is recovered by $B$ from $x$ and the third sum.
For the last one, $B$ uses the first announcement, $u$ and $v$. The rows are independent
since $v,w$ recover $u$ from the first row, then $x$ from the third
and $y$ from the second. Each conditional entropy is one bit.
The prices give $16>15$. Adjoin all contracted elements to every
input and predictor group, leaving deleted elements out. Both totals
increase by five times the rank contracted. This gives the same strict
violation in the original matroid.
\end{proof}

\begin{research}\label{question-4}
For rank $r$ on $2r$ elements the construction has
$2^{r-O(\log r)}$ independently changeable bases at $h=0$.
Can one gammoid have $2^{(2-o(1))r}$ free bases whose independent
tightenings each force a V\'amos minor? This would bring the logarithm
of the rank-query lower bound up to that for reading the entire table.
\end{research}
\par\endgroup

\clearpage
\pdfbookmark[0]{Five-variable certificates}{fivecerts}
\phantomsection\label{certificates}
\markboth{Eren Ercan}{Five-variable certificates}
\begin{center}\textsc{Appendix. Five-variable certificates}\end{center}

The following data specify the matrices and all ray representatives without external files. In the first list each numbered line gives the input and predictor sets on the two sides of the vertical bar. Read each string in pairs of hexadecimal digits, one subset per pair. Bits $0$ through $4$ correspond to $A$ through $E$. The following line gives the binary row masks in decimal, with bit zero for the first input. Thus the first input of row group 1 is $03=AB$ and its first predictor set is $04=C$.

\begingroup\fontsize{8.5}{10.35}\selectfont
\begin{verbatim}
 1  030506090a1418 | 040802111c0b07
    38 88 21 96 64 16 4
 2  030506090c1118 | 0408011219070d
    22 88 101 96 64 4 16
 3  0306090a151c | 020805161d0b
    11 44 50 48 32 8
 4  03060d191a1c | 1802050e1b1d
    56 19 38 36 16 32
 5  0306090c15161a1c | 140208050e191e17
    176 67 76 170 136 192 128 32
 6  030d0e121419 | 0210051a0f1d
    13 56 22 48 4 32
 7  0305090c16191a1c | 1804010a0d151e1b
    224 154 93 12 8 144 128 64
 8  03030506090a1112 | 010102021c0b0713
    69 22 240 204 192 32 8 128
 9  030306090a11121c | 01021802051e0b13
    42 120 224 69 132 128 16 64
10  03030506090a12191c | 0201020c111a1d070b
    97 22 60 304 448 384 256 8 32
11  070b0e16191a1c | 06180a151e1b0f
    13 112 38 72 64 32 4
12  07090e111314181a | 10080512190b171e
    232 198 37 176 64 132 160 128
13  07090e1316161a1c | 061208151e0b1e17
    21 104 198 176 128 68 64 32
14  070b0e1516191c | 1406091a0f171d
    88 21 102 96 4 16 64
15  070b0d0e0e1116181c | 0c0610091a0f151e0f
    268 81 224 410 384 24 320 256 16
16  070b0d0e0e161a1c | 0a0c06111e0f1e0f
    82 156 41 224 64 136 128 16
17  07070d0e13131516191a | 111205060b171c1b0f17
    368 992 71 206 780 960 768 512 8 128
18  030509090a0c12141818 | 0801100608110d0b1c1a
    828 819 960 162 296 384 288 528 256 512
19  030509090c0e11161a1c | 04010a01180d1e131e0d
    658 669 828 728 960 544 512 384 256 16
20  030305090e1112121418 | 01100a011006130d1e13
    43 736 536 534 832 276 768 528 512 128
21  0305090e1115161a1c1c | 1401010a140d1e19171e
    352 339 22 396 976 776 768 640 576 512
22  0303050506090e1111141a1a1c | 01040101120c12191e0b1e1507
    427 4696 4980 4946 7936 7264 5248 5120 4096 2112 2048 512 16
23  0307090d0e0e111116161a1c1c | 060c01011218151e0b1e150f1e
    802 6200 7125 868 7552 5952 2560 2048 1040 1024 4352 4128 4096
24  070b0d0e0e1314191a1a | 0a04110a161b0f1c0f1b
    538 93 736 916 960 256 8 640 16 512
\end{verbatim}
\endgroup
\clearpage
\begin{center}\textsc{Ray constructions}\end{center}
The first column is a name. Evaluate in the order printed. The instruction H gives the indicator that the argument meets the named set. For other rows form the sum of the terms $w,i,\pi$. Such a term is $w$ times representative $i$ evaluated at the mask whose bit $j$ is input bit $\pi(j)$, now numbering positions from one. If the sum is $h$, the instruction C followed by $b$ returns $\min(h,b)$ pointwise. The instruction D returns
\[
          h(S\setminus X)-h(S)+\sum_{i\in X} h(\{i\}),\qquad S=ABCDE .
\]
\begingroup\fontsize{8}{10.1}\selectfont
\begin{verbatim}
  0  H   A
  1  H   DE
  2  H   CDE
  4  H   BCDE
 10  H   ABCDE
  3  D   1,2,21543
  5  C2  1,0,45321 1,0,54321 1,1,54132
  6  C2  1,0,25431 1,0,35421 1,0,45321 1,0,54321
  7  C2  1,0,35421 1,1,32154 1,1,43152
  8  D   1,4,15432
  9  D   1,7,14325
 11  C2  1,0,45321 1,0,54321 1,2,54321
 12  C2  1,0,54321 1,1,52143 1,1,54321
 13  C2  1,0,35421 1,0,45321 1,0,54321 1,1,54321
 14  C2  1,1,32154 1,1,42153 1,1,54321
 15  D   1,11,54321
 16  C3  1,0,35421 1,0,45321 2,0,54321 1,1,54321
 17  C2  1,0,15432 1,0,25431 1,0,35421 1,0,45321 1,0,54321
 18  C2  1,0,35421 1,1,32154 1,1,43152 1,1,43251
 19  D   1,12,54321
 20  D   1,13,54321
 23  C2  1,1,53241 1,2,21543 1,2,31542
 26  D   1,17,54321
 27  D   1,10,54321
 28  D   1,16,43215
 29  C3  1,0,25431 1,0,35421 1,0,45321 1,0,54321 1,1,43251
 30  C3  1,0,15432 1,0,25431 1,0,35421 1,0,45321 2,0,54321
 31  D   1,14,43215
 32  D   1,18,43215
 33  C3  1,0,35421 1,1,32154 1,1,43152 1,1,43251
 34  D   1,33,43215
 35  C3  1,0,35421 2,0,54321 1,1,53142 1,1,53241
 36  C3  1,0,35421 1,1,32154 1,1,43152 1,1,53241
 37  C3  1,0,25431 1,0,35421 1,0,54321 1,1,32154 1,1,53241
 38  D   1,35,32154
 39  C3  1,0,15432 1,0,25431 1,0,35421 2,1,32154
 40  C3  1,0,15432 1,0,25431 1,0,35421 1,0,45321 1,0,54321 1,1,32154
 41  C3  2,1,32154 1,1,42153 1,1,43152 1,1,43251
 43  D   1,36,32154
 44  D   1,37,32154
 45  D   1,40,32154
 46  D   1,23,32154
 47  D   1,41,32145
 48  C3  1,0,25431 1,1,32154 1,1,42153 1,2,52431
 58  C4  1,0,15432 1,0,25431 1,0,45321 1,0,54321 1,1,42153 1,1,52143
 59  C4  1,0,15432 1,0,25431 1,0,35421 1,0,45321 2,0,54321 1,1,52143
 60  C4  1,0,15432 1,0,25431 1,0,45321 1,1,32154 2,1,42153
 61  C4  1,0,15432 1,0,25431 1,0,35421 1,0,45321 1,0,54321 1,1,32154 1,1,42153
 62  D   1,48,21543
\end{verbatim}
\endgroup

\clearpage
\begin{center}\textsc{Ray constructions, continued}\end{center}
\begingroup\fontsize{8}{10.1}\selectfont\begin{verbatim}
 63  D   1,61,21435
 65  C4  1,0,25431 1,0,45321 1,0,54321 1,1,42153 1,1,52143 1,1,54321
 68  C4  1,0,15432 1,1,32154 1,1,42153 1,1,53142 1,1,54132
 69  C4  1,0,15432 1,0,45321 1,0,54321 1,1,42153 1,1,53142 1,1,54132
 70  C4  1,0,15432 1,0,35421 1,0,45321 2,0,54321 1,1,53142 1,1,54132
 71  C5  1,0,15432 1,0,35421 1,0,45321 2,0,54321 1,1,53142 1,1,54132
 77  D   1,68,15432
 78  D   1,69,15432
 79  D   1,65,12543
 80  D   1,70,15432
 87  C5  1,0,15432 1,0,25431 1,0,35421 2,0,45321 1,0,54321 1,1,42153 1,1,43152
 89  C5  1,0,15432 1,0,25431 1,0,35421 2,1,32154 1,1,42153 1,1,53142
 90  C5  1,0,15432 1,0,25431 2,0,35421 1,0,54321 2,1,32154 1,1,53142
 92  C6  1,0,15432 2,0,25431 1,0,35421 1,0,45321 2,1,32154 2,1,42153
 93  C4  1,0,45321 2,0,54321 1,1,54132 1,1,54231 1,2,53421
 94  C4  1,0,35421 1,0,45321 1,0,54321 1,1,43152 1,1,53241 1,2,54321
 95  C4  1,0,25431 1,0,35421 1,0,45321 2,0,54321 1,1,53241 1,2,54321
 96  C4  1,0,15432 1,0,25431 1,0,35421 2,0,45321 2,0,54321 1,2,54321
101  C4  1,1,32154 1,1,42153 1,1,53142 1,1,54231 1,1,54321
102  C4  1,0,25431 1,0,35421 1,0,45321 1,1,32154 1,2,42531 1,2,43521
104  C5  1,0,25431 1,0,35421 2,0,45321 3,0,54321 1,1,54231 1,1,54321
105  C5  1,0,25431 1,0,45321 1,0,54321 1,1,42153 1,1,52143 1,1,43251 1,1,54321
107  D   1,93,54321
108  C5  1,0,15432 1,0,25431 2,0,35421 1,0,54321 2,1,32154 1,2,53421
109  C5  1,0,15432 1,0,25431 2,0,35421 1,0,45321 2,0,54321 1,1,32154 1,2,53421
112  D   1,94,54321
113  D   1,95,54321
119  D   1,96,54321
120  D   1,101,54321
121  D   1,105,42315
123  D   1,102,43215
127  D   1,108,32154
130  C6  1,0,15432 1,0,25431 1,0,35421 2,0,45321 1,1,42153 1,1,43152 1,1,43251
131  D   1,104,43215
132  C6  1,0,15432 1,0,25431 1,0,35421 2,0,45321 1,0,54321 1,1,42153 1,1,43152 1,1,43251
133  D   1,109,32154
153  C6  1,0,15432 1,0,25431 2,0,35421 2,0,45321 3,0,54321 1,2,53421 1,2,54321
156  D   1,153,54321
 21  C3  1,0,45321 1,0,54321 1,5,45132
 22  D   1,29,43215
 24  C3  1,0,45321 1,0,54321 1,11,54132
 25  D   1,39,32154
 42  D   1,24,32154
 49  C4  1,0,54321 1,3,21543 1,5,53142
 50  C4  1,0,35421 1,0,45321 1,0,54321 1,11,54321
 51  C4  1,0,54321 1,3,21543 1,5,54321
 52  D   1,58,21543
 53  D   1,51,21543
 54  C4  1,0,45321 1,0,54321 1,29,45213
 55  D   1,59,21543
 56  D   1,60,21435
 57  D   1,49,21543
 64  D   1,71,15432
 66  C4  1,0,45321 1,0,54321 1,1,54132 1,11,54231
 67  C4  1,0,45321 1,0,54321 1,35,54123
 72  D   1,66,15432
\end{verbatim}\endgroup

\clearpage
\begin{center}\textsc{Ray constructions, final entries}\end{center}
\begingroup\fontsize{8}{10.1}\selectfont\begin{verbatim}
 73  D   1,67,15432
 74  C5  1,0,54321 1,8,15432 1,11,53241
 75  C5  1,0,45321 1,1,43152 1,3,21543 1,5,43251
 76  C6  1,0,54321 1,8,15432 1,16,32514
 81  C5  1,0,54321 1,3,21543 1,16,51432
 82  D   1,74,14325
 83  D   1,87,14325
 84  D   1,89,13254
 85  D   1,90,13254
 86  D   1,81,14325
 88  D   1,76,13254
 91  D   1,92,12435
 97  C4  1,0,45321 1,1,42153 1,1,43152 1,7,54321
 98  C4  1/2,1,43152 1/2,5,15243 1/2,35,32514 1/2,35,42513
 99  C4  1/3,6,15432 1/3,9,14325 1/3,35,32514 1/3,35,42513 1/3,35,43512
100  D   1,130,43215
103  C5  1,0,54321 1,3,21543 1,35,53412
106  C5  1,0,25431 1,0,54321 1,5,25341 1,11,52143
110  C5  1/2,1,32154 1/2,1,54321 1/2,5,15432 1/2,5,42153 1/2,7,25314 1/2,35,31245
111  C5  1,0,45321 1,0,54321 1,11,54132 1,11,54231
114  D   1,97,54321
115  D   1,98,54321
116  D   1,99,54321
117  D   1,106,42315
118  D   1,132,43215
122  D   1,103,43215
124  C6  1,0,54321 1,1,53241 1,8,15432 1,11,54231
125  D   1,124,32154
126  D   1,111,32154
128  D   1,110,31254
129  C8  1,0,54321 1,3,21543 1,3,31542 1,43,25341
134  D   1,129,32154
135  C6  1,0,45321 1,3,21543 1,5,43251 1,11,43152
136  C7  1,0,45321 1,3,21543 1,5,43251 1,16,31425
137  C6  1,0,35421 1,0,45321 1,0,54321 1,93,43512
139  C6  1,0,35421 1,0,45321 1,104,14325
140  D   1,137,21543
141  D   1,135,21543
142  C7  1,0,25431 1,5,24351 1,5,25341 1,8,15432
143  D   1,139,21435
144  D   1,136,21435
146  C7  1,0,54321 1,1,53142 1,1,54132 1,8,25431 1,11,54321
147  C7  1,0,54321 1,5,54231 1,8,15432 1,11,53241
148  D   1,147,15432
149  C7  1,0,54321 1,8,15432 1,11,53241 1,11,54231
150  C7  1,0,25431 1,0,45321 1,11,43251 1,44,21453
151  D   1,150,14325
152  D   1,149,14325
155  C7  1,0,45321 1,0,54321 1,11,54132 1,93,54213
157  C8  1,0,45321 1,0,54321 1,11,54231 1,11,54321 1,15,41532
158  D   1,157,32154
159  D   1,155,32154
160  C9  1,0,25431 1,0,35421 2,0,54321 2,11,53241 1,16,51324
161  D   1,160,14325
138  D   1,142,21543
145  D   1,146,15432
154  C8  1,0,25431 1,0,45321 1,0,54321 1,135,24513
\end{verbatim}\endgroup

\clearpage

\par\Needspace{7\baselineskip}

\end{document}